\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{7252d9fc6460d8ef7cab0d83c63c8841ce0731c4301e68c9000f0a72d417ce47}
\newcommand{\revW}{ad5cc15a0939d1747630ecb5a08ad30e1aea02299449bcd3f054f49cb2ba70f9}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\len}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}

\newcommand{\ind}[1]{\mathbf 1_{#1}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rot}{rot}
\DeclareMathOperator{\hgt}{ht}
\DeclareMathOperator{\pat}{pat}

\DeclareMathOperator{\inw}{in}
\DeclareMathOperator{\outw}{out}
\DeclareMathOperator{\Src}{Src}
\DeclareMathOperator{\Tgt}{Tgt}
\DeclareMathOperator{\Ed}{E}

\DeclareMathOperator{\str}{straight}
\newcommand{\lhs}[1]{\ell_{#1}}
\newcommand{\rhs}[1]{r_{#1}}
\newcommand{\gsym}{\mathsf{sym}}
\newcommand{\gann}{\mathsf{ann}}
\newcommand{\gpl}{\mathsf{pl}}
\newcommand{\reach}[1]{\mathrel{\rightsquigarrow_{#1}}}
\newcommand{\Amb}[1]{A_{#1}}
\newcommand{\Hpic}[2][]{H^{#1}_{#2}}
\newcommand{\cls}[1]{[#1]}
\newcommand{\Rall}[2]{R_{#1}(#2)}
\newcommand{\Fr}[1]{\mathrm F(#1)}
\newcommand{\Unit}{\mathrm{Unit}}
\newcommand{\Sof}{\mathrm{Sof}}
\newcommand{\LSof}[1]{\mathrm{LinSof}_{#1}}
\newcommand{\RF}{\mathrm{RF}}
\newcommand{\LEF}{\mathrm{LEF}}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\dR}{d_{\mathrm R}}
\newcommand{\Ten}[1]{\mathcal M_{#1}}
\newcommand{\Fro}[2][]{\mathcal F_{#1}(#2)}
\newcommand{\Pm}[1]{\mathrm P(#1)}
\newcommand{\Wrp}[1]{W(#1)}
\newcommand{\Pst}{P_{*}}
\newcommand{\Tp}[1]{T_{#1}}
\newcommand{\Sq}{\mathcal S}
\newcommand{\Fth}{F_{\mathrm{Th}}}
\newcommand{\Dit}[1]{\Xi_{#1}}

\title{Soficity, linear soficity and\\ finite quotients of picture products}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Soficity, linear soficity and finite quotients of picture products}

\hypersetup{
  pdftitle={Soficity, linear soficity and finite quotients of picture products},
  pdfauthor={Yifeng Li},
  pdfsubject={We characterise soficity and linear soficity over any prescribed field for planar, annular and symmetric picture products. Relations may change word length, and the presentations may have arbitrary alphabets and indexed nonempty relation sides. Each approximation property is equivalent to the corresponding property for all letter groups occurring in reachable words. In particular, the picture products with trivial letter groups are sofic. The proof constructs finite local bijections with auxiliary levels and, for linear soficity, controls their matrix readings in normalised rank. For length-preserving presentations we obtain analogous criteria for residual finiteness and local embeddability into finite groups and, for residually finite picture products, finite actions of the ambient group of explicit degree. Planar picture products isomorphic to wreath products show that without length preservation residual finiteness of the letter groups of reachable words does not imply residual finiteness of the picture product, even when the picture product with trivial letter groups is residually finite. The results are formalised in Lean 4.},
  pdfkeywords={picture products, diagram groups, sofic groups, linear sofic groups, residually finite groups, groups locally embeddable into finite groups, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We characterise soficity and linear soficity over any prescribed field for planar, annular and
symmetric picture products. Relations may change word length, and the presentations may have
arbitrary alphabets and indexed nonempty relation sides. Each approximation property is equivalent
to the corresponding property for all letter groups occurring in reachable words. In particular,
the picture products with trivial letter groups are sofic. The proof constructs finite local
bijections with auxiliary levels and, for linear soficity, controls their matrix readings in
normalised rank. For length-preserving presentations we obtain analogous criteria for residual
finiteness and local embeddability into finite groups and, for residually finite picture products,
finite actions of the ambient group of explicit degree. Planar picture products isomorphic to
wreath products show that without length preservation residual finiteness of the letter groups of
reachable words does not imply residual finiteness of the picture product, even when the picture
product with trivial letter groups is residually finite. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

{\renewcommand{\thetheorem}{\Alph{theorem}}

Guba and Sapir introduced diagram products as fundamental groups of complexes of groups
\cite[Definition~3]{GubaSapir}. Genevois defines planar diagram products
\cite[Definition~10.5]{GenevoisQuasi} and braided and annular picture products
\cite[Definitions~3.1 and~3.37]{GenevoisThompson}; braided wires there are permuted, without
crossing data \cite[p.~103, footnote~3]{GenevoisSurvey}. In this paper (\cref{sec:defs}) a
presentation $P$ has named relations
$\lhs r=\rhs r$ between words, with repetitions and relations of a word with itself allowed; each
letter $x$ carries a group $G_x$; and a geometry $g$ permits arbitrary permutations of wires
(symmetric, $\gsym$), rotations (annular, $\gann$) or neither (planar, $\gpl$). For a word $a$ the
\emph{ambient group} $\Amb a$ is presented on all loops at $a$, and the \emph{picture product}
$\Hpic[g]a\le\Amb a$ is the subgroup generated by the loops readable in $g$, that is, composites of
single rewrites with trivial labels and of labelled rearrangements of wires permitted by $g$. A word $c$ is reachable from $a$,
written $a\reach g c$, if rewrites and such rearrangements lead from $a$ to $c$, and
$\Rall a{\mathcal C}$ is the statement that $G_x$ has the property $\mathcal C$ for every letter $x$
of every word $c$ with $a\reach g c$. We write $\Hpic[g,1]a$ for the picture product with the
trivial group $\Unit$ at every letter.

\paragraph{Main results.} In \cref{thm:A,thm:B,thm:C,thm:D}, $P$ is a presentation over an
arbitrary alphabet with an arbitrary set of names such that both sides of every relation are
nonempty, $G=(G_x)_x$ is a family of groups, $g$ is one of the three geometries and $a$ is a word,
possibly empty. Sofic, linear sofic, residually finite (RF) and locally embeddable into finite
groups (LEF) are as in \cref{def:approximation}.

\begin{theorem}\label{thm:A}
$\Hpic[g]a$ is sofic if and only if $\Rall a\Sof$ holds.
\end{theorem}

\begin{theorem}\label{thm:B}
For every field $k$, $\Hpic[g]a$ is linear sofic over $k$ if and only if $\Rall a{\LSof k}$
holds.
\end{theorem}

In particular $\Hpic[g,1]a$ is sofic, and if $\Hpic[g]a$ is sofic, then it is linear sofic over
every field: the trivial group is LEF, hence sofic, and a sofic group is linear sofic over every
field (\cref{rem:inheritance}), so that \cref{thm:A,thm:B} apply.

\begin{theorem}\label{thm:C}\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For every word $c$ with $a\reach g c$ and every $x\in c$: if $\Hpic[g]a$ is RF, then $G_x$
  is RF, and if $\Hpic[g]a$ is LEF, then $G_x$ is LEF.
\item If $\Hpic[g]a$ is RF or LEF, then $\Hpic[g]a$ is sofic and linear sofic over every field.
\item If $\len{\lhs r}=\len{\rhs r}$ for every name $r$, then $\Hpic[g]a$ is RF if and only if
  $\Rall a\RF$ holds, and $\Hpic[g]a$ is LEF if and only if $\Rall a\LEF$ holds.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:D}
Suppose that $\len{\lhs r}=\len{\rhs r}$ for every name $r$ and that $\Hpic[g]a$ is RF.
\begin{enumerate}[label=(\roman*)]
\item For every finite $F\subseteq\Hpic[g]a$ there are a finite group $K$ and a homomorphism
  $f\colon\Amb a\to K$ such that $f\circ\iota_a$ is injective on $F$.
\item For every loop $L$ at $a$ that is reduced in $g$ \textup(\cref{def:reduced}\textup), with
  labels $(x_s,h_s)$ on its edges $s\in\Ed(L)$, there are normal subgroups $U_s\trianglelefteq
  G_{x_s}$ of finite index, a finite set $X$ and a homomorphism $f\colon\Amb a\to\Sym(X)$ such that
  $h_sU_s=1$ if and only if $h_s=1$, for every $s\in\Ed(L)$,
  \[
  \card X=\Bigl(\sum_{s\in\Ed(L)}\card{G_{x_s}/U_s}\Bigr)^{\len a}
  \qquad\text{and}\qquad f(\cls L)\ne1.
  \]
\end{enumerate}
\end{theorem}

The degree in (ii) depends on the finite quotients $G_{x_s}/U_s$, which are chosen for the
individual edge labels $h_s$. The homomorphism $f$ is defined on the whole ambient group
$\Amb a$, although $L$ is only required to be reduced in $g$ (\cref{def:reduced}) and need not be readable.

The length hypothesis cannot be removed from the implication from $\Rall a\RF$ to residual
finiteness in \cref{thm:C}(iii), in the planar geometry. Let $\Pst=\langle x,y,z\mid x=xy,\ z=yz\rangle$, whose
first relation has sides of lengths $1$ and $2$, and for a group $A$ let $D_A$ be the planar
picture product of $\Pst$ at $xz$ with the groups $\Unit$, $A$, $\Unit$ at $x$, $y$, $z$. Then
$\Hpic[\gpl,1]{xz}(\Pst)\cong\Z$ is residually finite and $\Rall{xz}\RF$ holds for these groups with
$A=\Sym(\nset3)$, while $D_{\Sym(\nset3)}$ is isomorphic to the restricted wreath product
$\Sym(\nset3)\wr\Z$ and is not residually finite (\cref{cor:sym3}).
Genevois asks whether a diagram product is residually finite if its factors and its underlying
diagram group are \cite[Question~12.21, p.~248]{GenevoisQuasi}, and whether a diagram group that
contains no subgroup isomorphic to Thompson's group $\Fth$ is linear or residually finite
\cite[Question~6.2, p.~34]{GenevoisSquier}, \cite[Question~6.2, p.~111]{GenevoisSurvey}.
\Cref{sec:wreath} also gives a planar picture product $\Dit3$ with trivial letter
groups, isomorphic to the restricted wreath product $(\Z\wr\Z)\wr\Z$, that admits no injective
homomorphism from $\Fth$, is not residually finite and, for every field $k$ and every $d\in\N$,
admits no injective homomorphism to $\GL_d(k)$ (\cref{cor:iterated}).

If $a$ is empty, then $\Hpic[g]a$ is trivial (\cref{prop:structure}(b)).

\paragraph{The construction.} A finite model of a picture product reads a loop downwards: values in
a set $V$ enter at the top, each label acts on the value of its wire and each cell with rule $r$
replaces a tuple in $V^{\len{\lhs r}}$ by one in $V^{\len{\rhs r}}$. When every relation preserves
length these replacements can be bijections, and a reduced loop prescribes at each cell which tuple
goes where; completing the prescriptions to bijections gives an action of $\Amb a$ that detects the
loop, which is the core of the proofs of \cref{thm:C,thm:D} (\cref{sec:finite}). For a finite state
set $V$ with $\card V>1$, unequal arities give tuple spaces of different cardinalities. The finite
models of \cref{thm:A,thm:B} therefore use spaces split into levels whose sizes are matched along a
positive integral flow through the cells of the loop, with local tables for every rule
(\cref{sec:tables}). The level table of a rule matches level $j$ on the input side with level $j+1$
on the output side for every $j<M$, and the dimensions of consecutive levels may differ. Replication in configurations
gives every level the same total mass, so the level left unmatched on either side carries the
fraction $1/(M+1)$ of the model, and the partial bijection extends to a permutation of the whole
model (\cref{lem:local}). Separate selector coordinates with $N$ values let two cells use the same
auxiliary factor only on the fraction $1/N$ of the model (\cref{lem:interchange}). Over a field the same tables carry matrices, and a reading on
prescribed columns gives a lower bound for the rank while the genuine label matrices control the
relations on the whole space (\cref{sec:columns,sec:transport}). Genevois splits diagram products as
semidirect products $\Gamma\rtimes D(P,w)$ with $\Gamma$ a graph product of letter groups, in the
braided geometry under a condition $(+)$ \cite[Theorem~3.29]{GenevoisThompson}, and without $(+)$ in
the planar geometry \cite[Theorem~10.58]{GenevoisQuasi}, \cite[Theorem~4.45, p.~101]{GenevoisSurvey}
and in the planar and annular geometries \cite[Theorem~3.40]{GenevoisThompson}; he decomposes every
braided, planar or annular diagram group as an extension of a subgroup of a right-angled Artin group
by a subgroup of Thompson's group $V$, $\Fth$ or $T$ respectively
\cite[Theorem~5.1, p.~34]{GenevoisThompson}, and notes that planar picture products coincide with
the diagram products of Guba and Sapir \cite[Remark~3.41, p.~30]{GenevoisThompson}. Existing closure
results apply to graph wreath products of a sofic group with a sofic graph action of a sofic group
\cite[Theorem~1.12]{GPK}, their sofic actions being actions of countable discrete groups on countable
graphs \cite[Definition~1.1]{GPK}, or to semidirect products $\Delta\rtimes_\beta\Gamma$ of sofic
groups equipped with sofic actions by automorphisms in the sense of Alekseev and Bradford
\cite[Theorem~1.1]{AB}. Our main contribution is a direct approximation construction for picture
products with arbitrary nonempty relation sides and arbitrary reachable letter groups. It proves
both the permutation criterion of \cref{thm:A} and the fieldwise rank-metric criterion of
\cref{thm:B} without an approximation hypothesis on an induced action. For length-preserving
presentations the same occurrence patterns give exact finite actions and local embeddings
(\cref{thm:C,thm:D}). The wreath products of \cref{sec:wreath} are planar picture products
identified with $A\wr\Z$ and with iterated wreath products in \cref{prop:wreath}, and their
properties bear on the two questions of Genevois reported after \cref{thm:D}.

\paragraph{Earlier work.} Chaudkhari, Juschenko and Muliarchyk prove that Thompson's groups $\Fth$,
$T$ and $V$ are sofic, hyperlinear and not permutation stable \cite[Corollary~1.2]{CJM}, by
permutations of finite sets of rooted graphs with two labelled outgoing edges at each vertex that
simulate the generators of $\Fth$ and of $V$ \cite[\S1.1]{CJM}, $T$ being a subgroup of $V$; further
Thompson-like groups are in \cite[Corollary~6.4]{CJM}. For unlabelled planar diagram groups Genevois
proves that the Squier complex $S(P,w)$ is special if there are no nonempty words $u,v,p$ with
$w=uv$, $u=up$ and $v=pv$ modulo $P$ \cite[Corollary~3.7]{GenevoisSquier}, and he embeds $D(P,w)$
into a right-angled Artin group, so that it is linear and residually finite, under further
combinatorial conditions \cite[Corollary~3.11]{GenevoisSquier}.

\paragraph{Outline.} \Cref{sec:defs} gives the definitions, the evaluation lemma
(\cref{lem:evaluation}) and the base-change lemma (\cref{prop:structure}). \Cref{sec:loops} reduces
a finite test of $\Hpic[g]a$ to a reduced loop (\cref{lem:support}) and finitely many ambient
relators (\cref{lem:relators}). \Cref{sec:finite} proves \cref{thm:C,thm:D}. \Cref{sec:tables}
builds the common finite-level construction, and \cref{sec:perm} proves \cref{thm:A}.
\Cref{sec:columns,sec:transport} construct the matrix readings, estimate their relations and prove
\cref{thm:B}.
\Cref{sec:wreath} treats the wreath products (\cref{prop:wreath}). \Cref{app:squier} proves the
identifications used in \cref{sec:wreath} (\cref{lem:identification}) and compares planar picture
products with vertex groups of Squier groupoids (\cref{prop:squier}).

\paragraph{Formal verification.} \Cref{thm:A,thm:B} are parts of the result \texttt{R0507} and
\cref{thm:C,thm:D} of the result \texttt{R0508} of batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0190}{\texttt{B0190}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, and \cref{prop:wreath} consists of the results
\texttt{R0536} and \texttt{R0537} and \cref{prop:squier} is the result \texttt{R0538} of batch
\href{https://github.com/clareLab/math/tree/\revW/batches/B0196}{\texttt{B0196}} (commit
\href{https://github.com/clareLab/math/tree/\revW}{\texttt{\StrLeft{\revW}{8}}}) of the same repository. The Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0070/lean}{\texttt{papers/P0070/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0070/lean-wreath}{\texttt{papers/P0070/lean-wreath}}
of \cite{li2026math} restate these results in Lean~4 with Mathlib and prove from declarations of
the two batches the statements that \cref{app:lean} assigns to them. \Cref{app:lean} lists the
declarations of every numbered statement.

}

\section{Pictures and base change}\label{sec:defs}


The natural numbers $\N$ contain $0$ and $\nset n=\{0,\dots,n-1\}$. A list $w$ has entries
$w_0,\dots,w_{\len w-1}$, and $x\in w$ means that $x$ is an entry of $w$. Subtraction in $\N$ is
truncated, and products of permutations act with the rightmost factor first.

\begin{definition}\label{def:presentation}
A \emph{presentation} $P$ over an alphabet $\alpha$ consists of a set $N_P$ of \emph{names} and
lists $\lhs r,\rhs r$ over $\alpha$ for $r\in N_P$. A \emph{signed rule} is a pair $(r,\pm)$ with
$r\in N_P$; $\inw(r,+)=\outw(r,-)=\lhs r$ and $\outw(r,+)=\inw(r,-)=\rhs r$. The
\emph{geometries} are $\gsym$ (symmetric), $\gann$ (annular) and $\gpl$ (planar).
\end{definition}

\begin{definition}\label{def:diagram}
Let $G=(G_x)_{x\in\alpha}$ be groups and $a,b$ lists. A \emph{diagram} $D\colon a\to b$ consists of
$m\in\N$ \emph{cells} with signed rules $\rho_i$ ($i\in\nset m$), a letter-preserving bijection
$\partial\colon\Src(D)\to\Tgt(D)$ and labels $\lambda(s)=(x_s,h_s)$, $x_s$ the letter of $s$ and
$h_s\in G_{x_s}$, such that some $\hgt\colon\nset m\to\N$ has $\hgt(i)<\hgt(i')$ whenever
$\partial(i,j)=(i',j')$. Here, with $\sigma(\ast)=a$, $\sigma(i)=\outw(\rho_i)$, $\tau(\ast)=b$ and
$\tau(i)=\inw(\rho_i)$, the \emph{source} (\emph{target}) \emph{sites} are the pairs $(o,j)$ with
$o\in\{\ast\}\sqcup\nset m$ and $j<\len{\sigma(o)}$ ($j<\len{\tau(o)}$), with letter $\sigma(o)_j$
($\tau(o)_j$). The \emph{edges} of $D$ are its source sites, $\Ed(D)=\Src(D)$; a \emph{loop} at $a$
is a diagram $a\to a$.
\end{definition}

For a map $e$ of cells put $e(\ast)=\ast$ and $e(o,j)=(e(o),j)$; labels multiply by
$(x,g)(x,h)=(x,gh)$.

\begin{definition}\label{def:relations}
Let $D\colon a\to b$ have cells $\nset m$, rules $\rho$, bijection $\partial$ and labels $\lambda$,
and similarly with primes or indices.
\begin{enumerate}[label=(\alph*)]
\item $D$ is \emph{isomorphic} to $D'$ if a bijection $e\colon\nset m\to\nset{m'}$ has
  $\rho'_{e(i)}=\rho_i$, $\partial'(es)=e(\partial s)$ and $\lambda'(es)=\lambda(s)$ for all $i,s$.
\item For $D_1\colon a\to b$, $D_2\colon b\to c$, $D\colon a\to c$, $D$ is a \emph{composite} of
  $D_1$ and $D_2$ if a bijection $e\colon\nset{m_1}\sqcup\nset{m_2}\to\nset m$ with restrictions
  $e_1,e_2$ preserves rules, $\partial(e_2s)=e_2(\partial_2s)$ and $\lambda(e_2s)=\lambda_2(s)$ for
  edges $s$ of $D_2$ at cells, and for $s\in\Src(D_1)$: $\partial(e_1s)=e_1(\partial_1s)$ and
  $\lambda(e_1s)=\lambda_1(s)$ if $\partial_1s$ is at a cell, while $\partial(e_1s)=e_2(\partial_2(\ast,j))$
  and $\lambda(e_1s)=\lambda_1(s)\lambda_2(\ast,j)$ if $\partial_1s=(\ast,j)$.
\item For $D,D'\colon a\to b$, $D'$ is a \emph{dipole deletion} of $D$ if there are cells $c_1,c_2$
  of $D$ with $\rho_{c_1}=(r,\pm)$, $\rho_{c_2}=(r,\mp)$ and an injection $e\colon\nset{m'}\to\nset m$
  with image $\nset m\setminus\{c_1,c_2\}$ and $\rho_{e(i)}=\rho'_i$, such that
  $\partial(c_1,j)=(c_2,j)$ and $h_{(c_1,j)}=1$ for every output of $c_1$, and for $s\in\Src(D')$:
  $\partial(es)=e(\partial's)$ and $\lambda'(s)=\lambda(es)$ if $\partial(es)$ is not at $c_1$, while
  $\partial(c_2,j)=e(\partial's)$ and $\lambda'(s)=\lambda(es)\lambda(c_2,j)$ if $\partial(es)=(c_1,j)$.
\end{enumerate}
\end{definition}

Diagrams are concatenated down the page, and we multiply labels downwards, both at concatenations
and at dipole deletions: at a seam of a composite, and at a deleted dipole, where an edge entering
$c_1$ at offset $j$ is continued by the edge leaving $c_2$ at offset $j$, the wire with upper label
$g$ and lower label $h$ receives $gh$.
\begin{center}
\begin{tikzpicture}[scale=0.55,>=stealth,every node/.style={font=\scriptsize}]
\draw (0,2.6) rectangle (2,3.4); \node at (1,3) {$c_1\colon(r,+)$};
\draw (0,0.6) rectangle (2,1.4); \node at (1,1) {$c_2\colon(r,-)$};
\draw[->] (1,4.6) -- node[right] {$g$} (1,3.4);
\draw[->] (0.5,2.6) -- node[left] {$1$} (0.5,1.4);
\draw[->] (1.5,2.6) -- node[right] {$1$} (1.5,1.4);
\draw[->] (1,0.6) -- node[right] {$h$} (1,-0.6);
\node at (4,2) {$\longmapsto$};
\draw[->] (6,4.6) -- node[right] {$gh$} (6,-0.6);
\end{tikzpicture}
\end{center}
This is the planar convention of Genevois \cite[p.~97]{GenevoisSurvey}. In
\cite[p.~10]{GenevoisThompson} and \cite[\S2.2, p.~7]{BGN} the displayed rule for a dipole assigns
$g_ih_i$ when the upper exterior wire is labelled $h_i$ and the lower one $g_i$, whereas their
concatenation convention multiplies the upper label first. We use the latter order consistently.
Thus the dipole formula in the notation of those passages is $h_ig_i$.

\begin{definition}\label{def:readable}
Let $g$ be a geometry.
\begin{enumerate}[label=(\alph*)]
\item A map $\pi\colon\N\to\N$ is \emph{allowed} for $g$ on $n$ points if $g=\gsym$, if $g=\gann$
  and $\pi(i)=(i+k)\bmod n$ for some $k$ and all $i<n$, or if $g=\gpl$ and $\pi(i)=i$ for all
  $i<n$. A \emph{rearrangement} of $c$ in $g$ is a permutation
  of $c$ ($\gsym$), a list $\rot_kc$ with $k\in\N$ ($\gann$), or $c$ itself ($\gpl$); for $c\ne[]$
  the list $\rot_kc$ is $c$ with its first $k\bmod\len c$ entries moved to the end, and
  $\rot_k([])=[]$.
\item \emph{Reachability} $a\reach g c$ is the least relation with $a\reach g a$ such that
  $a\reach g x\,\inw(\rho)\,y$ implies $a\reach g x\,\outw(\rho)\,y$ for all lists $x,y$ and signed
  rules $\rho$, and $a\reach g c$ implies $a\reach g c'$ for each rearrangement $c'$ of $c$ in $g$.
\item A diagram $D\colon a\to c$ is a \emph{permutation diagram} for $\pi$ if it has no cells and
  $\partial(\ast,j)=(\ast,\pi(j))$ for every valid source offset $j$. It is
  \emph{elementary} if for some lists $x,y$ and signed rule $\rho$, with $p=\len{\inw(\rho)}$ and
  $q=\len{\outw(\rho)}$, $a=x\,\inw(\rho)\,y$, $c=x\,\outw(\rho)\,y$, $D$ has one cell, with rule
  $\rho$, all $h_s=1$, $\partial(0,j)=(\ast,\len x+j)$ for every valid source offset $j$ of the
  cell, and for every valid source offset $j$ of the top row $\partial(\ast,j)$ is $(\ast,j)$ for
  $j<\len x$, $(0,j-\len x)$ for $\len x\le j<\len x+p$ and $(\ast,j-p+q)$ for $j\ge\len x+p$.
\item The \emph{readable} diagrams in $g$ form the least class that contains the elementary
  diagrams and the permutation diagrams $a\to c$ for maps allowed for $g$ on $\len a$ points, and
  that contains every composite of two of its members.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:groups}
The \emph{ambient group} $\Amb a$ is generated by the classes $\cls D$ of the loops $D$ at $a$
subject to $\cls D=\cls{D'}$ if $D$ is isomorphic to $D'$ or $D'$ is a dipole deletion of $D$, and
$\cls{D_1}\cls{D_2}=\cls D$ if $D$ is a composite of $D_1$ and $D_2$; it is the quotient of the free
group $\Fr{\text{loops at }a}$ by the normal closure of these relators. The \emph{picture product}
$\Hpic[g]a\le\Amb a$ is generated by $\cls D$ for the loops $D$ at $a$ readable in $g$, with
inclusion $\iota_a$; $\Hpic[g,1]a$ is formed with the trivial group $\Unit$ at every letter. For
$l\in\prod_{i<\len a}G_{a_i}$ the \emph{straight} loop has no cells, $\partial(\ast,i)=(\ast,i)$ and
$\lambda(\ast,i)=(a_i,l_i)$, and the homomorphism $\str_a\colon\prod_{i<\len a}G_{a_i}\to\Hpic[g]a$
sends $l$ to its class.
\end{definition}

\begin{definition}\label{def:reduced}
A diagram $D\colon a\to b$ is \emph{supported} in $g$ if for every edge $s$ some $c$ with
$a\reach g c$ has $x_s\in c$. A loop $L$ at $a$ is \emph{reduced} in $g$ if it is supported in $g$,
$\cls L\ne1$ in $\Amb a$, and no diagram is a dipole deletion of $L$.
\end{definition}

\begin{definition}\label{def:approximation}
Let $H$ be a group and $k$ a field.
\begin{enumerate}[label=(\alph*)]
\item $H$ is \emph{sofic} if for every finite $F\subseteq H$ and real $\varepsilon>0$ there are
  $m>0$ and a map $\sigma\colon H\to\Sym(\nset m)$ with $\sigma(1)=1$,
  $\card{\{x:\sigma(gh)x\ne\sigma(g)\sigma(h)x\}}\le\varepsilon m$ for all $g,h\in F$, and
  $\card{\{x:\sigma(g)x=x\}}\le\varepsilon m$ for all $g\in F\setminus\{1\}$.
\item $H$ is \emph{linear sofic} over $k$ if there is $c\colon H\to\R$ with $c(g)>0$ for $g\ne1$
  such that for every finite $F\subseteq H$ and real $\varepsilon>0$ there are $n>0$ and a map
  $\theta\colon H\to\GL_n(k)$ with $\theta(1)=I$,
  $\rk(\theta(gh)-\theta(g)\theta(h))\le\varepsilon n$ for all $g,h\in F$, and
  $c(g)n\le\rk(\theta(g)-I)$ for all $g\in F\setminus\{1\}$.
\item $H$ is \emph{locally embeddable into finite groups} (LEF) if for every finite $F\subseteq H$
  there are a finite group $K$ and a map $f\colon H\to K$ with $f(1)=1$, $f(gh)=f(g)f(h)$ for all
  $g,h\in F$, and $f$ injective on $F$.
\item $H$ is \emph{residually finite} (RF) if the intersection of its normal subgroups of finite
  index is $\{1\}$.
\end{enumerate}
\end{definition}

For a property $\mathcal C$ of groups, $\Rall a{\mathcal C}$
states that $G_x$ has $\mathcal C$ for every $c$ with $a\reach g c$ and every $x\in c$; we write
$\Sof$, $\LSof k$, $\RF$ and $\LEF$ for the four properties above.

If $N_P$ is empty, every entry of a list reachable from $a$ is an entry of $a$, so by
\cref{thm:A,thm:B,thm:C} the group $\Hpic[g]a$ is sofic, RF or LEF exactly when $G_x$ is so for
every $x\in a$, and, for every field $k$, linear sofic over $k$ exactly when $G_x$ is linear sofic
over $k$ for every $x\in a$.

Fix $P$, $G$ and a geometry $g$. An \emph{interpretation} consists of a nonempty set $V$, a
homomorphism $\varphi_x\colon G_x\to\Sym(V)$ for every letter $x$ and a bijection
$T_r\colon V^{\len{\lhs r}}\to V^{\len{\rhs r}}$ for every name $r$; put $T_{(r,+)}=T_r$ and
$T_{(r,-)}=T_r^{-1}$, a bijection $V^{\len{\inw(\rho)}}\to V^{\len{\outw(\rho)}}$. A diagram
$D\colon a\to b$ \emph{evaluates} $z\in V^{\len a}$ to $y\in V^{\len b}$ if there are maps
$u\colon\Src(D)\to V$ and $v\colon\Tgt(D)\to V$ with $u(\ast,i)=z_i$, $v(\ast,j)=y_j$,
\begin{equation}\label{eq:loops-eval}
v(\partial s)=\varphi_{x_s}(h_s)^{-1}\,u(s)\quad(s\in\Src(D)),\qquad
\bigl(u(i,j)\bigr)_j=T_{\rho_i}\bigl((v(i,j))_j\bigr)\quad(i\in\nset m).
\end{equation}

\begin{lemma}\label{lem:evaluation}
Let $a$ be a list.
\begin{enumerate}[label=(\alph*)]
\item For every interpretation and every diagram $D\colon a\to b$ there is a bijection
  $\mathrm{ev}_D\colon V^{\len a}\to V^{\len b}$ such that $D$ evaluates every $z$ to
  $\mathrm{ev}_D(z)$, and $y=\mathrm{ev}_D(z)$ whenever $D$ evaluates $z$ to $y$. There is a
  homomorphism $\Phi\colon\Amb a\to\Sym(V^{\len a})$ with $\Phi(\cls D)=\mathrm{ev}_D^{-1}$ for every
  loop $D$ at $a$.
\item If $\lhs r$ and $\rhs r$ are nonempty for every name $r$, the homomorphism $\str_a$ is
  injective.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induction on height constructs $u,v$ in \eqref{eq:loops-eval} from $z$ and shows that $y$ is
determined. If there are cells, reverse their order using $H-\hgt$, where $H$ is their maximum
height; reversed edges, $\varphi(h)$ and $T_{\rho_i}^{-1}$ then compute $z$ from $y$. At a dipole
deletion $c_2$ outputs the input tuple of $c_1$, and along a bypass with labels $h$ above and $h'$
below
\begin{equation}\label{eq:loops-bypass}
\varphi(h')^{-1}\varphi(h)^{-1}=\varphi(hh')^{-1},
\end{equation}
so dipole deletion and isomorphism keep evaluations. Using \eqref{eq:loops-bypass} on the seam gives
$\mathrm{ev}_D=\mathrm{ev}_{D_2}\circ\mathrm{ev}_{D_1}$ for a composite $D$ of $D_1$ and $D_2$, so
$\cls D\mapsto\mathrm{ev}_D^{-1}$ kills all relators.

(b) Fix $i<\len a$, put $q=a_i$, $V=G_q^{\N}$, let $\varphi_q(h)$ multiply every entry on the left
by $h$ and $\varphi_x=1$ for $x\ne q$. For $n>0$ the interlacing
$(f_0,\dots,f_{n-1})\mapsto(j\mapsto f_{j\bmod n}(\fl{j/n}))$ is a bijection $V^n\to V$; let $T_r$
be the interlacing for $\lhs r$ followed by the inverse one for $\rhs r$. A straight loop with labels
$l$ has $\mathrm{ev}(w)_i=\varphi_{a_i}(l_i)^{-1}w_i$. If $\str_a(l)=\str_a(k)$, equality under
$\Phi$ implies equality of the inverse permutations, hence of the evaluations; evaluating these at
the constant tuple $1$ gives $l_i^{-1}=k_i^{-1}$.
\end{proof}

\begin{lemma}\label{prop:structure}
Let $a$ be a list.
\begin{enumerate}[label=(\alph*)]
\item For every list $b$, $a\reach g b$ if and only if some diagram $a\to b$ is readable in $g$.
\end{enumerate}
Assume moreover that $\lhs r$ and $\rhs r$ are nonempty for every name $r$.
\begin{enumerate}[label=(\alph*),resume]
\item The group $\Amb{[]}$ is trivial, and hence so is $\Hpic[g]{[]}$.
\item An element $x\in\Amb a$ lies in $\Hpic[g]a$ if and only if $x=\cls D$ for some loop $D$ at $a$
  readable in $g$.
\item For every $b$ with $a\reach g b$ there are isomorphisms $E\colon\Amb b\to\Amb a$ and
  $e\colon\Hpic[g]b\to\Hpic[g]a$ with $E\iota_b=\iota_ae$ such that $e\circ\str_b$ is injective;
  for every $x\in b$, if $\Hpic[g]a$ is sofic then $G_x$ is sofic, and for every field $k$, if
  $\Hpic[g]a$ is linear sofic over $k$ then so is $G_x$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step (Concatenation and paths).} Any $D_1\colon a\to b$ and $D_2\colon b\to c$ have a
composite: on the cells $\nset{m_1}\sqcup\nset{m_2}$ continue each edge of $D_1$ ending at
$(\ast,j)$ by $\partial_2(\ast,j)$ with the product label, keep the other edges, and raise the
heights of $D_2$ above those of $D_1$. Hence readability composes, and as straight loops compose
coordinatewise, $\str_a$ is a homomorphism. Induction on $a\reach g b$, composing with an elementary
diagram at a rewrite and with a permutation diagram at a rearrangement, and induction on readability
in the other direction give~(a); for $n=\len c>0$ the rearrangement $c\mapsto\rot_kc$ is realised by
sending offset $i$ to $(i+n-(k\bmod n))\bmod n$, and for $n=0$ by the empty permutation. A cell of
least height in $D\colon[]\to b$ would receive at its nonempty input word an edge from the empty
top; so a loop at $[]$ has no sites, is a composite of itself with itself, and $\cls D=1$, which
is~(b).

\emph{Step (Reductions and base change).} Let $(x,h)$ act on
$\Omega=((\{\ast\}\sqcup\N)\times\N)\times\prod_xG_x$ by left multiplication in the coordinate $x$.
An \emph{incidence system} of $D$ assigns values in $\Omega$ to all sites, the value at each source
$s$ being $(x_s,h_s)$ applied to the value at $\partial s$. If every incidence system of $D'$ pulls
back to one of $D$ along a rule-preserving bijection of cells, then $D$ is isomorphic to $D'$, as
the values $((o,j),1)$ at the targets of $D'$ recover addresses and labels. A composite has the
incidence systems of its pieces with a common seam row, whence associativity and a unit up to
isomorphism. A deletion inside either factor remains a deletion in the composite. The two cells of a
dipole remain a dipole after composition on either side. Away from the seam the deletion has the
original reconnection. At a seam the two possible reconnections multiply the same labels in the same
order, with equality following from $(gh)k=g(hk)$. Chains of isomorphisms and deletions
(\emph{reductions}) between loops give equal classes. Reversing the factors of a readable $D$ gives
a readable $K$ with $DK$ reducing to the identity from the seam outwards, so the classes of readable
loops contain $1$ and are closed under products and inverses, which is~(c). Induction on $a\reach g b$ gives readable $D\colon a\to b$ and
$K\colon b\to a$ with $DK$ and $KD$ reducing to identities; as the intervening $KD$ reduces,
$\cls L\mapsto\cls{DLK}$ respects the three relations and is an isomorphism $E\colon\Amb b\to\Amb a$
with inverse $\cls L\mapsto\cls{KLD}$, whose restriction to readable loops is $e$. As $\str_b$ is injective by
\cref{lem:evaluation}(b), so is $e\circ\str_b$; placing $h\in G_{x}$ at a position $i$ with $b_i=x$
embeds $G_x$ into $\Hpic[g]a$ through it, and \cref{rem:inheritance} completes~(d).
\end{proof}

For planar diagram products at a positive base word, Genevois embeds the group of a letter by a
diagram from the base word to a word containing that letter, and shows that the products at two
positive words equal modulo the presentation are isomorphic
\cite[pp.~194--195, Corollary~10.10]{GenevoisQuasi}.

\section{Reduced representatives, occurrence patterns and finite tests}\label{sec:loops}


Fix $P$, $G$ and a geometry $g$. We colour each edge at both ends, the lower colour recording whether
the label is $1$. For $D\colon a\to b$ with $m$ cells and $o\in\{\ast\}\sqcup\nset m$ let
\begin{align*}
\pat^0(o)&=\{(j,(s,0)):s=(o,j)\in\Src(D)\},\\
\pat^1(o)&=\{(j,(s,\beta)):s\in\Src(D),\ \partial s=(o,j),\ \beta=0\iff h_s=1\}.
\end{align*}

\begin{lemma}\label{lem:support}
Let $a$ be a list.
\begin{enumerate}[label=(\alph*)]
\item Every diagram $a\to b$ readable in $g$ is supported in $g$.
\end{enumerate}
Assume moreover that $\lhs r$ and $\rhs r$ are nonempty for every name $r$.
\begin{enumerate}[label=(\alph*),resume]
\item For every $x\in\Hpic[g]a$ there is a loop $D$ at $a$, supported in $g$, with
  $\iota_ax=\cls D$, such that no diagram is a dipole deletion of $D$.
\item There is a map $\theta\colon\Hpic[g]a\to\Fr{\text{loops at }a}$ with $\theta(1)=1$, whose
  composite with the quotient map onto $\Amb a$ is $\iota_a$, and with $\theta(x)=\mathrm{of}(L)$, the
  generator of the free group given by a loop $L$ reduced in $g$, whenever $x\ne1$.
\item For every diagram $D\colon a\to b$ the maps $i\mapsto\pat^0(i)$ and $i\mapsto\pat^1(i)$ on its
  cells are injective. If $L$ is a loop at $a$ reduced in $g$, then:
  \begin{enumerate}[label=(\roman*)]
  \item $\pat^0(\ast)\not\subseteq\pat^1(\ast)$;
  \item $\pat^0(i)\not\subseteq\pat^1(j)$ for all cells $i,j$ with $\rho_i=(r,\pm)$ and
    $\rho_j=(r,\mp)$;
  \item for every name $r$ and sign $\beta$ the map $\pat_{r,\beta}$ sending a cell $i$ with
    $\rho_i\in\{(r,+),(r,-)\}$ to $\pat^1(i)$ if $\rho_i=(r,\beta)$ and to $\pat^0(i)$ otherwise
    is injective.
  \end{enumerate}
  Moreover, for such $L$, every set $C$ and maps $c\colon C\to\Src(L)\times\{0,1\}$, $u\colon\Src(L)\to C$ and
  $v\colon\Tgt(L)\to C$ with $\{(j,c(u(o,j)))\}_j=\pat^0(o)$ and $\{(j,c(v(o,j)))\}_j=\pat^1(o)$
  for every $o$, we have $(u(\ast,j))_j\ne(v(\ast,j))_j$, and for every $r,\beta$ the map sending
  such a cell $i$ to $(v(i,j))_j$ if $\rho_i=(r,\beta)$ and to $(u(i,j))_j$ otherwise is injective.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Top edges carry letters of $a$, and by induction on readability the outputs of each cell lie in a word reachable from $a$: one
rewrite for an elementary diagram, and \cref{prop:structure}(a) for the lower part of a composite.

(b) By \cref{prop:structure}(c) and part~(a) of this lemma some supported loop represents $\iota_ax$; take one, $D$,
with the least number of cells. A dipole deletion of $D$ would be supported, represent $\iota_ax$ and have fewer cells. (c) Put $\theta(1)=1$ and
$\theta(x)=\mathrm{of}(D)$ for $D$ chosen as in~(b) when $x\ne1$; then $\cls D=\iota_ax\ne1$, so $D$ is reduced.

(d) As $\outw(\rho_i)\ne[]$, $(0,((i,0),0))\in\pat^0(i)$, which lies in $\pat^0(j)$ only if $j=i$.
As $\inw(\rho_i)\ne[]$, $(i,0)=\partial s$ for some $s$, and $(0,(s,\beta))\in\pat^1(i)$ for one
$\beta$; it lies in $\pat^1(j)$ only if $(j,0)=\partial s=(i,0)$. For reduced $L$
suppose $\pat^0(i)\subseteq\pat^1(j)$ with opposite rules. For every output $s=(i,k)$ of $i$,
$(k,(s,0))\in\pat^1(j)$ gives $\partial s=(j,k)$ and $h_s=1$, the conditions of
\cref{def:relations}(c) on $c_1=i$, $c_2=j$:
\begin{center}
\begin{tikzpicture}[scale=0.55,>=stealth,every node/.style={font=\scriptsize}]
\draw (0,2.6) rectangle (4,3.4); \node at (2,3) {$i\colon(r,+)$};
\draw (0,0.2) rectangle (4,1.0); \node at (2,0.6) {$j\colon(r,-)$};
\draw[->] (1,2.6) -- (1,1.0); \node[left] at (1,2.25) {$(s_0,0)$};
\node[left] at (1,1.35) {$(t_0,\beta_0)=(s_0,0)$};
\draw[->] (3,2.6) -- (3,1.0); \node[right] at (3,2.25) {$(s_1,0)$};
\node[right] at (3,1.35) {$(t_1,\beta_1)=(s_1,0)$};
\end{tikzpicture}
\end{center}
the upper colours $(s_k,0)$ of the outputs of $i$ form $\pat^0(i)$, the lower colours
$(t_k,\beta_k)$ of the inputs of $j$ form $\pat^1(j)$, and the inclusion forces
$t_k=s_k$ and $\beta_k=0$. So $i,j$ form a dipole, and continuing each edge into $i$ at offset
$k$ by the edge leaving $j$ at offset $k$, with the product label, gives a dipole deletion of $L$,
contradicting reducedness. If $\pat^0(\ast)\subseteq\pat^1(\ast)$, every top edge goes straight down with label
$1$; a cell of least height would receive a top edge, so $L$ is isomorphic to $\mathrm{straight}(1)$
and $\cls L=1$. If $\pat_{r,\beta}(i)=\pat_{r,\beta}(j)$, the first assertion gives $i=j$ when the
signs of $\rho_i,\rho_j$ agree; when $\rho_i=(r,\beta)$ and $\rho_j$ has the opposite sign,
$\pat^0(j)=\pat^1(i)$ contradicts the inclusion just excluded. Finally, equal tuples of values in
$C$ have equal colour sets, hence equal patterns, which the preceding assertions exclude.
\end{proof}

For permutations $p,q$ of a finite set let $\dH(p,q)$ be the number of points where they differ.
A map $\lambda\colon\Fr X\to\R$ is an \emph{invariant length} if $\lambda(1)=0$,
$\lambda(w^{-1})=\lambda(w)$, $\lambda(vw)\le\lambda(v)+\lambda(w)$ and $\lambda(vwv^{-1})=\lambda(w)$.

\begin{lemma}\label{lem:relators}
\begin{enumerate}[label=(\alph*)]
\item Let $R\subseteq\Fr X$, $S$ a subgroup of $\langle X\mid R\rangle$ and $\theta\colon S\to\Fr X$
  a map lifting the inclusion. For every finite $F\subseteq S$ there are a finite $E\subseteq R$ and a
  real $C\ge1$ such that every invariant length $\lambda$ and real $\delta\ge0$ with $\lambda\le\delta$
  on $E$ satisfy $\lambda(\theta(x)\theta(y)\theta(xy)^{-1})\le C\delta$ for all $x,y\in F$.
\item A group $H$ is sofic if for every finite $F\subseteq H$ and $h\in F\setminus\{1\}$ there is a
  real $c>0$ such that for every real $\varepsilon>0$ there are $m>0$ and
  $\sigma\colon H\to\Sym(\nset m)$ with $\sigma(1)=1$, $\dH(\sigma(xy),\sigma(x)\sigma(y))\le
  \varepsilon m$ for $x,y\in F$, and $\card{\Fix\sigma(h)}\le(1-c)m$.
\item If $\lhs r,\rhs r$ are nonempty for every name $r$, then $\Hpic[g]a$ is sofic provided that for
  every loop $L$ at $a$ reduced in $g$ and every finite set $E$ of defining relators of $\Amb a$ there
  is a real $c>0$ such that for every real $\varepsilon>0$ there are $m>0$ and a map $\sigma$ from
  loops at $a$ to $\Sym(\nset m)$ whose extension $\tilde\sigma$ to $\Fr{\text{loops at }a}$ has
  $\dH(\tilde\sigma(t),1)\le\varepsilon m$ for $t\in E$ and $\card{\Fix\sigma(L)}\le(1-c)m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The words $w$ with a finite $E_w\subseteq R$ and $C_w\ge0$ such that $\lambda(w)\le C_w\delta$
whenever $\lambda\le\delta$ on $E_w$ form a normal subgroup (unite the sets, add the constants),
containing $R$, hence each $\theta(x)\theta(y)\theta(xy)^{-1}$; unite their sets and take the largest
constant and $1$.

(b) Cartesian products of models add the normalised product defects and multiply the
fixed-point fractions; so for each of the $s=\card{F\setminus\{1\}}$ targets $h$ take $l_h\ge1$ copies of its
model at tolerance $\varepsilon/(sl_h)$, where $(1-\min(c_h,1))^{l_h}\le\varepsilon$, and the product
over all targets (the trivial model if $s=0$) satisfies \cref{def:approximation}(a), which is~(b).
For~(c), given $h\ne1$ let $\theta(h)=\mathrm{of}(L)$ with $\theta$ of \cref{lem:support}(c), take $E,C$
of~(a) and the model at tolerance $\varepsilon/C$; as $w\mapsto\dH(\tilde\sigma(w),1)$ is an invariant
length, $\tilde\sigma\circ\theta$ satisfies the hypothesis of~(b).
\end{proof}

\begin{remark}\label{rem:inheritance}
If $f\colon H\to K$ is an injective homomorphism, $k$ is a field and $K$ is sofic, linear sofic over
$k$, residually finite or LEF, then so is $H$, by restricting tests to $f(F)$ (with the separation
function $c\circ f$) or pulling back subgroups of finite index. If $H$ is residually finite, every
$h\in H$ has a normal subgroup $U$ of finite index with $hU=U$ if and only if $h=1$. Every
residually finite group and every LEF group is sofic, by \cref{lem:relators}(b) for a finite
quotient detecting $h$ or a local embedding on $F\cup\{1\}$, acting by left translation. For a
permutation $p$ of $m$ points with permutation matrix $\Pm p$, $\Pm pe_v=e_{p(v)}$, and every field
$k$, $\rk(\Pm p-I)=m-z(p)$ with $z(p)$ the number of orbits of $\langle p\rangle$,
as the kernel of $\Pm p-I$ consists of the vectors constant on these orbits; since
$2z(p)\le m+\card{\Fix p}$, $m\le2\rk(\Pm p-I)+\card{\Fix p}$. Hence if $H$ is sofic and $c<1/2$ is
real, then for every field $k$, finite $F\subseteq H$ and real $\varepsilon>0$ there are $n>0$ and
$\theta\colon H\to\GL_n(k)$ with $\theta(1)=I$, $\rk(\theta(gh)-\theta(g)\theta(h))\le\varepsilon n$
for $g,h\in F$ and $cn\le\rk(\theta(g)-I)$ for $g\in F\setminus\{1\}$: use the permutation matrices
of a sofic approximation at tolerance $\min(\varepsilon,1-2c)$ and $\rk(\Pm p-\Pm q)\le\dH(p,q)$.
In particular every sofic group is linear sofic over every field, with a constant separation
function $c\in(0,1/2)$.
\end{remark}

Stolz states that every sofic group is $k$-sofic for every field $k$ \cite[Proposition~4.3]{Stolz},
and Arzhantseva and P\u{a}unescu prove the case $k=\mathbb C$ by the same count of cycles \cite[Proposition~4.5 and its proof, p.~8]{AP}.

\section{Exact finite actions and LEF models}\label{sec:finite}


Throughout, $P$ has nonempty sides, $g$ is a geometry and $a$ a list. For an interpretation
$(V,\varphi,T)$ as in \cref{sec:defs}, $\Phi\colon\Amb a\to\Sym(V^{\len a})$ is the homomorphism of
\cref{lem:evaluation}(a); if maps $u\colon\Src(L)\to V$ and $v\colon\Tgt(L)\to V$ satisfy
\eqref{eq:loops-eval} for a loop $L$, then $\Phi(\cls L)$ sends $(v(\ast,j))_j$ to $(u(\ast,j))_j$.
The patterns are those defined before \cref{lem:support}.

\begin{proof}[Proof of \cref{thm:C} for residual finiteness and of \cref{thm:D}]
\emph{Step (necessity).} Let $a\reach g c$ and $x=c_i$. By \cref{prop:structure}(d) the isomorphism
$e\colon\Hpic[g]c\to\Hpic[g]a$ makes $e\circ\str_c$ injective; composed with the insertion of $G_x$
at position $i$ it is an injective homomorphism
$G_x\to\Hpic[g]a$. By \cref{rem:inheritance}, residual finiteness and local embeddability pass to
subgroups, and each implies soficity and linear soficity over every field. This proves (i) and (ii)
of \cref{thm:C}, both for $\RF$ and for $\LEF$, and the forward implications in (iii).

\emph{Step (an action detecting one loop).} Assume $\len{\lhs r}=\len{\rhs r}$ for all $r$ and
$\Rall a\RF$, and let $L$ be a reduced loop with labels $(x_s,h_s)$, $s\in\Ed(L)$. By support, $x_s$
is an entry of some $c$ with $a\reach g c$, so $G_{x_s}$ is residually finite: take $U_s=G_{x_s}$ if
$h_s=1$ and otherwise a normal subgroup of finite index with $h_s\notin U_s$. Then
$h_sU_s=1\iff h_s=1$. Let $q_s\colon G_{x_s}\to Q_s=G_{x_s}/U_s$ be the quotient map and
$V=\bigsqcup_{s\in\Ed(L)}Q_s$, a finite set. Let $\varphi_x(k)$ send $(s,z)$ to $(s,q_s(k)z)$ if
$x_s=x$ and fix it otherwise; this is a homomorphism $G_x\to\Sym(V)$. The set $\Ed(L)$ is nonempty,
since otherwise $\pat^0(\ast)=\emptyset\subseteq\pat^1(\ast)$, contrary to \cref{lem:support}(d); so
$V$ is nonempty.

Colour $V$ by $\kappa(s,z)=(s,\ind{z\ne1})$. Put $u(s)=(s,1)$ at every source site and
$v(\partial s)=\varphi_{x_s}(h_s)^{-1}(s,1)=(s,q_s(h_s)^{-1})$, which defines $v$ on all target sites
as $\partial$ is bijective. By the choice of $U_s$, $\kappa(u(s))=(s,0)$ and
$\kappa(v(\partial s))=(s,\ind{h_s\ne1})$, so $u$, $v$ and $\kappa$ satisfy the hypotheses of
\cref{lem:support}(d). Fix $r\in N_P$ and write $w_\pm(i)$ for the image of an occurrence $i$ of $r$
under the injective map of \cref{lem:support}(d) for the sign $\pm$; thus
$w_+(i)\in V^{\len{\lhs r}}$ is the row of $i$ on the side $\lhs r$ and
$w_-(i)\in V^{\len{\rhs r}}$ its row on the side $\rhs r$. As $\len{\lhs r}=\len{\rhs r}$, the
complements of the images of $w_+$ and $w_-$ have equal finite cardinality, so $w_+(i)\mapsto w_-(i)$
extends to a bijection $T_r$. Then $u(i,\cdot)=T_{\rho_i}(v(i,\cdot))$ for every cell $i$: if
$\rho_i=(r,+)$ both sides equal $w_-(i)$, and if $\rho_i=(r,-)$ both equal $w_+(i)$. So $u,v$ satisfy
\eqref{eq:loops-eval}, and $\Phi(\cls L)$ sends $v(\ast,\cdot)$ to $u(\ast,\cdot)$; these rows differ
by \cref{lem:support}(d), so $\Phi(\cls L)\ne1$. With $X=V^{\len a}$ and $f=\Phi$ we have
$\card X=\bigl(\sum_s\card{Q_s}\bigr)^{\len a}$, which is (ii) of \cref{thm:D}.

\emph{Step (sufficiency).} For $x\ne1$ in $\Hpic[g]a$, \cref{lem:support}(b) gives a supported loop
$L$ with $\cls L=\iota_ax$ and no dipole deletion; it is reduced, and its action has
$\Phi(\iota_ax)\ne1$. So $\Hpic[g]a$ is residually finite, completing (iii) of \cref{thm:C} for $\RF$.

\emph{Step (finite subsets).} If $\Hpic[g]a$ is residually finite, then $\Rall a\RF$ holds by (i).
For $x\ne y$ in a finite $F\subseteq\Hpic[g]a$, the loop of \cref{lem:support}(b) for $xy^{-1}$ is
reduced, and its action $\Phi_{x,y}$ has $\Phi_{x,y}(\iota_ax)\ne\Phi_{x,y}(\iota_ay)$. The product of
the $\Phi_{x,y}$ over the ordered pairs $(x,y)\in F^2$ with $x\ne y$ maps $\Amb a$ to a finite group
and is injective on $\iota_a(F)$, which is (i) of \cref{thm:D}.
\end{proof}

\begin{proposition}\label{prop:cosets}
Assume $\len{\lhs r}=\len{\rhs r}$ for every name $r$. Let $L$ be a loop at $a$ reduced in $g$, with
labels $(x_s,h_s)$, and let $H_s\le G_{x_s}$, $s\in\Ed(L)$, be subgroups of finite index such that
$h_s\in H_s$ only if $h_s=1$. Then there are a finite set $X$ with
$\card X=\bigl(\sum_{s\in\Ed(L)}\card{G_{x_s}/H_s}\bigr)^{\len a}$ and a homomorphism
$f\colon\Amb a\to\Sym(X)$ with $f(\cls L)\ne1$.
\end{proposition}

\begin{proof}
The step on an action detecting one loop in the proof above uses of $U_s$ only that $G_{x_s}$ acts on the finite set of
its left cosets and that $h_s$ fixes the coset $U_s$ only if $h_s=1$; it does not use $\Rall a\RF$.
Repeat it with $V=\bigsqcup_sG_{x_s}/H_s$, the group $G_x$ acting by left multiplication on the
summands of the $s$ with $x_s=x$, and $\kappa(s,z)=(s,\ind{z\ne H_s})$.
\end{proof}

\begin{corollary}\label{cor:degree}
Assume $\len{\lhs r}=\len{\rhs r}$ for every name $r$. Let $L$ be a loop at $a$ reduced in $g$, with
labels $(x_s,h_s)$, such that for every edge $s$ with $h_s\ne1$ some subgroup of finite index of
$G_{x_s}$ does not contain $h_s$. Let $\mu_s=1$ if $h_s=1$, and otherwise let $\mu_s$ be the least
index of a subgroup of finite index of $G_{x_s}$ not containing $h_s$. Then there are a finite set
$X$ with $\card X=\bigl(\sum_{s\in\Ed(L)}\mu_s\bigr)^{\len a}$ and a homomorphism
$f\colon\Amb a\to\Sym(X)$ with $f(\cls L)\ne1$.
\end{corollary}

\begin{proof}
Apply \cref{prop:cosets} with $H_s=G_{x_s}$ if $h_s=1$ and, if $h_s\ne1$, a subgroup of finite index
$\mu_s$ not containing $h_s$.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}, completed]
By the step on necessity in the proof of \cref{thm:C} for residual finiteness it remains to show that $\Hpic[g]a$ is locally embeddable
into finite groups when $\len{\lhs r}=\len{\rhs r}$ for all $r$ and $\Rall a\LEF$ holds.

\emph{Step (one element suffices).} Let $H$ be a group such that for all finite $F\subseteq H$ and
$x_0\ne1$ in $H$ some map $\tau$ from $H$ to a finite group has $\tau(1)=1$,
$\tau(yz)=\tau(y)\tau(z)$ for $y,z\in F$, and $\tau(x_0)\ne1$. Then $H$ is locally embeddable into
finite groups: given $F$, the product of such maps for $F^{\pm}=F\cup F^{-1}$ and the nonidentity
elements $yz^{-1}$ ($y,z\in F$) fixes $1$, is multiplicative on $F^{\pm}$ and is nontrivial at these
elements; as $\tau(yz^{-1})=\tau(y)\tau(z^{-1})$ and $\tau(z)\tau(z^{-1})=\tau(1)=1$, it is
injective on $F$.

\emph{Step (relabelling a finite test).} Fix $F$ and $x_0\ne1$; let $\theta$ be the section of
\cref{lem:support}(c), with $\theta(1)=1$ and $\theta(x_0)=\mathrm{of}(L)$ for a reduced loop $L$, and let the finite set
$E$ of defining relators of $\Amb a$ and $C\ge1$ be as in \cref{lem:relators}(a) for $S=\Hpic[g]a$
and $F$. For each relator in $E$ choose one witnessing pair or triple of diagrams, and let $T$ be
the union of their finite label sets. Let $f_x\colon G_x\to H_x$ be maps into groups with $f_x(1)=1$ and $f_x(hk)=f_x(h)f_x(k)$ whenever
$(x,h),(x,k)\in T$, and write $D^f$ for $D$ with every label $(x,h)$ replaced by $(x,f_x(h))$. Then
$D\mapsto D^f$ maps every relator in $E$ to a defining relator for the groups $H_x$, since
composition and dipole deletion multiply only labels of their own diagrams and ask $h=1$ only on
middle edges.

\emph{Step (finite local data).} For each letter $x$ let $F_x$ consist of $1$ and the $h$ with
$(x,h)\in T$ or $(x,h)$ a label of $L$. If $G_x$ is locally embeddable, take a finite group $H_x$ and
$f_x$ with $f_x(1)=1$, multiplicative on $F_x$ and injective on $F_x$; otherwise let $H_x=\Unit$ and
$f_x=1$. These maps preserve products on $T$, and $f_{x_s}(h_s)=1\iff h_s=1$ on every edge of $L$,
since $x_s$ is an entry of a reachable word by support.

\emph{Step (the action).} Repeat the step on an action detecting one loop for $L^f$ with
$V=\bigsqcup_{s\in\Ed(L)}H_{x_s}$, $\varphi_x\colon H_x\to\Sym(V)$ acting on the summand of $s$ by
left multiplication if $x_s=x$, the same colouring, $u(s)=(s,1)$ and $v(\partial s)=(s,f_{x_s}(h_s)^{-1})$. The colour of
$v(\partial s)$ is $(s,\ind{h_s\ne1})$, so the rows realise the patterns of the reduced loop $L$, and
the tables and \cref{lem:support}(d) give $\Phi(\cls{L^f})\ne1$ as there, for $\Phi$ defined on
the ambient group formed with the groups $H_x$; the argument uses the patterns of $L$ directly.

\emph{Step (zero error).} Let $\psi\colon\Fr{\text{loops at }a}\to\Sym(V^{\len a})$ send a loop $D$
to $\Phi(\cls{D^f})$. By the relabelling step $\psi$ is trivial on $E$. The function $\ell(w)=0$ if
$\psi(w)=1$ and $\ell(w)=1$ otherwise vanishes at $1$, is invariant under inversion and conjugation,
and is subadditive. Since $\ell\le0$ on $E$, \cref{lem:relators}(a) gives
$\ell(\theta(y)\theta(z)\theta(yz)^{-1})\le0$, that is $\psi\theta(yz)=\psi\theta(y)\psi\theta(z)$
for $y,z\in F$. Moreover $\psi\theta(1)=1$ and $\psi\theta(x_0)=\Phi(\cls{L^f})\ne1$. Thus
$\tau=\psi\circ\theta$ satisfies the hypothesis of the first step for $H=\Hpic[g]a$, with values in
the finite group $\Sym(V^{\len a})$.
\end{proof}

When every relation preserves length, \cref{thm:C,thm:D} apply to the trivial groups: in every
geometry $g$, the planar one included, $\Hpic[g,1]a$ is residually finite and LEF, and every finite
subset of $\Hpic[g,1]a$ is mapped injectively by some homomorphism from the ambient group formed with
$\Unit$ at every letter to a finite group. For arbitrary $G_x$ and relations preserving length,
$\Hpic[g]a$ is residually finite if and only if for every finite $F\subseteq\Hpic[g]a$ some
homomorphism $f$ from $\Amb a$ to a finite group makes $f\circ\iota_a$ injective on $F$: one direction
is \cref{thm:D}, and for the other take $F=\{1,x\}$ for $x\ne1$. If moreover $\Rall a\RF$ holds, then
for every $m\in\N$ and all loops $L_0,\dots,L_{m-1}$ at $a$ reduced in $g$, the edge $s$ of $L_i$ with
label $(x^i_s,h^i_s)$, there are normal subgroups $U_{i,s}$ of finite index in $G_{x^i_s}$ with
$h^i_sU_{i,s}=1$ if and only if $h^i_s=1$, a finite set $X$ with
$\card X=\sum_{i<m}\bigl(\sum_{s\in\Ed(L_i)}\card{G_{x^i_s}/U_{i,s}}\bigr)^{\len a}$ and a
homomorphism $f\colon\Amb a\to\Sym(X)$ with $f(\cls{L_i})\ne1$ for every $i<m$: by \cref{thm:C} the
group $\Hpic[g]a$ is residually finite, and $\Amb a$ acts on the disjoint union of the sets that
\cref{thm:D} gives for the loops $L_i$.

\section{The common finite-level construction}\label{sec:tables}


\emph{Flows, colours and blocks.} A map $z\colon\Src(\Delta)\to\N$ on $\Delta\colon a\to b$ is
\emph{balanced} if at every cell $i$ the sum of $z_s$ over the edges $s=(i,j)$ leaving $i$ equals
the sum over the edges with $\partial s=(i,j)$ entering $i$; a \emph{flow} is a balanced $z$ with
all $z_s>0$.
Let $L$ be a loop at $a$, $e=\card{\Ed(L)}$ and $K=6e$. A \emph{colour} is a pair $(s,\beta)$,
$s\in\Ed(L)$, $\beta\in\{0,1\}$. A cell $i$ has the input tuple
$c^-_i=(\partial^{-1}(i,j),\ind{h_{\partial^{-1}(i,j)}\ne1})_{j<\len{\inw\rho_i}}$ and the output
tuple $c^+_i=((i,j),0)_{j<\len{\outw\rho_i}}$; the boundary has the top tuple $c^+_\ast=((\ast,j),0)_{j<\len a}$ and the bottom tuple $c^-_\ast=(\partial^{-1}(\ast,j),\ind{h_{\partial^{-1}(\ast,j)}\ne1})_{j<\len a}$; if $\rho_i=(r,\pm)$, then $i$ is an
\emph{occurrence} of $r$ with tuples $(\kappa_i,\kappa'_i)$ on the sides $(\lhs r,\rhs r)$ equal
to $(c^-_i,c^+_i)$ for $(r,+)$ and $(c^+_i,c^-_i)$ for $(r,-)$. For sets $B(c)$ indexed by
colours put $\mathcal R(\kappa)=\{y:y_k\in B(\kappa_k)\text{ for all }k\}$. Given
$z\colon\Ed(L)\to\N$, finite $F_x\subseteq G_x$ and $\varepsilon>0$, a \emph{system of permutation
blocks} consists of $m>0$, maps $\psi_x\colon G_x\to\Sym(\nset m)$ with $\psi_x(1)=1$ and
$\dH(\psi_x(gh),\psi_x(g)\psi_x(h))\le\varepsilon m$ for $g,h\in F_x$, and pairwise disjoint sets
$B(s,\beta)\subseteq C=\Ed(L)\times\nset m$ with $\card{B(s,\beta)}\,K^{z_s}=em$ such that for
every edge $s$ and $(o,y)\in C$
\begin{equation}\label{eq:tables-image}
(o,\psi_{x_s}(h_s)^{-1}y)\in B(s,\ind{h_s\ne1})\iff(o,y)\in B(s,0).
\end{equation}

\emph{Level tables.} For finite $X,Y$ and $d\colon\nset{M+1}\to\N$ put
$\bar d=\bigsqcup_j\nset{d_j}$. A \emph{level table} from $X$ to $Y$ with dimensions $d$ is a set
$\Lambda$ with injections $\lambda\mapsto(x_\lambda,j_\lambda,\cdot)\in X\times\bar d$ and
$\lambda\mapsto(y_\lambda,j'_\lambda,\cdot)\in Y\times\bar d$ with
$\card X\,d_{j_\lambda}=\card Y\,d_{j'_\lambda}$, and levels $f_0,f_1$ such that the first
injection hits every point of level $\ne f_1$ and the second every point of level $\ne f_0$; its
\emph{reversal} exchanges the injections and $f_0,f_1$. For finite $C$ and $N>0$ put
$X_n=C^n\times\nset N^{n-1}$ and $d_{r,j}=\card{X_{\len{\lhs r}}}^j\card{X_{\len{\rhs r}}}^{M-j}$. A
\emph{rule model} over $C$ with parameters $N,M$ gives each name $r$ a level table $T_r$ from
$X_{\len{\lhs r}}$ to $X_{\len{\rhs r}}$ with dimensions $d_{r,\cdot}$; the table of $(r,+)$ is
$T_r$, that of $(r,-)$ its reversal. It \emph{prescribes} blocks $B$ on $C$ if for every
occurrence $i$ of a name $r$ in $L$ and $\lambda\in\Lambda_r$ the $C$-part of $y_\lambda$ lies in
$\mathcal R(\kappa'_i)$ if and only if the $C$-part of $x_\lambda$ lies in $\mathcal R(\kappa_i)$.

The dimensions satisfy $\card{X_{\len{\lhs r}}}\,d_{r,j}=\card{X_{\len{\rhs r}}}\,d_{r,j+1}$ for
$j<M$, the condition of a level table for an entry from level $j$ to level $j+1$. For example, if $\len{\lhs r}=1$, $\len{\rhs r}=2$, $\card C=2$, $N=2$ and $M=2$, then $\card{X_1}=2$,
$\card{X_2}=8$ and $(d_{r,0},d_{r,1},d_{r,2})=(64,16,4)$, and the balance reads
$2\cdot64=128=8\cdot16$ and $2\cdot16=32=8\cdot4$. Taken $4^{j+1}$ times, the level $X_1\times\nset{d_{r,j}}$
has $512$ points, and so has $X_2\times\nset{d_{r,j}}$ taken $4^j$ times:
$\card{X_1}\,d_{r,j}\,4^{j+1}=512=\card{X_2}\,d_{r,j}\,4^j$ for $j=0,1,2$. Moreover
$(M+1)\card{X_1}d_{r,j}$ and $(M+1)\card{X_2}d_{r,j}$ divide $(M+1)\cdot512=1536$; so $D=1536$ is a
common multiple, in the sense defined before \cref{lem:local}, for $W=X_1$ and for $W=X_2$ with one
factor of dimensions $d_{r,\cdot}$.

\begin{lemma}\label{lem:rectangles}
In (a), (b) and the second and third assertions of (c) assume that $\lhs r$ and $\rhs r$ are nonempty for every name $r$.
\begin{enumerate}[label=(\alph*)]
\item Every diagram $\Delta\colon a\to b$ has a flow.
\item Let $L$ be a reduced loop at $a$ in $g$, assume $\Rall a\Sof$, and let
  $z\colon\Ed(L)\to\N$ be positive, $F_x\subseteq G_x$ finite with $h_s\in F_{x_s}$ for every edge
  $s$, and $\varepsilon>0$. Then a system of permutation blocks for $(z,F,\varepsilon)$ exists.
\item Let $L$ be a loop at $a$, $B$ a system of permutation blocks for $(z,F,\varepsilon)$ and
  $n_L=K^{\sum_{j<\len a}z_{(\ast,j)}}$. Then $\card{\mathcal R(c^+_\ast)}\,n_L=\card C^{\len a}$. If
  $L$ is reduced in $g$, then $\mathcal R(c^+_\ast)\cap\mathcal R(c^-_\ast)=\emptyset$, and if
  moreover $z$ is balanced on $L$, $N>0$ and $M\in\N$, then some rule model over
  $\Ed(L)\times\nset m$ with parameters $N,M$ prescribes $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), every cell has entering and leaving edges, its rule having nonempty sides, so by induction on
a height of $\Delta$, downwards along entering edges and upwards along leaving edges, a path of edges
leads from the top to every cell and from every cell to the bottom. For an edge $s$ let $z^s$ count
the edges of a path from the top to the bottom through $s$ made of such paths and $s$. Every cell
passed receives one edge of the path and emits the next, so $z^s$ is balanced, and $z=\sum_sz^s$ is a
flow, since $z_s\ge z^s_s\ge1$.

For (c) write $z(s,\beta)=z_s$; as $\card{B(c)}K^{z(c)}=\card C$ for every colour, multiplication gives
$\card{\mathcal R(\kappa)}K^{\sum_kz(\kappa_k)}=\card C^n$ for every tuple $\kappa$ of length $n$, and
at $c^+_\ast$, whose entries have the edges $(\ast,j)$, this is the first assertion. If $L$ is reduced,
then by \cref{lem:support}(d) distinct occurrences of a name have distinct tuples on each side and
$c^+_\ast\ne c^-_\ast$; as no point lies in two blocks, rectangles of distinct tuples are disjoint.
Under balance, the edge of the $j$-th entry of $c^+_i$ is $(i,j)$ and that of $c^-_i$ is
$\partial^{-1}(i,j)$, so $\sum_kz(\kappa_{i,k})=\sum_kz(\kappa'_{i,k})$ for every occurrence $i$ of
$r$, and
\begin{equation}\label{eq:tables-balance}
\card{\mathcal R(\kappa_i)}\,\card C^{\len{\rhs r}}=\card{\mathcal R(\kappa'_i)}\,\card C^{\len{\lhs r}}.
\end{equation}
So the flow fixes densities: the rectangle of a tuple $\kappa$ fills the fraction
$K^{-\sum_kz(\kappa_k)}$ of $C^n$, and balance at a cell makes its input and output rectangles equally
dense, which lets a bijection between the levels of a table match the one with the other.
Fix $r$, put $Z=\nset N^{\len{\lhs r}-1}$, $Z'=\nset N^{\len{\rhs r}-1}$, $X=X_{\len{\lhs r}}$,
$Y=X_{\len{\rhs r}}$ and $d_j=d_{r,j}$. The cylinders $A_i=\mathcal R(\kappa_i)\times Z$ of the
occurrences $i$ of $r$ are pairwise disjoint, as are $A'_i=\mathcal R(\kappa'_i)\times Z'$, and
\eqref{eq:tables-balance} with the balance of the dimensions gives $\card{A_i}d_j=\card{A'_i}d_{j+1}$. Bijections
$A_i\times\nset{d_j}\to A'_i\times\nset{d_{j+1}}$ extend, the complements having equal size, to a
bijection $t_j\colon X\times\nset{d_j}\to Y\times\nset{d_{j+1}}$ with first entry of $t_j(x,\nu)$ in
$A'_i$ if and only if $x\in A_i$. Let $T_r$ have $\Lambda=\bigsqcup_{j<M}X\times\nset{d_j}$, first
injection $(j,x,\nu)\mapsto(x,j,\nu)$, second injection $t_j(x,\nu)$ placed at level $j+1$, $f_0=0$
and $f_1=M$; it is a level table, and the property of $t_j$ says that the model prescribes $B$.

For (b), the letters of edges of $L$ are sofic by $\Rall a\Sof$, as $L$ is supported, and
$\Ed(L)\ne\emptyset$ by \cref{lem:support}(d), so $K>0$. Sofic approximations of these $G_x$ on $F_x$
at tolerance $\min(\varepsilon,1/2)$, multiplied by trivial actions, reach a common degree $m$
divisible by $K^{\max z}$; put $\psi_x=1$ for the other letters, $q_s=\psi_{x_s}(h_s)^{-1}$ and
$\theta_s=em/K^{z_s}\le m/6$. If $h_s=1$, take disjoint $B_s(0),B_s(1)\subseteq\nset m$ of size
$\theta_s$. If $h_s\ne1$, then $2\card{\Fix q_s}\le m$, and a largest $\Omega$ with
$\Omega\cap q_s\Omega=\emptyset$ has $m\le3\card\Omega+\card{\Fix q_s}$, as a moved point outside
$\Omega\cup q_s\Omega\cup q_s^{-1}\Omega$ could be added; take $B_s(0)\subseteq\Omega$ of size
$\theta_s$ and $B_s(1)=q_sB_s(0)$. The sets $B(s,\beta)=\{s\}\times B_s(\beta)$ are pairwise disjoint,
have $\card{B(s,\beta)}K^{z_s}=em$ and satisfy \eqref{eq:tables-image}.
\end{proof}

For example, take the presentation $\Pst$ of \cref{sec:wreath}, any family $G$ on its letters, the
elementary diagrams $l_0\colon xz\to xyz$ of $(l,+)$ in the contexts $[]$, $z$ and $\bar r_0\colon
xyz\to xz$ of $(r,-)$ in the contexts $x$, $[]$, and a composite $L$ of $l_0$ and $\bar r_0$. Then
$L$ has two cells and $e=5$ edges: the top edges of the letters $x$ and $z$, the two output edges of
the cell of $l_0$ and the output edge of the cell of $\bar r_0$. The map with the values $2$ and
$1$ on the top edges of $x$ and $z$, $1$ on each output of the cell of $l_0$ and $2$ on the output of the cell
of $\bar r_0$ is a flow on $L$, as $1+1=2$ at the first cell and $2=1+1$ at the second. Its top sum
is $2+1=3$, so $K=6e=30$ and $n_L=(6e)^3=27000$.

\emph{Configurations.} Let $I$ be finite with $d_i\colon\nset{M+1}\to\N$ for $i\in I$, and $W$
finite. For $\xi=(\xi_i)_{i\in I}$ with $\xi_i\in\bar d_i$ of level $l_i$ put
\[
\mathcal C_D(W)=\Bigl\{(w,\xi,k):w\in W,\ k<\frac D{\delta_W(l)}\Bigr\},\qquad
\delta_W(l)=\card W\,(M+1)^{\card I}\prod_{i\in I}d_i(l_i),
\]
with natural division, which has value $0$ at denominator $0$, and $0^0=1$; $D$ is a \emph{common
multiple} for $W$ if every $\delta_W(l)$ divides $D$. Let
$f\colon T\to I$, $u_t\colon\Lambda_t\to X\times\bar d_{f(t)}$, $v_t\colon\Lambda_t\to Y\times\bar
d_{f(t)}$, and let $a\colon T\times X\times S\to W$, $b\colon T\times Y\times S\to W'$ be
bijections. A map $\Phi$ \emph{carries $u$ to $v$ along $(a,b)$} if
$\Phi(w,\xi,k)=(b(t,v_t(\lambda)_1,s),\xi',k)$, with $\xi'$ equal to $\xi$ except
$\xi'_{f(t)}=v_t(\lambda)_2$, whenever $w=a(t,u_t(\lambda)_1,s)$ and $\xi_{f(t)}=u_t(\lambda)_2$.

\begin{lemma}\label{lem:local}
Let $W$ be nonempty and $D$ a common multiple for $W$. Then $\card{\mathcal C_D(W)}=D$, and
$(M+1)\,\card{\{(w,\xi,k):l_{\phi(w)}=\tau(w)\}}=D$ for all maps $\phi\colon W\to I$,
$\tau\colon W\to\nset{M+1}$. If, with the notation of the definition, $W'$ is nonempty, $D$ is a
common multiple for $W'$, all $u_t,v_t$ are injective and $\card W\,d_{f(t)}(j)=\card{W'}\,d_{f(t)}(j')$
whenever $u_t(\lambda)$ has level $j$ and $v_t(\lambda)$ level $j'$, then some bijection
$\Phi\colon\mathcal C_D(W)\to\mathcal C_D(W')$ carries $u$ to $v$ along $(a,b)$ and $\Phi^{-1}$
carries $v$ to $u$ along $(b,a)$.
\end{lemma}

\begin{proof}
If $D=0$, all configuration sets are empty. Otherwise every $\delta_W(l)$ divides $D>0$, so all level dimensions are positive, and for fixed
$w$ and $l$ there are $\prod_id_i(l_i)\,D/\delta_W(l)=D/(\card W(M+1)^{\card I})$ configurations;
summing over all $w$ and $l$, respectively over the $(M+1)^{\card I-1}$ level maps $l$ with
$l_{\phi(w)}=\tau(w)$ for each $w$, gives the two counts. Call $(w,\xi)$ and $(w',\xi')$ related if
$w=a(t,u_t(\lambda)_1,s)$, $\xi_{f(t)}=u_t(\lambda)_2$, $w'=b(t,v_t(\lambda)_1,s)$ and $\xi'$ is $\xi$
with entry $f(t)$ replaced by $v_t(\lambda)_2$. As $a,b$ are bijective and $u_t,v_t$ injective, each
side of a related pair determines the other, and related pairs have equal denominators $\delta$ by
the hypothesis on dimensions, as only the factor $f(t)$ changes. So $(w,\xi,k)\mapsto(w',\xi',k)$ on related pairs is a partial bijection
between two sets of $D$ elements; any bijection $\Phi$ extending it carries $u$ to $v$, and $\Phi^{-1}$
carries $v$ to $u$, since every pair of the form in the definition for $(b,v)$ is the second entry of a
related pair.
\end{proof}

\emph{Cuts and readings.} Let $\Delta$ have cells $\nset{v_\Delta}$. A set $S$ of cells is a \emph{cut}
if $\partial(i,j)$ at a cell of $S$ implies $i\in S$; $i\notin S$ is \emph{ready} at $S$ if every
edge entering $i$ leaves the top or $S$. A \emph{cell order} from $S$ is a list
$(i_1,\dots,i_n)$ with $i_k$ ready at $S_{k-1}=S\cup\{i_1,\dots,i_{k-1}\}$ and $S_n=\nset{v_\Delta}$. The
\emph{frontier} $\Fro{S}$ consists of the edges leaving the top or $S$ and entering the
bottom or a cell outside $S$; $\Fro{\emptyset}$, $\Fro{\nset{v_\Delta}}$ are the positions of
$a$, $b$. Every set $S$ of cells has a cell order from $S$: if $S\ne\nset{v_\Delta}$, a cell
$i\notin S$ of least height is ready at $S$, since an edge entering $i$ leaves the top or a cell of
smaller height, which lies in $S$ by the choice of $i$, and a cell order from $S\cup\{i\}$ follows $i$; this ends, as there are finitely many
cells.

Let $\mathcal E$ be a finite set of loops at $a$, $V$ finite nonempty, $A$ a rule model over $V$
with parameters $N>0$, $M$, and $p(x,h)\in\Sym(V)$ for $h\in G_x$. Let $I$ consist of the pairs
$(r,t)$, $t\in\nset N$, $r$ the name of a cell of a member of $\mathcal E$, with
$d_{(r,t)}=d_{r,\cdot}$. For each $n\ge1$ fix once and for all a bijection
$\omega_n\colon\nset N\times\nset N^{n-1}\to\nset N^n$; the same bijections serve in every
occurrence and every diagram. Let $i$ be a cell of $\Delta\in\mathcal E$ with $\rho_i=(r,\pm)$,
$n=\len{\inw\rho_i}$ and $n'=\len{\outw\rho_i}$. For $\lambda$ in the table of $\rho_i$ write
$x_\lambda=(\bar x_\lambda,\varsigma_\lambda)\in V^n\times\nset N^{n-1}$ and similarly
$y_\lambda=(\bar y_\lambda,\varsigma'_\lambda)\in V^{n'}\times\nset N^{n'-1}$; in the coordinate formulas
below $x,y$ denote the first components. The \emph{cell table} of $i$ is the table of $\rho_i$ with
$f(t)=(r,t)$ and the coordinates
\[
(t,x,\varsigma)\mapsto\bigl(p_j^{-1}x_j,\ \omega_n(t,\varsigma)_j\bigr)_{j<n},\qquad
(t,y,\varsigma)\mapsto\bigl(y_j,\ \omega_{n'}(t,\varsigma)_j\bigr)_{j<n'}
\]
at the inputs and the outputs, where $p_j=p(x_s,h_s)$ for $s=\partial^{-1}(i,j)$; its \emph{excluded level} is $f_1$ of that table
(\cref{fig:tables-step}). A \emph{reading system} of size $D$ for $(\mathcal E,A,p)$ consists of: $D$
a common multiple for every $W_S=(V\times\nset N)^{\Fro{S}}$, $\Delta\in\mathcal E$, $S$ any set of
cells; a bijection $\epsilon\colon\mathcal C_D((V\times\nset N)^{\len a})\to\nset D$; and for each
$\Delta$ bijections $\iota_S\colon\mathcal C_D(W_S)\to\nset D$ and $\pi(S,i)\in\Sym(\nset D)$ such
that for every cut $S$ and $i$ ready at $S$ some bijection $\Phi_{S,i}\colon\mathcal
C_D(W_S)\to\mathcal C_D(W_{S\cup\{i\}})$ carries $u$ to $v$ along the coordinates of the cell table of
$i$ and the decompositions of $\Fro{S}$, $\Fro{S\cup\{i\}}$ into the inputs, respectively outputs,
of $i$ and the common rest $U$, and $\pi(S,i)^{-1}\iota_S=\iota_{S\cup\{i\}}\Phi_{S,i}$. The
\emph{reading} along a cell order $l=(i_1,\dots,i_{v_\Delta})$ from $\emptyset$ is
\begin{equation}\label{eq:tables-reading}
\sigma_\Delta(l)=\beta_0\,\pi(S_0,i_1)\pi(S_1,i_2)\cdots\pi(S_{v_\Delta-1},i_{v_\Delta})\,\beta_1^{-1},
\end{equation}
where $\beta_0=\epsilon\,\iota_\emptyset^{-1}$ and $\beta_1=\epsilon\,\gamma_*\,\iota_{\nset{v_\Delta}}^{-1}$, with $\gamma_*$ applying $p(x_s,h_s)\times\id$ at the bottom position of each
$s\in\Fro{\nset{v_\Delta}}$ in the first entry of a configuration. For a cell order
$l=(i_1,\dots,i_n)$ from a cut $S$ write $\pi(S,l)=\pi(S_0,i_1)\cdots\pi(S_{n-1},i_n)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.9cm,y=0.8cm,font=\footnotesize]
\draw[dashed] (0,3) -- (7,3) node[right]{$\Fro{S}$};
\draw[dashed] (0,0) -- (7,0) node[right]{$\Fro{S\cup\{i\}}$};
\draw (2,1.2) rectangle (5,1.8);
\node at (3.5,1.5) {$i$};
\draw (2.5,3.8) node[above]{$\zeta_0$} -- (2.5,1.8);
\draw (4.5,3.8) node[above]{$\zeta_{n-1}$} -- (4.5,1.8);
\node at (3.5,3.4) {$\cdots$};
\draw (2.3,1.2) -- (2.3,-0.8) node[below]{$\zeta'_0$};
\draw (4.7,1.2) -- (4.7,-0.8) node[below]{$\zeta'_{n'-1}$};
\node at (3.5,-0.4) {$\cdots$};
\foreach \u in {0.4,0.7,1.0} \draw[thin] (\u,3.8) -- (\u,-0.8);
\node[above] at (0.7,3.8) {$U$};
\node[below] at (0.7,-0.8) {$U$};
\node[left] at (2,1.5) {$\omega_n^{-1}$};
\node[right] at (5,1.5) {$\omega_{n'}$};
\node[align=left,right] at (7.9,1.5) {$\xi_{(r,t)}$: level $j\mapsto j'$\\ other factors of $\xi$: unchanged\\ copy index $k$: unchanged};
\end{tikzpicture}
\caption{One step $\Phi_{S,i}$ of a reading, for a cell $i$ ready at a cut $S$ with $n$ inputs and $n'$
outputs. For a selector $t$ and an entry $\lambda$ of the cell table of $i$ the input states are
$\zeta_j=(p_j^{-1}(\bar x_\lambda)_j,\omega_n(t,\varsigma_\lambda)_j)$ and the output states
$\zeta'_j=((\bar y_\lambda)_j,\omega_{n'}(t,\varsigma'_\lambda)_j)$; the bundle $U$ of the other
frontier edges keeps its states.}
\label{fig:tables-step}
\end{figure}

\begin{lemma}\label{lem:interchange}
Assume that $\lhs r$ and $\rhs r$ are nonempty for every name $r$. For $\mathcal E,V,A,N,M,p$ as
above there is $D>0$ with a reading system of size $D$. For every reading system of any size $D$,
every $\Delta\in\mathcal E$ with $v_\Delta$ cells and all cell orders $l,l'$ of $\Delta$ from
$\emptyset$,
\[\dH(\sigma_\Delta(l),\sigma_\Delta(l'))\le\fl{v_\Delta(v_\Delta-1)/2}\Bigl(\frac1N+\frac2{M+1}\Bigr)D.\]
\end{lemma}

\begin{proof}
For existence the product of all denominators $\delta$ of the finitely many sets $W_S$ and
$(V\times\nset N)^{\len a}$ is a common multiple $D>0$ (all $d_{r,j}>0$, as $V\ne\emptyset$ and
$N>0$); by \cref{lem:local} the bijections $\epsilon$ and $\iota_S$ exist. For a cut $S$ and $i$
ready at $S$, the coordinates identify $W_S$ with $\nset N\times X\times(V\times\nset N)^U$ and
$W_{S\cup\{i\}}$ with $\nset N\times Y\times(V\times\nset N)^U$, so the balance of the table of
$\rho_i$ gives the hypothesis of \cref{lem:local}; with its bijection $\Phi_{S,i}$ put
$\pi(S,i)=(\iota_{S\cup\{i\}}\Phi_{S,i}\iota_S^{-1})^{-1}$, and $\pi(S,i)=1$ otherwise. So all
cuts are modelled on the one set $\nset D$: a single $D$ is a common multiple for every cut, and the
balance of the dimensions keeps the denominator of a configuration when a step changes the level of
one factor.

For the bound let $i\ne j$ be ready at a cut $S$; then $S\cup\{i\}$ is a cut at which $j$ is
ready. By the relations $\pi(S,i)^{-1}\iota_S=\iota_{S\cup\{i\}}\Phi_{S,i}$, the distance
$\dH(\pi(S,i)\pi(S\cup\{i\},j),\pi(S,j)\pi(S\cup\{j\},i))$ is the number of configurations of
$W_S$ on which $\Phi_{S\cup\{i\},j}\Phi_{S,i}$ and $\Phi_{S\cup\{j\},i}\Phi_{S,j}$ differ
(\cref{fig:tables-exchange}). Split $\Fro{S}$ into the inputs of $i$, those of $j$ and the rest; in
these coordinates all four bijections carry $u$ to $v$. A configuration has the selectors $t$ of $i$
and $t'$ of $j$ among its coordinates; let $r_i,r_j$ be the names of $i,j$. Each $w\in W_S$ carries
$D/\card{W_S}$ configurations (sum the count in the proof of \cref{lem:local} over $l$), and $t=t'$
holds for $\card{W_S}/N$ of the $w$, as $t'$ is a coordinate independent of the rest; so $t=t'$ on
$D/N$ configurations. By \cref{lem:local} the level of factor $(r_i,t)$, respectively $(r_j,t')$,
equals the excluded level of $i$, respectively $j$, on $D/(M+1)$ configurations each. Outside these
sets $(r_i,t)\ne(r_j,t')$ and the selected coordinates of $i$ and $j$ are hit by the injections of
their tables, so both composites replace the inputs of $i$ and of $j$ by the prescribed outputs,
update the two factors and keep everything else; updates of distinct factors commute. So the
distance is at most $J=(1/N+2/(M+1))D$.

The function $\dH(\sigma,1)$ vanishes at $1$, is invariant under inversion and conjugation,
subadditive, and $\dH(\sigma,\tau)=\dH(\sigma\tau^{-1},1)$. Two cell orders of length $k$ from a
cut $S$ are joined by at most $\fl{k(k-1)/2}$ exchanges of two adjacent cells ready at the same
cut: move the first cell of the second order to the front of the first by fewer than $k$ exchanges,
legal since that cell is ready at $S$ and stays ready as other cells are inserted, and induct on $k$, as
$(k-1)+(k-1)(k-2)/2=k(k-1)/2$. An exchange multiplies $\pi(S,l)\pi(S,l')^{-1}$ by a conjugate of an
interchange quotient bounded above, so $\dH(\pi(S,l),\pi(S,l'))\le\fl{k(k-1)/2}J$. With
$S=\emptyset$, $k=v_\Delta$ and the invariance of $\dH$ under the factors $\beta_0,\beta_1^{-1}$ of
\eqref{eq:tables-reading} this proves the bound.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\node (S) at (0,0) {$\mathcal C_D(W_S)$};
\node (Si) at (4,1.1) {$\mathcal C_D(W_{S\cup\{i\}})$};
\node (Sj) at (4,-1.1) {$\mathcal C_D(W_{S\cup\{j\}})$};
\node (T) at (8,0) {$\mathcal C_D(W_{S\cup\{i,j\}})$};
\draw[->] (S) -- node[above left]{$\Phi_{S,i}$} (Si);
\draw[->] (S) -- node[below left]{$\Phi_{S,j}$} (Sj);
\draw[->] (Si) -- node[above right]{$\Phi_{S\cup\{i\},j}$} (T);
\draw[->] (Sj) -- node[below right]{$\Phi_{S\cup\{j\},i}$} (T);
\end{tikzpicture}
\caption{The two orders of an exchange of cells $i\ne j$ ready at a cut $S$; they differ only where
$t=t'$ or a selected factor is at its excluded level.}
\label{fig:tables-exchange}
\end{figure}

\section{Permutation approximation}\label{sec:perm}


This section proves \cref{thm:A}.

We use \cref{lem:rectangles,lem:local,lem:interchange} for a finite set $\mathcal E$ of loops at $a$
containing a reduced loop $L$, with $F_x=\{h:(x,h)$ labels an edge of a diagram in $\mathcal E\}$, a
system of permutation blocks $(m,\psi,B)$ for $(z,F,\delta)$, $V=\Ed(L)\times\nset m$, the label
permutations $p_h=p(x,h)=\id\times\psi_x(h)^{-1}$, $\hat p_h=p_h\times\id$ on wire states in
$V\times\nset N$, a rule model over $V$ with parameters $N,M$ prescribing $B$, and a reading system
of size $D$. Put
$\sigma_X=\sigma_X(l_X)$ for a chosen cell order $l_X$ if $X\in\mathcal E$, and $\sigma_X=1$
otherwise. Let $v_X$, $e_X$ and $b_X=v_X(v_X-1)/2$ count the cells, edges and pairs of cells of $X$.
With $q=D/(M+1)$ and $J=D/N+2q$ (real quotients), \cref{lem:interchange} gives
$\dH(\sigma_X(l),\sigma_X(l'))\le b_XJ$.

Let $S$ be a cut of $X\in\mathcal E$ and $l$ a cell order from $S$. A \emph{solution} of $X$ along
$l$ from $x$ to $y$ in $\nset D$ consists of values $u(s)\in V\times\nset N$ at the edges $s$ of
$\Fro{S}$ and at the edges leaving the cells of $l$ such that the configuration $\iota_S^{-1}(x)$ has
the coordinates $u(s)$ on $\Fro{S}$, the decoded bottom tuple of $y$ has entry $\hat p_{h_s}u(s)$ at
$j$, where $\partial s=(\ast,j)$, the copy indices of $x$ and $y$ agree, and the cells of $l$ make
successive transitions from the auxiliary point of $x$ to that of $y$. A solution of $X$ along a
cell order $l$ from $\emptyset$ \emph{from a boundary point} $x$ to $y$ is a solution from
$\beta_0^{-1}x$ to $y$; as $\beta_0=\epsilon\,\iota_\emptyset^{-1}$, its top values, initial auxiliary
point and copy index are those of $\epsilon^{-1}(x)$. In the steps after Step (exceptional sets)
solutions start at boundary points. Cell $i$ with signed rule
$(r,\pm)$ makes a transition from $\mathbf s$ to $\mathbf s'$ if for some selector $t\in\nset N$ and
some $\lambda$ in the level table of $(r,\pm)$ its labelled inputs $(\hat p_{h_s}u(s))$ form the tuple
of $(t,x_\lambda)$, its outputs $(u(i,j))_j$ the tuple of $(t,y_\lambda)$, $\mathbf s$ has the first
level point of $\lambda$ at the factor $(r,t)$, and $\mathbf s'$ is $\mathbf s$ with the second level
point there. For $i$ ready at $S$ let $F_{S,i}\subseteq\nset D$ be the set of the $q$ points at which
the factor selected by $i$ is at the excluded level of $i$ (\cref{lem:local}).

\begin{proof}[Proof of \cref{thm:A}]
If $\Hpic[g]a$ is sofic, then $G_x$ is sofic for every $c$ with $a\reach g c$ and every $x\in c$ by
\cref{prop:structure}(d). Conversely assume $\Rall a\Sof$. By \cref{lem:relators}(c) it suffices to
find, for every reduced loop $L$ at $a$ and every finite set $T$ of defining relators of $\Amb a$, a
real $c>0$ such that for every $\varepsilon>0$ there are $m'>0$ and a map $\sigma$ from the loops at
$a$ to $\Sym(\nset{m'})$ with $\dH(\tilde\sigma(r),1)\le\varepsilon m'$ for $r\in T$, where
$\tilde\sigma$ is the homomorphism on $\Fr{\text{loops at }a}$ extending $\sigma$, and
$\card{\Fix\sigma(L)}\le(1-c)m'$. Write $X,Y,Z$ also for the free generators of
$\Fr{\text{loops at }a}$ corresponding to loops $X,Y,Z$. Each relator of $T$ is $XY^{-1}$ with $Y$
isomorphic to $X$ or a dipole deletion of $X$, or $XYZ^{-1}$ with $Z$ a composite of $X$ and $Y$.
For each $r\in T$ choose one witnessing pair or triple of diagrams; adding the chosen diagrams to
$\{L\}$ gives a finite set $\mathcal E\ni L$ that tests every relator of $T$.

\emph{Step (exceptional sets).} Call a point at a cut \emph{good} if every frontier coordinate lies
in $B(s,0)\times\nset N$ for its edge $s$. For a cut $S$ of $X\in\mathcal E$ and a cell order $l$ from
$S$ let $B_{S,l}$ be the set of points $x$ from which no solution along $l$ exists, and, for $X=L$,
let $G_{S,l}$ be the set of points good at $S$ whose images under $\pi(S,l)^{-1}$ are not good at the
full cut. Then $\card{B_{S,l}}\le\len l\,q$ and $\card{G_{S,l}}\le\len l\,q$. If $l$ is empty, $S$ is
the full cut and both sets are empty. Otherwise let $i$ be the first cell of $l$, $l'$ the rest and
$S'=S\cup\{i\}$. Off $F_{S,i}$ the step of $i$ applies: $\pi(S,i)^{-1}x$ is the point at $S'$ of the
configuration after the transition of $i$, so a solution along $l'$ from it extends backwards by
inserting the input values of $i$, and by \eqref{eq:tables-image} and prescription a good point stays
good. Hence
\[
B_{S,l}\subseteq F_{S,i}\cup\pi(S,i)B_{S',l'},\qquad G_{S,l}\subseteq F_{S,i}\cup\pi(S,i)G_{S',l'},
\]
and as $\pi(S,i)$ is bijective, induction on $\len l$ gives both bounds.

\emph{Step (separation).} There are a function $z\colon\Ed(L)\to\N$ and $n>0$ such that for every
$\delta>0$, $N>0$ and $M$ with $2v_Ln\le M+1$ there are a system of permutation blocks for
$(z,F,\delta)$, a rule model with parameters $N,M$, an integer $D>0$ and a reading system of size $D$
with $\card{\Fix\sigma_L}\le(1-1/(2n))D$. Indeed, take a flow $z$ (\cref{lem:rectangles}(a)),
$n=K^{\sum_jz_{s_j}}$ with $s_j$ the edge leaving the top position $j$, and blocks, rule model and
readings from \cref{lem:rectangles}(b), (c) and \cref{lem:interchange}. In initial-cut coordinates the
downward computation is
\[
\beta_0^{-1}\sigma_L^{-1}\beta_0=\beta_0^{-1}\beta_1\,\pi(\emptyset,l_L)^{-1}.
\]
Of the $D/n$ good points at the empty cut at most $v_Lq$ lie in $G_{\emptyset,l_L}$; the others end,
after the bottom labels, in the terminal boundary rectangle, which is disjoint from the initial one by
\cref{lem:rectangles}(c), so they are not fixed by this permutation. Inversion and conjugation preserve
the number of fixed points, so $(\card{\Fix\sigma_L}+D/n)(M+1)\le D(M+1)+v_LD$; now use $2v_Ln\le M+1$.

\emph{Step (solutions and isomorphic diagrams).} Let $X\in\mathcal E$ and let $l$ be a cell order of
$X$ from $\emptyset$. Every solution along $l$ from the boundary point $x$ to $y$ has $\sigma_X(l)^{-1}x=y$, by induction on $l$, as a
transition determines the selector, $\lambda$ and the next state; and by Step (exceptional sets), as $\beta_0$ is bijective, at most $v_Xq$
boundary points $x$ admit no solution. An isomorphism $e$ from $X$ to $Y\in\mathcal E$ preserves rules,
offsets, labels and boundary sites, so $e(l_X)$ is a cell order of $Y$ and solutions are transported
with their endpoints; with $\dH(\sigma,\tau)=\dH(\sigma^{-1},\tau^{-1})$ this gives
$\dH(\sigma_X,\sigma_Y(e(l_X)))\le v_Xq$, and the order bound gives
$\dH(\sigma_X,\sigma_Y)\le b_YJ+v_Xq$.

\emph{Step (composition).} If $X,Y,Z\in\mathcal E$ and $Z$ is a composite of $X$ and $Y$, then
$\dH(\sigma_X\sigma_Y,\sigma_Z)\le v_Xq+v_Yq+\len a\delta D+b_ZJ$. Reading the cells of $X$ in the
order $l_X$ and then those of $Y$ in the order $l_Y$ gives a cell order $w$ of $Z$, since a lower
cell receives outputs of earlier lower cells or wires through the seam. Let $g_j,h_j\in G_{a_j}$ be the
labels at the seam position $j$ in $X$ and $Y$, so that $Z$ has $g_jh_j$ there. If $y$ has decoded
tuple $(v_j,t_j)_j$ with $p_{g_jh_j}p_{g_j}^{-1}(v_j)=p_{h_j}(v_j)$ for all $j$, then solutions of $X$ from $x$ to $y$ and of $Y$ from $y$ to $z$ join, keeping the values of $X$ at
upper sources and of $Y$ at lower outputs, to a solution of $Z$ along $w$ from $x$ to $z$. So
$(\sigma_X\sigma_Y)^{-1}x=\sigma_Z(w)^{-1}x$ unless $x$ has no solution for $X$, or $\sigma_X^{-1}x$
has none for $Y$ or violates the seam equation. As $g=g_j$ and $h=h_j$ lie in $F_{a_j}$,
$\dH(p_{gh}p_g^{-1},p_h)=\dH(p_{gh},p_hp_g)=\card{\Ed(L)}\dH(\psi_{a_j}(gh),\psi_{a_j}(g)\psi_{a_j}(h))\le\delta\card V$,
and $v_j$ takes each value of $V$ on $D/\card V$ points; so at most $\len a\delta D$ points violate
the equation. The order bound for $Z$ adds $b_ZJ$.

\emph{Step (deletion).} If $X,Y\in\mathcal E$ and $Y$ is a dipole deletion of $X$ at the cells $i,j$, then
$\dH(\sigma_X,\sigma_Y)\le b_XJ+v_Xq+e_Y\delta D+b_YJ$. The cell $j$ receives the first output of $i$
and is ready right after $i$, so some cell order $w=l\cdot i\cdot j\cdot k$ of $X$ has $l\cdot k$, read
through the surviving cells, as a cell order of $Y$: a cell of $l$ uses no output of $i$ or $j$, and an
edge of $Y$ bypassing the pair leaves the top or a cell of $l$, since in $X$ it enters $i$. In a
solution along $w$ the labelled inputs of $j$ are the outputs of $i$, as the middle labels are $1$ and
$p(b,1)=\id$; the table of $j$ is the reversal of that of $i$ and the tuple split is injective, so $j$
uses the selector and factor of $i$, restores the auxiliary point and outputs the labelled inputs of
$i$. Deleting both transitions leaves a solution of $Y$ along $l\cdot k$, provided every edge of $Y$
bypassing the pair, with labels $g$ above and $h$ below in $X$ and source value $(v,t)$, has
$p_{gh}(v)=p_hp_g(v)$. The computation along $l$, extended by the chosen bijections to all
configurations, ends uniformly distributed over the configurations of the cut before $i$ and agrees
with the solutions where they exist; so, as in the composition step, at most $\delta D$ points violate
the equation of one edge, and the $v_Xq$ points without solution and both order bounds give the
estimate.

\emph{Step (parameters).} Put $B_{\mathcal E}=1+\len a+\max\bigl(\{0\}\cup\{v_X+e_X+b_X:X\in\mathcal E\}\bigr)$,
$\eta=\delta+1/N+2/(M+1)$, $C=4B_{\mathcal E}$ and $c=1/(2n)$; $C$ and $c$ do not depend on
$\varepsilon$. As $q,J,\delta D\le\eta D$ and $v_X,e_X,b_X,\len a\le B_{\mathcal E}$, each of the three
bounds above is at most $C\eta D$, and they bound $\dH(\tilde\sigma(r),1)$, which by right invariance
of $\dH$ is $\dH(\sigma_X,\sigma_Y)$ for $r=XY^{-1}$ and $\dH(\sigma_X\sigma_Y,\sigma_Z)$ for
$r=XYZ^{-1}$. Given $\varepsilon>0$, let $\delta=\varepsilon/(4C)$, let
$N>1/\delta$ be an integer and $M=N+2v_Ln$. Then $2v_Ln\le M+1$ and $1/(M+1)\le1/N<\delta$, so
$C\eta\le4C\delta=\varepsilon$, and the separation step gives $m'=D$ and $\sigma=(X\mapsto\sigma_X)$
with $\dH(\tilde\sigma(r),1)\le\varepsilon D$ for $r\in T$ and $\card{\Fix\sigma(L)}\le(1-c)D$.
\end{proof}

\section{Matrix blocks and rank separation}\label{sec:columns}


\begin{lemma}\label{lem:amplification}
Let $k$ be a field.
\begin{enumerate}[label=(\alph*)]
\item For square matrices $Q$ of size $n_1$ and $B$ of size $n_2$ over $k$,
  \[
  \rk(Q-I)\,\bigl(n_2\tm\rk(B-I)\bigr)+\bigl(n_1\tm2\rk(Q-I)\bigr)\rk(B-I)\le\rk(Q\otimes B-I).
  \]
\item Let $J$ be a group that is linear sofic over $k$. For every real $c<1/3$, every finite
  $F\subseteq J$ and every real $\varepsilon>0$ there are $n>0$ and a map $\theta\colon J\to\GL_n(k)$
  with $\theta(1)=I$, $\rk(\theta(gh)-\theta(g)\theta(h))\le\varepsilon n$ for all $g,h\in F$, and
  $cn\le\rk(\theta(g)-I)$ for all $g\in F\setminus\{1\}$.
\end{enumerate}
\end{lemma}

Part (a) is a lemma of batch \texttt{B0187} of \cite{clarelab2026math}. A theorem of that batch,
proved from (a) by tensor powers of a padded approximation, gives the maps of (b) with
$(1/3-\varepsilon)n$ in place of $cn$; at the tolerance $\min(\varepsilon,1/3-c)$ it gives (b), which is
also the uniform clause of the result \texttt{R0507} of batch \texttt{B0190}.

Over $\mathbb C$, Arzhantseva and P\u{a}unescu map every countable linear sofic group to a metric
ultraproduct of the groups $\GL_n(\mathbb C)$ with every nonidentity element at distance greater than
$1/4$ from the identity \cite[Theorem~5.10]{AP}, and Stolz amplifies rank separation over every field
to every constant below $1/8$ \cite[Theorem~3.13]{Stolz}. Over $\mathbb C$, Mallahi-Karai and
Mohammadi Yekta prove that countable linear sofic groups admit every separation strictly below $1/2$,
and torsion-free ones every separation strictly below $1$ \cite[Theorem~A]{MKMY}, in a formulation on
finite sets $S$ that tests $\varphi(gh)$ against $\varphi(g)\varphi(h)$ only for $g,h,gh\in S$
\cite[Definition~1.1]{MKMY}. SauersML states separation $1/2-\varepsilon$ over every field for total
maps fixing the identity \cite[Claim~2]{SauersHalf}. Arzhantseva and Cherix ask whether the class of
groups approximable in normalised rank with separation $1/4$ changes when the separation is required
to be a fixed constant between $1/4$ and $1$ \cite[Question~55, p.~30]{AC}; their Definition~1 is
formulated for finitely generated groups and tests, on balls of a finite generating set, separation
of distinct elements with a tolerance that vanishes as the ball grows, and multiplicativity for pairs
whose product lies in the ball \cite[Definition~1, p.~3]{AC}.

Throughout, $P$ has nonempty sides, $k$ is a field, $L$ is a reduced loop at $a$ in $g$ with $v_L$
cells, $e=\card{\Ed(L)}$ and $K=8e$. For $s\in\Ed(L)$ put $\nu_s=\ind{h_s\ne1}$. For a finite set
$\mathcal E$ of loops at $a$ and a letter $x$, $F_x(\mathcal E)$ is the set of the $h_s$ over the
edges $s$ with $x_s=x$ of the loops in $\mathcal E$.

Let $z\colon\Ed(L)\to\N$, let $F_x\subseteq G_x$ be finite and $\varepsilon\in\R$. A \emph{matrix
block system} for $(z,F,\varepsilon)$ consists of $m>0$, the set $V=\nset{2m}\times\nset e$, maps
$\rho_x\colon G_x\to\GL_V(k)$ with $\rho_x(1)=I$ and
$\rk(\rho_x(gh)-\rho_x(g)\rho_x(h))\le\varepsilon\card V$ for $g,h\in F_x$, and for each
$s\in\Ed(L)$ a number $t_s$ and injections $\iota_{s,0},\iota_{s,1}\colon\nset{t_s}\to V$, such that
$\iota_{s,b}(i)=\iota_{s',b'}(i')$ implies $(s,b)=(s',b')$, $t_sK^{z_s}=\card V$, and
$\rho_{x_s}(h_s)^{-1}e_{\iota_{s,0}(i)}=e_{\iota_{s,\nu_s}(i)}$ for all $s$ and $i$. Its
\emph{blocks} are $B_{s,b}=\iota_{s,b}(\nset{t_s})$. Permutations $p_{(x,h)}$ of $V$
($x\in\alpha$, $h\in G_x$) \emph{match} it if $p_{(x_s,h_s)}(\iota_{s,0}(i))=\iota_{s,\nu_s}(i)$
for all $s$ and $i$.

Let further $A$ be a rule model over $V$ with parameters $N,M$, and fix a reading system of size
$D$ for $(\mathcal E,A,p)$ (\cref{sec:tables}). For a cut $S$ of $X\in\mathcal E$ write
$J_S=\Fro{S}$ and $U_{S,i}=\pi(S,i)$, and let $s_X=\beta_0$ and $f_X=\beta_1$ be the
permutations of \eqref{eq:tables-reading} for $X$. Through $\iota_S$, $\nset D$ is identified with
$V^{J_S}\times C_S$, where $C_S$ collects the levels in $\nset N^{J_S}$, the auxiliary coordinates
$\xi$ and the copy index. For $Y=(Y_w)_{w\in J_S}$ in $\GL_V(k)$ let
$\Ten S(Y)\in\GL_D(k)$ have the entry $\prod_{w}(Y_w)_{u_w,u'_w}$ at $((u,c),(u',c'))$ if $c=c'$,
and $0$ otherwise. With $\rho(x,h)=\rho_x(h)$, for a cell or the bottom $o$ let
$C_{S,o}=\Ten S(Y)$, where $Y_w=\Pm{p_{\lambda(w)}}^{-1}\rho(\lambda(w))^{-1}$ if $\partial w$ lies at
$o$ and $Y_w=I$ otherwise. For a cell order $l=(i_1,\dots,i_{v})$ from $\emptyset$ with cuts
$S_0=\emptyset,\ S_j=\{i_1,\dots,i_j\}$ put $Q_{S,i}=C_{S,i}^{-1}\Pm{U_{S,i}}$ and
\begin{equation}\label{eq:columns-reading}
T_X(l)=\Pm{s_X}\,Q_{S_0,i_1}Q_{S_1,i_2}\cdots Q_{S_{v-1},i_v}\,C_{S_v,\mathrm{bot}}^{-1}\,\Pm{f_X}^{-1}.
\end{equation}
Fix a cell order $l_X$ from $\emptyset$ of each loop $X$, and let $T_X=T_X(l_X)$ for $X\in\mathcal E$ and $T_X=I$
otherwise. The permutations $p$ serve only to build tables that prescribe the blocks and are not
assumed approximately multiplicative; the corrections trade them for the label matrices. Indeed, as
$\Ten S$ is multiplicative (shown in the proof below), $C_{S,i}^{-1}$ is $\Ten S$ of the
$\rho(\lambda(w))$ at the inputs of $i$ times $\Ten S$ of the $\Pm{p_{\lambda(w)}}$ there, and the
second factor times $\Pm{U_{S,i}}$ is the permutation matrix of a step of the readings for the label
permutations all equal to $1$ (\cref{prop:comparison}(b)). On the points of the blocks the corrections
act as the identity (Step (Tensor operators)), so there the matrix reading moves basis vectors as the
permutation reading does, which gives the separation.

\begin{proposition}\label{prop:columns}
Let $P$ have nonempty sides, let $L$ be a reduced loop at $a$ in $g$, assume $\Rall a{\LSof k}$,
and let $\mathcal E$ be a finite set of loops at $a$ with $L\in\mathcal E$. There are
$z\colon\Ed(L)\to\N$ and $n\in\N$ with $n>0$ such that for every real $\varepsilon>0$ and all
$N,M\in\N$ with $N>0$ and $2v_Ln\le M+1$ there are a matrix block system for
$(z,F(\mathcal E),\varepsilon)$, a rule model $A$ over its set $V$ with parameters $N,M$, permutations
$p_{(x,h)}$ of $V$, $D\in\N$ and a reading system of size $D$ for $(\mathcal E,A,p)$, such that
$V\ne\emptyset$, $D>0$, $p$ matches the system, $p_{(x,1)}=1$ for every letter $x$, and
\[
\frac{D}{2n}\le\rk(T_L-I).
\]
\end{proposition}

\begin{proof}
Let $z$ be a flow on $L$ (\cref{lem:rectangles}(a)), let $s_j$ be the edge at the top position $j$ and
$n=K^{\sum_{j<\len a}z_{s_j}}$; then $n>0$, since a reduced loop has an edge. Fix $\varepsilon$,
$N$ and $M$.

\emph{Step (Matrix colour blocks).} Let $\Sigma=\{x_s:s\in\Ed(L)\}$. By support, every $x\in\Sigma$
lies in a word reachable from $a$, so $G_x$ is linear sofic over $k$. For $x\in\Sigma$ the theorem
of batch \texttt{B0187} behind \cref{lem:amplification}(b), at tolerance $\min(\varepsilon,1/12)$, gives
$n_x>0$ and $\theta_x\colon G_x\to\GL_{n_x}(k)$ with $\theta_x(1)=I$, errors at most
$\varepsilon n_x$ on $F_x(\mathcal E)$ and $\rk(\theta_x(g)-I)\ge(1/3-1/12)n_x=n_x/4$ for
$g\in F_x(\mathcal E)\setminus\{1\}$. Put $m=K^{\max_sz_s}\prod_{x\in\Sigma}n_x$ and
$\sigma_x(g)=\theta_x(g)\otimes I_{m/n_x}$ for $x\in\Sigma$; the diagonal amplification of
\texttt{B0187} multiplies the rank of a difference by $m/n_x$, so the errors are at most
$\varepsilon m$, and $\rk(\sigma_x(g)^{-1}-I)=\rk(\sigma_x(g)-I)\ge m/4$ for $x\in\Sigma$ and
$g\in F_x(\mathcal E)\setminus\{1\}$. For the other letters put $\sigma_x=I$. For each edge $s$ put $t_s=2em/K^{z_s}$, so that
$t_sK^{z_s}=2me$ and $4t_s\le m$ as $z_s>0$.

Let $A_s=\sigma_{x_s}(h_s)^{-1}$. If $h_s\ne1$, then $t_s\le m/4\le\rk(A_s-I)$; choose
$(y_i)_{i<t_s}$ with $(A_s-I)y_i$ independent. The $2t_s$ vectors
$(y_i,y_i)$ and $(A_sy_i,y_i)$ of $k^m\oplus k^m$ are independent: the difference of the two coordinates of a vanishing combination
$\sum_ia_i(y_i,y_i)+\sum_ib_i(A_sy_i,y_i)$ is $\sum_ib_i(A_s-I)y_i$, so all $b_i=0$, and then all
$a_i=0$, as the $y_i$ are independent. Extend them to a basis $(w_{s,u})_{u<2m}$,
with $(y_i,y_i)=w_{s,\kappa_s(0,i)}$ and $(A_sy_i,y_i)=w_{s,\kappa_s(1,i)}$ for an injection
$\kappa_s\colon\{0,1\}\times\nset{t_s}\to\nset{2m}$. If $h_s=1$, then $A_s=I$; take any basis and
any injection $\kappa_s$, which exists as $2t_s\le2m$. In both cases
$(A_s\oplus I)w_{s,\kappa_s(0,i)}=w_{s,\kappa_s(\nu_s,i)}$.

Enumerate $\Ed(L)$ as $s\mapsto j(s)\in\nset e$ and let $\Psi(Y)\in\GL_V(k)$ be block diagonal with
the matrix of $Y\oplus I$ in the basis $w_s$ as its block $j(s)$. Then $\Psi$ is a homomorphism,
and $\rk(\Psi(Y)-\Psi(Y'))\le e\,\rk(Y-Y')$, since $(Y-Y')\oplus0$ has rank $\rk(Y-Y')$. Hence
$\rho_x=\Psi\circ\sigma_x$ has $\rho_x(1)=I$ and errors at most $e\varepsilon m\le\varepsilon\card V$.
Put $\iota_{s,b}(i)=(\kappa_s(b,i),j(s))$. The second coordinate determines $s$ and injectivity of
$\kappa_s$ determines $b$; $t_sK^{z_s}=2me=\card V$; and
$\rho_{x_s}(h_s)^{-1}=\Psi(A_s)$ takes $e_{\iota_{s,0}(i)}$ to $e_{\iota_{s,\nu_s}(i)}$ by the choice
of $w_s$. Finally, the maps $(s,i)\mapsto\iota_{s,0}(i)$ and $(s,i)\mapsto\iota_{s,\nu_s}(i)$ on
$\bigsqcup_s\nset{t_s}$ are injective, so some permutation $\tau$ of $V$ satisfies
$\tau(\iota_{s,0}(i))=\iota_{s,\nu_s}(i)$; let $p_{(x,h)}=1$ for $h=1$ and $p_{(x,h)}=\tau$ otherwise.
Then $p$ matches the system, since $\nu_s=0$ when $h_s=1$.

\emph{Step (Tables and readings).} The blocks $B_{s,b}$ are disjoint with
$\card{B_{s,b}}K^{z_s}=\card V$; these are the only properties of blocks that the proof of
\cref{lem:rectangles}(c) uses, so that proof, with $V$ in place of $\Ed(L)\times\nset m$ and $K=8e$,
gives a rule model $A$ over $V$ with parameters $N,M$ that prescribes the blocks $B_{s,b}$. As
$m,e>0$, $V\ne\emptyset$, and \cref{lem:interchange} gives $D>0$ and a reading system of size $D$
for $(\mathcal E,A,p)$.

\emph{Step (Tensor operators).} For a fixed complementary coordinate $c$ the entry of
$\Ten S(Y)\Ten S(Z)$ at $((u,c),(u',c))$ is
\[
\sum_{v\in V^{J_S}}\prod_{w\in J_S}(Y_w)_{u_w,v_w}(Z_w)_{v_w,u'_w}=\prod_{w\in J_S}(Y_wZ_w)_{u_w,u'_w},
\]
and entries between different complementary coordinates vanish. This proves multiplicativity,
including the empty tensor product. The same entry formula shows that if $Y_we_{u_w}=e_{u'_w}$ for
every $w$, then $\Ten S(Y)e_{(u,c)}=e_{(u',c)}$. From now through the minor argument take
$X=L$. For each cut $S$ of $L$, let $R_S\subseteq\nset D$ consist of the points whose
$V$-coordinates $u_w$ belong to $B_{w,0}$ for all frontier edges $w\in J_S$. For $x\in R_S$ and every $w$ we have
$\rho(\lambda(w))^{-1}e_{u_w}=e_{p_{\lambda(w)}(u_w)}$ by the column condition and matching, so
$Y_we_{u_w}=e_{u_w}$, and hence $C_{S,o}e_x=e_x$. Consequently
$Q_{S,i}^{-1}e_x=\Pm{U_{S,i}}^{-1}C_{S,i}e_x=e_{U_{S,i}^{-1}(x)}$ for $x\in R_S$.

\emph{Step (Propagation).} When a step uses its prescribed levels, it carries $R_S$ into
$R_{S\cup\{i\}}$: $p_{\lambda(w)}$ maps $B_{w,0}$ into $B_{w,\nu_w}$ for each consumed edge $w$,
so the table entries at the inputs of $i$ lie in $\mathcal R(c^-_i)$, and as $A$ prescribes the
blocks the outputs lie in $\mathcal R(c^+_i)$, the blocks $B_{w',0}$ of the output edges $w'$.
A step fails only where the selected factor of $i$ is at its excluded level, which by the second
count of \cref{lem:local} happens on $q=D/(M+1)$ points; so there are at most $q$ points
$x\in R_S$ with $U_{S,i}^{-1}(x)\notin R_{S\cup\{i\}}$. Call $x\in R_S$ \emph{final} for a cell
order $l$ from $S$ if $(\prod_lQ)^{-1}e_x=e_y$ for some $y$ in the rectangle of the full cut,
the product running over the steps of $l$ from $S$. By induction on $l$, at most $\len l\,q$ points
of $R_S$ are not final: for $l=(i,l')$, a point $x$ with $U_{S,i}^{-1}(x)\in R_{S\cup\{i\}}$ final
for $l'$ is final for $l$ by the preceding step, and the other points of $R_S$ are among the $q$
points above or images under $U_{S,i}$ of points not final for $l'$.

\emph{Step (The minor).} Let $X_0=R_\emptyset$, so that $\card{X_0}\,n=D$, as each $w\in W_\emptyset$ carries
$D/\card{W_\emptyset}$ configurations and the $w$ with $V$-entries in $B_{s_j,0}$ form the fraction
$\prod_{j<\len a}\bigl(\card{B_{s_j,0}}/\card V\bigr)=1/n$ of $W_\emptyset$; and let $Y_0\subseteq X_0$ be the points that are not final for $l_L$; then
$\card{Y_0}(M+1)\le v_LD$. For $x\in X_0\setminus Y_0$ with $y$ as in the definition, the tensor
step gives $C_{S_{v},\mathrm{bot}}e_y=e_y$, and \eqref{eq:columns-reading} gives
\[
T_L^{-1}e_{s_L(x)}=\Pm{f_L}\,C_{S_v,\mathrm{bot}}\Bigl(\prod_{l_L}Q\Bigr)^{-1}\Pm{s_L}^{-1}e_{s_L(x)}=e_{f_L(y)}.
\]
Let $Z=s_L(X_0\setminus Y_0)$. If $f_L(y)=s_L(u)$ with $u\in X_0$, let $w_j$ and $s_j$ be the edges at bottom
and top position $j$; the bottom entries of $y$, moved by the $p_{\lambda(w_j)}$, lie in
$B_{w_j,\nu_{w_j}}$ and equal the top entries of $u$, which lie in $B_{s_j,0}$. As the blocks are
disjoint, $(w_j,\nu_{w_j})_j=(s_j,0)_j$, against \cref{lem:support}(d). Thus every column of $T_L^{-1}$ at a
point of $Z$ is a basis vector $e_{y'}$ with $y'\notin Z$, the minor of $T_L^{-1}-I$ on the rows
and columns $Z$ is $-I$, and $\rk(T_L^{-1}-I)\ge\card Z$ by the diagonal-minor bound of batch
\texttt{B0062} of \cite{clarelab2026math}. Hence
$\rk(T_L-I)\ge\card Z=\card{X_0}-\card{Y_0}$. Finally
$2\card{Y_0}(M+1)\le2v_Ln\card{X_0}\le(M+1)\card{X_0}$, so
$\card Z\ge\card{X_0}/2=D/(2n)$.
\end{proof}

\section{Transport and the proof of linear soficity}\label{sec:transport}


Assume that $\lhs r$ and $\rhs r$ are nonempty for every name $r$, and fix the data of
\cref{lem:rectangles,lem:local,lem:interchange,prop:columns}: a finite set $\mathcal E$ of loops at
$a$, a finite nonempty set $V$, integers $N>0$ and $M\in\N$, a rule model, label permutations
$p_h\in\Sym(V)$ and a reading system of size $D$, with inverse steps $U_{S,i}=\pi(S,i)$, start and
final permutations $s_X=\beta_0$, $f_X=\beta_1$ of \eqref{eq:tables-reading} and frontiers
$\mathcal F_X(S)$. Put $q=D/(M+1)$ and $J=D/N+2q$. An index $x$ at a cut $S$ has a coordinate
$x_w\in V\times\nset N$ for each edge $w$ of $\mathcal F_X(S)$, besides its auxiliary data and copy
index. For a step from $S$ to $S\cup\{i\}$, with $r$ the name of $i$, let $F_{S,i}\subseteq\nset D$
consist of those indices for which the level of the factor $(r,t)$, with $t$ the selector read by
$\omega_n^{-1}$ from the $\nset N$-parts of the $n$ input coordinates of $i$, is the excluded level
of $i$. This set has cardinality $q$ (\cref{lem:local}), its membership is unchanged by replacing
the $V$-part of any coordinate, and outside it the downward step performs the prescribed transition
by the definition of a reading system. Let $k$ be a field and $\rho$ any map from labels to $\GL_V(k)$. For a
family $A$ on $\mathcal F_X(S)$, $\Ten S(A)$ is the tensor action of \cref{prop:columns}; for a
family $p$ of permutations of $V$, $\Theta_S(p)\in\Sym(\nset D)$ applies $p_w$ to the $V$-part of
every $x_w$. The families $\rho^{\mathrm{in}}_{S,i}$, $p^{\mathrm{in}}_{S,i}$ are $\rho(\lambda(w))$,
$p_{\lambda(w)}$ on edges $w$ ending at $i$ and $1$ elsewhere; $\rho^{\mathrm{bot}}$,
$p^{\mathrm{bot}}$ take these values on the whole final frontier, and $\Ten{}$, $\Theta$ without
index refer to it. With $C_{S,i}=\Ten S(\Pm{p^{\mathrm{in}}_{S,i}}^{-1}(\rho^{\mathrm{in}}_{S,i})^{-1})$,
edgewise, and $C_{\mathrm{bot}}$ formed in the same way from $p^{\mathrm{bot}},\rho^{\mathrm{bot}}$,
the readings of \cref{prop:columns} are
\[
 Q^X_{S,i}=C_{S,i}^{-1}\Pm{U_{S,i}},\qquad \Lambda_X=C_{\mathrm{bot}}^{-1}\Pm{f_X}^{-1},\qquad
 T_X(l)=\Pm{s_X}\,\Pi^X(\varnothing,l)\,\Lambda_X,
\]
where $\Pi^X(S,l)=Q^X_{S,i_1}Q^X_{S\cup\{i_1\},i_2}\cdots$ for a \emph{segment}
$l=(i_1,i_2,\dots)$ from a cut $S$ to $T=S\cup\{i_1,i_2,\dots\}$, that is, each $i_t$ is ready after
$i_1,\dots,i_{t-1}$; a cell order is a segment from $\varnothing$ to all cells, and $T_X$ uses the
chosen order. For $\delta\ge0$, with $v_X$ cells, $e_X$ edges and $b_X=v_X(v_X-1)/2$ in $\N$, put
\[
 O_X=b_X(2e_Xq+J),\qquad S_X=e_Xq+q+e_X\delta D,\qquad \dR(A,B)=\rk(B-A).
\]

For $X,Y\in\mathcal E$, cuts $S,U$ and a bijection $\chi\colon\mathcal F_X(S)\to\mathcal F_Y(U)$,
the \emph{reindexing} $R_\chi\in\Sym(\nset D)$ is given by $x=R_\chi(y)$ if and only if
$x_w=y_{\chi(w)}$ for all $w$ and $x,y$ have the same auxiliary data and copy index; for a family $b$
on $\mathcal F_X(S)$ with values in $\GL_V(k)$ the \emph{connection} is
$K(\chi,b)=\Ten S(b)\Pm{R_\chi}$. The bijection $\chi$ goes from the frontier of $X$ to that of
$Y$, while $\Pm{R_\chi}$, which sends the basis vector of $y$ to that of $R_\chi(y)$, and
$K(\chi,b)$ act from the coordinate space $k^D$ of $Y$ at $U$ to that of $X$ at $S$. Accordingly,
in the square of the proof of \cref{lem:matched-step} a product of matrices acts on a column
starting at the terminal corner of the corresponding path. Let $H$ relate edges $s$ of $X$, edges $t$ of $Y$ and matrices
$\beta\in\GL_V(k)$; $\beta$ \emph{agrees} on $(s,t)$ if
$\rk(\beta\rho(\lambda(t))-\rho(\lambda(s)))\le\delta\card V$. The pair $(\chi,b)$ is
\emph{matched} for $H$ if $H(s,\chi(s),b_s)$ for all $s$. Cells $i$ of $X$ and $j$ of $Y$
\emph{match} for $H$ if they have the same signed rule, $H(s,t,\beta)$ with $\partial t$ at $j$
implies that $\partial s$ is at $i$ with the same offset and $\beta$ agrees on $(s,t)$, and
$H(s,t,1)$ for outputs $s$ of $i$ and $t$ of $j$ with equal offsets. $H$ \emph{matches the end} if
$H(s,t,\beta)$ with $\partial t$ at the bottom implies that $\partial s$ is at the bottom with the
same offset and $\beta$ agrees on $(s,t)$.

\begin{lemma}\label{lem:matched-step}
Let $X,Y\in\mathcal E$ and $\delta\ge0$, let $(\chi,b)$ be matched for $H$ at cuts $S$ of $X$ and
$U$ of $Y$, and let cells $i$ of $X$ and $j$ of $Y$, ready at $S$ and at $U$, match for $H$. Put
$T=S\cup\{i\}$ and $W=U\cup\{j\}$. Then there are a bijection
$\chi'\colon\mathcal F_X(T)\to\mathcal F_Y(W)$ and a family $b'$ on $\mathcal F_X(T)$ with values in
$\GL_V(k)$ such that $(\chi',b')$ is matched for $H$ and
$\dR\bigl(Q^X_{S,i}K(\chi',b'),K(\chi,b)Q^Y_{U,j}\bigr)\le S_X$.
\end{lemma}

\begin{proof}
\emph{Step (rank distance).} By subadditivity and invariance of rank, $\dR$ is a bi-invariant,
inversion-invariant metric with $\dR(AB,A'B')\le\dR(A,A')+\dR(B,B')$ and
$\dR(\Pm\sigma,\Pm\tau)\le\dH(\sigma,\tau)$; write $A\approx_\vartheta B$ for $\dR(A,B)\le\vartheta$.

\emph{Step (coordinates).} For $w\in\mathcal F_X(S)$ and $A\in\GL_V(k)$ let $A^{(w)}$ be the family
equal to $A$ at $w$ and $1$ elsewhere. Then $\Ten S(A^{(w)})$ is a direct sum of $D/\card V$ copies
of $A$, up to reindexing: its entry in row $y$, column $x$ is
$A_{\mathrm{pr}_V(y_w),\mathrm{pr}_V(x_w)}$ if all remaining coordinates of $x$ and $y$, including
the $\nset N$-parts of $x_w$ and $y_w$, agree, and $0$ otherwise. Hence, replacing one edge at a
time,
\begin{equation}\label{eq:transport-family}
 \rk(A'_w-A_w)\le\delta\card V\ \text{for all }w\ \Longrightarrow\
 \Ten S(A)\approx_{e_X\delta D}\Ten S(A').
\end{equation}
Let $T=S\cup\{i\}$ with $i$ ready at $S$, and let $w$ be untouched by the step. For
$x\notin F_{S,i}$ the definition of a reading system gives that $U_{S,i}^{-1}$ keeps $x_w$ and commutes with
every replacement of the $V$-part of $x_w$, since such a replacement changes neither the consumed
inputs, nor the auxiliary data, nor membership in $F_{S,i}$. By the entry formula, the columns
$x\notin F_{S,i}$ of $\Ten S(A^{(w)})$ and of $\Pm{U_{S,i}}\Ten T(A^{(w)})\Pm{U_{S,i}}^{-1}$
coincide, so these matrices are within $q$. Taking the edges one at a time, a family $A$ supported
on untouched edges $W$ satisfies
$\Ten S(A)\approx_{\card Wq}\Pm{U_{S,i}}\Ten T(A)\Pm{U_{S,i}}^{-1}$. In particular, if $b'$ is a
family on $\mathcal F_X(T)$ equal to $1$ on the outputs of $i$ and $b'^\leftarrow$ is $b'$ on
untouched edges and $1$ on edges ending at $i$, then
\begin{equation}\label{eq:transport-transfer}
 \Pm{U_{S,i}}\Ten T(b')\approx_{e_Xq}\Ten S(b'^\leftarrow)\Pm{U_{S,i}},
\end{equation}
for any readings in the sense of \cref{lem:interchange}.

\emph{Step (unlabelled readings).} This step proves \cref{prop:comparison}(b).
$\Ten S(w\mapsto\Pm{p_w})=\Pm{\Theta_S(p)}$ for a family $p$ of permutations, and
$(\Pm{p_h}^{-1}\rho(h)^{-1})^{-1}=\rho(h)\Pm{p_h}$, so
$C_{S,i}^{-1}=\Ten S(\rho^{\mathrm{in}}_{S,i})\Pm{\Theta_S(p^{\mathrm{in}}_{S,i})}$. The labelled
downward step applies $p_h$ to the consumed wires and then the transition; precomposed with
$\Theta_S(p^{\mathrm{in}}_{S,i})^{-1}$ it satisfies the conditions of a reading system for trivial label
permutations with the same input split, so the $U^0_{S,i}=\Theta_S(p^{\mathrm{in}}_{S,i})U_{S,i}$
are readings, and
$Q^X_{S,i}=\Ten S(\rho^{\mathrm{in}}_{S,i})\Pm{U^0_{S,i}}$. The final permutation applies
$p_{\lambda(w)}$ to each bottom wire first, so $f_X=f^0_X\Theta(p^{\mathrm{bot}})$, and the same
computation at the bottom gives $\Lambda_X=\Ten{}(\rho^{\mathrm{bot}})\Pm{f^0_X}^{-1}$ and the
formula for $T_X(l)$.

\emph{Step (one square).} If $\chi(s)$ is the input of $j$ at offset $u$, then $H(s,\chi(s),b_s)$
and the matching make $s$ the input of $i$ at offset $u$. So $\chi$ maps the inputs of $i$ to those
of $j$ by offset and restricts to a bijection of the untouched edges. Let $\chi'$ map the outputs of
$i$ to those of $j$ by offset and agree with $\chi$ on untouched edges, and let $b'$ be $1$ on the
outputs of $i$ and $b$ elsewhere; $(\chi',b')$ is matched for $H$, since $H(s,t,1)$ for outputs of
equal offset.

\needspace{9\baselineskip}
The four frontiers form a square whose horizontal arrows are the steps at $i$ and at $j$, and the
claim compares its two paths, $Q^X_{S,i}K(\chi',b')$ along the top and the right side and
$K(\chi,b)Q^Y_{U,j}$ along the left side and the bottom:
\[
\begin{array}{ccc}
 \mathcal F_X(S)&\xrightarrow{\ i\ }&\mathcal F_X(T)\\
 {\scriptstyle\chi}\big\downarrow&&\big\downarrow{\scriptstyle\chi'}\\
 \mathcal F_Y(U)&\xrightarrow{\ j\ }&\mathcal F_Y(W)
\end{array}
\]

Say that $x$ at $S$ \emph{passes} to $y$ at $T$ in the unlabelled readings if the consumed tuple and
auxiliary data of $x$ and the produced tuple and auxiliary data of $y$ satisfy the transition
relation of the table of $i$, and $x,y$ have the same untouched coordinates and copy index. If $x$
passes to $y$ then $y=(U^0_{S,i})^{-1}x$, and every $x\notin F_{S,i}$ passes to
$(U^0_{S,i})^{-1}x$. The two cells have the same rule, hence the same table and selector indices,
and $\chi,\chi'$ correspond on inputs, outputs and untouched edges, so if $x$ passes to $y$ then
$R_\chi^{-1}x$ passes to $R_{\chi'}^{-1}y$. Thus
$R_{\chi'}^{-1}(U^0_{S,i})^{-1}x=(U^0_{U,j})^{-1}R_\chi^{-1}x$ for $x\notin F_{S,i}$, and
\begin{equation}\label{eq:transport-reindex}
 \Pm{U^0_{S,i}}\Pm{R_{\chi'}}\approx_q\Pm{R_\chi}\Pm{U^0_{U,j}}.
\end{equation}
For $w$ ending at $i$, $b'^\leftarrow_w=1$, $\chi(w)$ ends at $j$ and $b_w$ agrees on
$(w,\chi(w))$; for the other $w$ the incoming families are $1$ at $w$ and $\chi(w)$, and
$b'^\leftarrow_w=b_w$. So by \eqref{eq:transport-family}
$\Ten S(\rho^{\mathrm{in}}_{S,i}b'^\leftarrow)\approx_{e_X\delta D}\Ten S(b\cdot\rho^{\mathrm{in}}_{U,j}\circ\chi)$.
Substitution in the entry formula gives $\Ten S(A\circ\chi)\Pm{R_\chi}=\Pm{R_\chi}\Ten U(A)$. With
the step (unlabelled readings) we obtain, with the cost of each comparison:
\[
\begin{aligned}
 Q^X_{S,i}K(\chi',b')&=\Ten S(\rho^{\mathrm{in}}_{S,i})\Pm{U^0_{S,i}}\Ten T(b')\Pm{R_{\chi'}}\\
 &\approx_{e_Xq}\Ten S(\rho^{\mathrm{in}}_{S,i}b'^\leftarrow)\Pm{U^0_{S,i}}\Pm{R_{\chi'}}
  &&\text{(transfer, by \eqref{eq:transport-transfer})}\\
 &\approx_q\Ten S(\rho^{\mathrm{in}}_{S,i}b'^\leftarrow)\Pm{R_\chi}\Pm{U^0_{U,j}}
  &&\text{(reindexing, by \eqref{eq:transport-reindex})}\\
 &\approx_{e_X\delta D}\Ten S(b)\Ten S(\rho^{\mathrm{in}}_{U,j}\circ\chi)\Pm{R_\chi}\Pm{U^0_{U,j}}
  =K(\chi,b)\,Q^Y_{U,j}
  &&\text{(labels, by \eqref{eq:transport-family})},
\end{aligned}
\]
at total cost $e_Xq+q+e_X\delta D=S_X$.
\end{proof}

\begin{corollary}\label{prop:comparison}
Let $X,Y\in\mathcal E$ and $\delta\ge0$.
\begin{enumerate}[label=(\alph*)]
\item For any two cell orders $l,r$ of $X$, $\dR(T_X(l),T_X(r))\le O_X$.
\item The permutations $U^0_{S,i}=\Theta_S(p^{\mathrm{in}}_{S,i})\,U_{S,i}$, with the same
  enumerations, are readings in the sense of \cref{lem:interchange} for the label permutations all
  equal to $1$; their final permutation $f^0_X$ satisfies $f_X=f^0_X\,\Theta(p^{\mathrm{bot}})$, and
  \[
   Q^X_{S,i}=\Ten S(\rho^{\mathrm{in}}_{S,i})\Pm{U^0_{S,i}},\qquad
   T_X(l)=\Pm{s_X}\,\Pi^X(\varnothing,l)\,\Ten{}(\rho^{\mathrm{bot}})\Pm{f^0_X}^{-1}.
  \]
\item Let $l$ and $r$ be segments of $X$ from $S$ to $T$ and of $Y$ from $U$ to $W$, let $(\chi,b)$
  be matched for $H$, and let $l$ and $r$ match for $H$ termwise. Then there are a bijection
  $\chi'\colon\mathcal F_X(T)\to\mathcal F_Y(W)$ and a family $b'$ on $\mathcal F_X(T)$ with
  $(\chi',b')$ matched for $H$ and
  $\dR(\Pi^X(S,l)K(\chi',b'),K(\chi,b)\Pi^Y(U,r))\le\len l\,S_X$.
\item If in (c) $T$ and $W$ consist of all cells and $H$ matches the end, then
  $\dR(\Pi^X(S,l)\Lambda_X,K(\chi,b)\Pi^Y(U,r)\Lambda_Y)\le\len l\,S_X+e_X\delta D$.
\item If $X$ is isomorphic to $Y$, then $\dR(T_X,T_Y)\le v_XS_X+e_X\delta D+O_Y$.
\end{enumerate}
\end{corollary}

\begin{proof}
Part (b) is the step (unlabelled readings) of the proof of \cref{lem:matched-step}; we use its
other steps throughout.

\emph{Step (orders).} Let $i\ne j$ be ready at $S$. The corrections $C_{S,i},C_{S,j}$ commute,
their families living on disjoint edges, and the edges ending at $j$ are untouched by the step at
$i$, so by \eqref{eq:transport-transfer}
$\Pm{U_{S,i}}C_{S\cup\{i\},j}^{-1}\approx_{e_Xq}C_{S,j}^{-1}\Pm{U_{S,i}}$ and
$Q^X_{S,i}Q^X_{S\cup\{i\},j}\approx_{e_Xq}C_{S,i}^{-1}C_{S,j}^{-1}\Pm{U_{S,i}U_{S\cup\{i\},j}}$.
With $i,j$ exchanged and the bound $J$ for the Hamming distance of the two permutation products of
an exchange in the proof of \cref{lem:interchange}, the two products of an exchange are within
$2e_Xq+J$. The exchange count and the conjugation argument of that proof apply to the length
$\rk(A-I)$, which is subadditive and invariant under inversion and conjugation; multiplying by
$\Pm{s_X}$ and $\Lambda_X$ proves (a).

\emph{Step (segments, bottom, isomorphism).} For (c) induct on $\len l$, starting from
$(\chi',b')=(\chi,b)$: if \cref{lem:matched-step} gives $(\chi_1,b_1)$ for the first cells and
induction gives $(\chi',b')$ for the rest, then
$Q^X\Pi^X_{\mathrm{rest}}K(\chi',b')\approx Q^XK(\chi_1,b_1)\Pi^Y_{\mathrm{rest}}
\approx K(\chi,b)Q^Y\Pi^Y_{\mathrm{rest}}$ within $\len l\,S_X$. For (d), take $(\chi',b')$ from
(c). If $\chi'(s)$ is the bottom edge of $Y$ at position $t$, the end condition makes $s$ the bottom
edge of $X$ at position $t$ and $b'_s$ agrees on $(s,\chi'(s))$. Both final permutations of (b)
enumerate the bottom wires by position, so $f^0_XR_{\chi'}=f^0_Y$, and by
\eqref{eq:transport-family}
\[
 \Lambda_X=\Ten{}(\rho^{\mathrm{bot}}_X)\Pm{f^0_X}^{-1}
 \approx_{e_X\delta D}\Ten{}(b')\Ten{}(\rho^{\mathrm{bot}}_Y\circ\chi')\Pm{R_{\chi'}}
 \Pm{R_{\chi'}}^{-1}\Pm{f^0_X}^{-1}=K(\chi',b')\Lambda_Y,
\]
whence (d) by (c). For (e), let $\chi_0$ match the top edges of $X$ and $Y$ by position. Both
start permutations enumerate the top wires by position, so
\begin{equation}\label{eq:transport-start}
 \Pm{s_X}\,K(\chi_0,1)=\Pm{s_Y}.
\end{equation}
For an isomorphism $\varphi$ let $H(s,t,\beta)$ mean $t=\varphi(s)$ and $\beta=1$. Then
$(\chi_0,1)$ is matched, $i$ and $\varphi(i)$ match and $H$ matches the end, since $\varphi$
preserves rules, ends with offsets and labels. As $\varphi$ maps the chosen order $l$ of $X$ to a
cell order of $Y$, (d) and \eqref{eq:transport-start} give $T_X\approx T_Y(\varphi(l))$ within
$v_XS_X+e_X\delta D$, and (a) for $Y$ adds $O_Y$.
\end{proof}

Call $\rho$ \emph{$\delta$-multiplicative} on $(X,Y)$ if
$\rk(\rho(x,g)\rho(x,h)-\rho(x,gh))\le\delta\card V$ whenever $(x,g)$ is the label of an edge of $X$
and $(x,h)$ that of an edge of $Y$, and put
$B=1+\len a+\max\bigl(\{0\}\cup\{v_X+e_X+b_X:X\in\mathcal E\}\bigr)$, the number $B_{\mathcal E}$
of the proof of \cref{thm:A}.

\begin{proposition}\label{prop:relations}
Let $X,Y,Z\in\mathcal E$ and $\delta\ge0$.
\begin{enumerate}[label=(\alph*)]
\item If $Z$ is a composite of $X$ and $Y$ and $\rho$ is $\delta$-multiplicative on $(X,Y)$, then
  $\dR(T_XT_Y,T_Z)\le O_Z+v_XS_Z+v_YS_Z+e_Z\delta D$.
\item If $Y$ is a dipole deletion of $X$, $\rho$ is $\delta$-multiplicative on $(X,X)$ and
  $\rho(x,1)=1$ for every letter $x$, then $\dR(T_X,T_Y)\le O_X+O_Y+v_YS_Y+2q+e_Y\delta D$.
\item Let $\delta>0$, let $\rho(x,h)=\rho_x(h)$ for a matrix block system for
  $(z,F(\mathcal E),\delta)$ of any loop $L$ at $a$ and any $z$ (\cref{sec:columns}), with any rule
  model over its set $V$, label permutations and reading system,
  and let $c=(3B(2B+1)+2+B)(\delta+1/N+2/(M+1))D$. Then $\dR(T_X,T_Y)\le c$ if $X$ is isomorphic to
  $Y$ or $Y$ is a dipole deletion of $X$, and $\dR(T_XT_Y,T_Z)\le c$ if $Z$ is a composite of $X$
  and $Y$. Hence, if $\phi$ is the homomorphism from the free group on the loops at $a$ to
  $\GL_D(k)$ with $\phi(X)=T_X$ on $\mathcal E$ and $\phi(X)=I$ elsewhere, then
  $\rk(\phi(w)-I)\le c$ for the corresponding $w=XY^{-1}$ and $w=XYZ^{-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step (seam).} Read $Z$ in the cell order $l'$ called $w$ in the composition step of the proof of
\cref{thm:A} (the chosen orders of $X$ and then $Y$, transported), split at a cut $S$. On the
first segment let $H_1(s,t,\beta)$ mean that $s$ is the image of $t$ in $Z$ and $\beta=1$. A wire of
$X$ entering a cell of $X$ retains its label in $Z$, so the cells of the first segment match for
$H_1$, and
\cref{prop:comparison}(c), started at $(\chi_0,1)$, gives $(u,1)$ with
$\Pi^Z_1K(u,1)\approx K(\chi_0,1)\Pi^X$ within $v_XS_Z$. Let $\sigma$ match the bottom edges
of $X$ with the top edges of $Y$ by position. As $f^0_X$ and $s_Y$ use the same boundary
enumeration, $R_\sigma=(f^0_X)^{-1}s_Y$; with \cref{prop:comparison}(b) and the substitution
identity, $K(\sigma,\rho^{\mathrm{bot}}_X)=\Lambda_X\Pm{s_Y}$ and
$K(u,1)K(\sigma,\rho^{\mathrm{bot}}_X)=K(\sigma u,\rho^{\mathrm{bot}}_X\circ u)$. On the second
segment let $H_2(s,t,\beta)$ mean either that $t$ is the top edge of $Y$ at position $j$, $s$ the
image of the bottom edge $\bar s$ of $X$ at position $j$ and $\beta=\rho(\lambda(\bar s))$, or that
$t$ leaves a cell, $s$ is its image and $\beta=1$. A seam wire with labels $(x,g)$ above and
$(x,h)$ below has label $(x,gh)$ in $Z$, where $\rho(x,g)$ agrees by $\delta$-multiplicativity; so
the cells match, $H_2$ matches the end, and \cref{prop:comparison}(d) gives
$\Pi^Z_2\Lambda_Z\approx K(\sigma u,\rho^{\mathrm{bot}}_X\circ u)\Pi^Y\Lambda_Y$ within
$v_YS_Z+e_Z\delta D$. With \eqref{eq:transport-start},
\[
 T_Z(l')=\Pm{s_Z}\Pi^Z_1\Pi^Z_2\Lambda_Z\approx\Pm{s_Z}\Pi^Z_1K(u,1)\Lambda_X\Pm{s_Y}\Pi^Y\Lambda_Y
 \approx\Pm{s_Z}K(\chi_0,1)\Pi^X\Lambda_X\,T_Y=T_XT_Y
\]
within $v_XS_Z+v_YS_Z+e_Z\delta D$, and \cref{prop:comparison}(a) for $Z$ adds $O_Z$.

\emph{Step (deleted pair).} Let $i,j$ be the deleted cells. By the deletion step of the proof of
\cref{thm:A} there are lists $l_1,l_2$ of cells of $Y$ such that $l_1l_2$ is a cell order of $Y$ and
$l_1,i,j,l_2$, transported, one of $X$; let $S$ be the cut of $X$ before $i$. With
$H_1(s,t,\beta)$ meaning that $t$ is the image of $s$ and $\beta=1$, \cref{prop:comparison}(c)
gives $(u,1)$ with $\Pi^Y_1K(u,1)\approx K(\chi_0,1)\Pi^X_1$ within $\len{l_1}S_Y$. Let
$\varpi$ map the input of $i$ at each offset to the output of $j$ at that offset and fix the other
edges of $\mathcal F_X(S)$. The edges ending at $j$ leave $i$ with labels $(x,1)$, so
$\rho^{\mathrm{in}}_{S\cup\{i\},j}=1$ as $\rho(x,1)=1$. Outside
$F_{S,i}\cup U^0_{S,i}F_{S\cup\{i\},j}$ an index passes through both steps of the readings of
\cref{prop:comparison}(b), the transition of $j$ reverses that of $i$ on tuples, auxiliary data and
copies, and the composite is $R_\varpi^{-1}$; hence
\[
 Q^X_{S,i}Q^X_{S\cup\{i\},j}=\Ten S(\rho^{\mathrm{in}}_{S,i})\Pm{U^0_{S,i}U^0_{S\cup\{i\},j}}
 \approx_{2q}K(\varpi,\rho^{\mathrm{in}}_{S,i}),
\]
and $K(u,1)K(\varpi,\rho^{\mathrm{in}}_{S,i})=K(\varpi u,\rho^{\mathrm{in}}_{S,i}\circ u)$. On the
suffix let $H_2(s,t,\beta)$ mean either that the image $s'$ of $s$ does not end at $i$, $t=s'$ and
$\beta=1$, or that $s'$ ends at $i$, $t$ is the output of $j$ at the same offset and
$\beta=\rho(\lambda(s'))$. An edge of $Y$ bypassing the pair with labels $(x,g)$ above and $(x,h)$
below has label $(x,gh)$, so agreement at a bypass is $\delta$-multiplicativity on $(X,X)$; hence
the cells match and $H_2$ matches the end.
\Cref{prop:comparison}(d) costs $\len{l_2}S_Y+e_Y\delta D$; combining the three comparisons with
\eqref{eq:transport-start} as above gives
$\dR(T_Y(l_1l_2),T_X(l_1,i,j,l_2))\le v_YS_Y+2q+e_Y\delta D$, and \cref{prop:comparison}(a) for
$X$ and for $Y$ proves \cref{prop:relations}(b).

\emph{Step (constants).} Matrix block systems satisfy the hypotheses of (a) and (b) on all pairs
from $\mathcal E$, and since $q,\delta D,J\le(\delta+1/N+2/(M+1))D$ and $v_X,e_X,b_X\le B$, each
bound of \cref{prop:comparison}(e) and of (a), (b) is at most $c$; right invariance of $\dR$ gives
the bounds for $\phi$.
\end{proof}


For $A\in\GL_m(k)$ write $\ell(A)=\rk(A-I)$. Let $H$ be a group and $E,F\subseteq H$ finite. We say
that \emph{$E$-models separate $F$} over $k$ if there is a real $c>0$ such that for every real
$\varepsilon>0$ there are $m>0$ and a homomorphism $\varphi\colon H\to\GL_m(k)$ with
$\ell(\varphi(r))\le\varepsilon m$ for $r\in E$ and $cm\le\ell(\varphi(x))$ for $x\in F$.

\begin{proof}[Proof of \cref{thm:B}]
Necessity is in \cref{prop:structure}(d). Fix a field $k$ and assume $\Rall a{\LSof k}$.

\emph{Step (one reduced loop).} Let $L$ be a reduced loop at $a$ and $R$ a finite set of defining
relators of $\Amb a$ in $H=\Fr{\text{loops at }a}$. Then $R$-models separate $\{L\}$. Choose a
finite set $\mathcal E\ni L$ of loops such that every $r\in R$ is $XX'^{-1}$ with
$X,X'\in\mathcal E$ isomorphic or $X'$ a dipole deletion of $X$, or $X_1X_2X^{-1}$ with
$X_1,X_2,X\in\mathcal E$ and $X$ a composite of $X_1$ and $X_2$. Let $C=3B(2B+1)+2+B$ with $B$
the constant of $\mathcal E$ in \cref{prop:relations}. By \cref{prop:columns} there are $z$ and
$n>0$ such that for all $\delta>0$, $N>0$ and $M$ with $2v_Ln\le M+1$ there are matrix readings $T_X\in\GL_D(k)$ ($X\in\mathcal E$) of some dimension $D>0$ with
$D/(2n)\le\ell(T_L)$. For $\varepsilon>0$ the parameter choice in the proof of \cref{thm:A}, with this $C$ in place of $4B$,
gives
$\delta>0$, $N>0$ and $M$ with $2v_Ln\le M+1$ and $C(\delta+1/N+2/(M+1))\le\varepsilon$. By
\cref{prop:relations} the homomorphism $\varphi\colon H\to\GL_D(k)$ extending $X\mapsto T_X$ has
$\ell(\varphi(r))\le C(\delta+1/N+2/(M+1))D\le\varepsilon D$ for every $r\in R$. The constant is $1/(2n)$.

\emph{Step (two tests and tensor powers).} For $A\in\GL_m(k)$ let $A^+\in\GL_{3m}(k)$ be the block
diagonal matrix with blocks $A,I,I$ of size $m$; then $\ell(A^+)=\ell(A)\le m$ and $(AB)^+=A^+B^+$.
Let $\varphi\colon H\to\GL_m(k)$ and $\psi\colon H\to\GL_{m'}(k)$ be homomorphisms. Then
$x\mapsto\varphi(x)^+\otimes\psi(x)^+$ is a homomorphism $H\to\GL_{9mm'}(k)$, and for $x\in H$
\[
 m'\,\ell(\varphi(x))+m\,\ell(\psi(x))\le\ell\bigl(\varphi(x)^+\otimes\psi(x)^+\bigr)\le
 3m'\,\ell(\varphi(x))+3m\,\ell(\psi(x)).
\]
The upper bound follows from $Q\otimes Q'-I=(Q-I)\otimes Q'+I\otimes(Q'-I)$, the lower one from
\cref{lem:amplification}(a), applied to $\varphi(x)^+$ and
$\psi(x)^+$, of sizes $3m$ and $3m'$, with $\ell(\varphi(x))\le m$ and $\ell(\psi(x))\le m'$. Suppose
that $E$-models separate finite sets $F_1$ and $F_2$ with constants $c_1$ and $c_2$, and let
$\varepsilon>0$. For models $\varphi$ of $F_1$ and $\psi$ of $F_2$ at tolerance $\varepsilon$ the
tensor product has $\ell\le6\varepsilon mm'\le\varepsilon\cdot9mm'$ on $E$ and
$\ell\ge\min(c_1,c_2)mm'$ on $F_1\cup F_2$; so $E$-models separate $F_1\cup F_2$ with the constant
$\min(c_1,c_2)/9$. The homomorphism $H\to\GL_1(k)$ with value $I$ shows that $E$-models separate
$\varnothing$ with the constant $1$, so by induction $E$-models separate every finite set whose
singletons they separate.

For $l\in\N$, $x\mapsto(\varphi(x)^+)^{\otimes l}$ is a homomorphism $H\to\GL_{(3m)^l}(k)$. By the
tensor power rank inequalities of batch \texttt{B0187} of \cite{clarelab2026math}, for a square
matrix $Q$ of size $p>0$ we have $\rk(Q^{\otimes l}-I)\le l\,p^l\rk(Q-I)/p$, and if
$3\rk(Q-I)\le p$, then $\frac13\bigl(1-(1-3\rk(Q-I)/p)^l\bigr)p^l\le\rk(Q^{\otimes l}-I)$. For
$Q=\varphi(x)^+$ and $p=3m$ this gives
\[
 \tfrac13\bigl(1-(1-\ell(\varphi(x))/m)^l\bigr)(3m)^l\le\ell\bigl((\varphi(x)^+)^{\otimes l}\bigr)
 \le l\,(3m)^{l-1}\ell(\varphi(x)).
\]
Suppose that $E$-models separate a finite set $F'$ with a constant $c$, choose $l\in\N$ with
$(1-c)^l<1/4$, and let $\varepsilon'>0$. For a model $\varphi$ of $F'$ at tolerance
$\varepsilon'/(l+1)$ the $l$-th tensor power of $\varphi^+$ has
$\ell\le l(3m)^{l-1}\varepsilon'm/(l+1)\le\varepsilon'(3m)^l$ on $E$, and on $F'$, where
$\ell(\varphi(x))/m\ge c$, it has $\ell\ge\frac13(1-(1-c)^l)(3m)^l\ge(3m)^l/4$.

\emph{Step (the finite test).} Let $\sigma$ be the section of \cref{lem:support}(c). Let $F\subseteq\Hpic[g]a$
be finite and $\varepsilon>0$, and let $R$ and $C'\ge1$ be the finite set $E$ and the
constant $C$ of \cref{lem:relators}(a) for the defining relators of $\Amb a$, $S=\Hpic[g]a$ and
$\sigma$ in place of $\theta$. By the first step $R$-models separate $\{\sigma(x)\}$ for every
$x\in F\setminus\{1\}$, so by the second they separate $\sigma(F\setminus\{1\})$.
With $\varepsilon'=\varepsilon/C'$ the second step gives $\varphi\colon H\to\GL_m(k)$, $m>0$, with
$\ell(\varphi(r))\le\varepsilon m/C'$ on $R$ and
$m/4\le\ell(\varphi(\sigma(x)))$ for $x\in F\setminus\{1\}$. The function $\ell\circ\varphi$ is an
invariant length by subadditivity and invariance of rank. Put $\theta=\varphi\circ\sigma$. Then $\theta(1)=I$; for
$x,y\in F$, since $\rk(V-U)=\ell(UV^{-1})$ for invertible $U,V$, \cref{lem:relators}(a) gives
$\rk(\theta(xy)-\theta(x)\theta(y))=\ell\bigl(\varphi(\sigma(x)\sigma(y)\sigma(xy)^{-1})\bigr)\le
C'\varepsilon m/C'=\varepsilon m$; and $\rk(\theta(x)-I)\ge m/4$ for $x\in F\setminus\{1\}$. Hence
$\Hpic[g]a$ is linear sofic over $k$ with the constant function $1/4$.
\end{proof}

\section{Wreath products and counterexamples}\label{sec:wreath}


\paragraph{The groups.} Let $\Pst=\langle x,y,z\mid x=xy,\ z=yz\rangle$ be the presentation over
three distinct letters $x,y,z$ with two names $l,r$, $\lhs l=x$, $\rhs l=xy$, $\lhs r=z$ and
$\rhs r=yz$; its sides are nonempty. For a group $A$ let $G(A)$ be the family with
$G(A)_x=G(A)_z=\Unit$ and $G(A)_y=A$, and put $D_A=\Hpic[\gpl]{xz}(\Pst,G(A))$. The restricted
regular wreath product $A\wr\Z$ is written $\Wrp A$: the set of pairs $(f,q)$ with $q\in\Z$ and
$f\colon\Z\to A$ of finite support $\supp f=\{i:f(i)\ne1\}$, with
\[
(f,q)(g,r)=\bigl(i\mapsto f(i)g(i-q),\,q+r\bigr),\qquad (f,q)^{-1}=\bigl(i\mapsto f(i+q)^{-1},\,-q\bigr).
\]
For $a\in A$ and $i\in\Z$ let $a_i$ have the value $a$ at $i$, the value $1$ elsewhere and shift
$0$, and let $t=(1,1)$; then $t^qa_it^{-q}=a_{q+i}$. For a group $K$, $K^{(0)}=K$ and
$K^{(j+1)}=[K^{(j)},K^{(j)}]$. The presentations $\Tp n$ are over one alphabet, the letters $y$,
$x_i$ and $z_i$ for $i\in\N$. Put $v_0=y$ and $v_i=x_iz_i$ for $i\ge1$. The presentation $\Tp0$
has no names, and $\Tp{i+1}$ has the names of $\Tp i$ and two further names with the rules
$x_{i+1}=x_{i+1}v_i$ and $z_{i+1}=v_iz_{i+1}$; so $\Tp n$ has exactly the rules $x_i=x_iv_{i-1}$
and $z_i=v_{i-1}z_i$ for $1\le i\le n$, and $x_0,z_0$ occur in none. Let
$\Dit n=\Hpic[\gpl,1]{v_n}(\Tp n)$, $H_0=1$ and $H_{i+1}=\Wrp{H_i}$. Thompson's group $\Fth$ is the
subgroup of $\Sym(\{0,1\}^{\N})$ generated by the permutations $\sigma$ that are strictly
increasing for the lexicographic order and are prefix replacements: for some finite list of pairs
$(p,q)$ of finite binary words, every sequence begins with some listed $p$, and $\sigma(pu)=qu$ for
every listed pair and every $u\in\{0,1\}^{\N}$.

\begin{proposition}\label{prop:wreath}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every group $A$ there is an isomorphism $D_A\cong\Wrp A$. Moreover $D_A$ is residually
  finite if and only if $A$ is residually finite and abelian, and $D_A$ is LEF if and only if $A$ is
  LEF. If $ab\ne ba$ for some $a,b\in A$, then for every field $k$, every $d\in\N$ and every
  homomorphism $\rho\colon D_A\to\GL_d(k)$, $\rho$ is not injective. Finally
  $\Hpic[\gpl,1]{xz}(\Pst)\cong\Z$.
\item Let $n\ge1$. There is an isomorphism $\Dit n\cong H_n$, and some finite set $E\subseteq\Dit n$
  with $\card E\le n$ generates $\Dit n$. We have $\Dit n^{(n)}=1$ and $\Dit n^{(n-1)}\ne1$, and $\Dit n$ is LEF.
  No homomorphism $\Fth\to\Dit n$ is injective. $\Dit n$ is residually finite if and only if $n\le2$. If
  $n\ge3$, then for every field $k$, every $d\in\N$ and every homomorphism
  $\rho\colon\Dit n\to\GL_d(k)$, $\rho$ is not injective.
\end{enumerate}
\end{proposition}

Gruenberg's criterion says that for residually finite groups $\Delta,\Gamma$ the restricted
regular wreath product $\Delta\wr\Gamma$ is residually finite if and only if $\Gamma$ is finite or
$\Delta$ is abelian \cite[Theorem~3.2, p.~42]{Gruenberg}. Vershik and Gordon prove that the
restricted wreath product of two LEF groups is LEF \cite[\S2, $4^\circ$, theorem~(ii),
p.~88]{VershikGordon}, and Cornulier characterises the LEF permutational wreath products
$B\wr_{G/H}G$ with $B\ne1$: they are those with $B$ and $G$ LEF and $H$ approximatively of finite
index in $G$ \cite[Proposition~1.5]{Cornulier}, the case $H=1$ being the theorem of Vershik and
Gordon \cite[Corollary~1.6]{Cornulier}. Vapné proves that if $A\wr B$ with $B$ infinite has a
faithful matrix representation, then $A$ is a torsion-free abelian group in characteristic $0$ and
an abelian $p$-group in characteristic $p>0$ \cite[p.~110 and Lemmas~14 and~15,
pp.~112--113]{Vapne}. Guba and Sapir prove that $G\wr\Z$ is a diagram group for every diagram group
$G$ \cite[Theorem~11, p.~23]{GubaSapir} and that the left-associated wreath products of $n$
infinite cyclic groups are diagram groups soluble of degree $n$ \cite[the paragraph before
Corollary~20, p.~31]{GubaSapir}.

\begin{proof}
\emph{Step (lamps and the shift).} For every $i$, $a\mapsto a_i$ is an injective homomorphism
$A\to\Wrp A$, and $a_i$ commutes with $b_j$ for $i\ne j$. For every finite $J\supseteq\supp f$,
$(f,q)=\bigl(\prod_{i\in J}f(i)_i\bigr)t^q$, by evaluation at each site; so the $a_0$ and $t$
generate $\Wrp A$, and two homomorphisms from $\Wrp A$ that agree on them are equal. Let
$\varphi\colon A\to K$ be a homomorphism and $\tau\in K$ such that $\varphi(a)$ commutes with
$\tau^m\varphi(b)\tau^{-m}$ for all $a,b\in A$ and $m\ne0$. Conjugating by $\tau^i$ shows that the
images of $\varphi_i=\tau^i\varphi(-)\tau^{-i}$ and $\varphi_j$ commute for $i\ne j$, so
$(f,q)\mapsto\bigl(\prod_{i\in J}\varphi_i(f(i))\bigr)\tau^q$ does not depend on the order or on
$J$. It is a homomorphism: move $\tau^q$ across the second product, reindex by $i\mapsto i+q$,
enlarge both products to the union of the supports and collect at each site in the order $f(i)$,
$g(i-q)$. It sends $a_0$ to $\varphi(a)$ and $t$ to $\tau$. An isomorphism $A\cong B$ induces
$\Wrp A\cong\Wrp B$ sitewise, and if $A$ is trivial, $(f,q)\mapsto q$ is an isomorphism
$\Wrp A\cong\Z$.

\emph{Step (the two insertions).} Let $G$ be a family of groups on $x,y,z$ and $A=G_y$. Put
$w_m=xy^mz$ for $m\in\N$, and let $l_m,r_m\colon w_m\to w_{m+1}$ be the elementary diagrams of
$(l,+)$ in the contexts $[]$, $y^mz$ and of $(r,+)$ in the contexts $xy^m$, $[]$. The input of a
signed rule occurs in $w_m$ only as $x$ at the start, $z$ at the end, and for $m>0$ as $xy$ at the
start and $yz$ at the end; so the words $c$ with $xz\reach\gpl c$ are the $w_m$, and an elementary
diagram with source $w_m$ is $l_m$, $r_m$, or for $m>0$ the reverse $\bar l_{m-1}$ or $\bar
r_{m-1}$ of $l_{m-1}$ or $r_{m-1}$. Let $p_0$ be the identity at $w_0=xz$, $p_{m+1}=p_ml_m$ and
$\bar p_m$ the reverse composite; cancelling the dipoles from the seam outwards
(\cref{def:relations}(c)) reduces $p_m\bar p_m$ and $\bar p_mp_m$ to identities. For $D\colon
w_m\to w_j$ put $\lambda(D)=\cls{p_mD\bar p_j}\in\Amb{xz}(\Pst,G)$. Then $\lambda(DE)=\lambda(D)\lambda(E)$, as
the intervening $\bar p_jp_j$ reduces, $\lambda(D)=\cls D$ for a loop $D$ at $xz$, and
$\lambda(l_m)=\cls{p_{m+1}\bar p_{m+1}}=1$. The composites $l_mr_{m+1}$ and $r_ml_{m+1}$ are
isomorphic, by exchanging their two cells, so $\lambda(r_{m+1})=\lambda(r_m)$; call this element
$s$ and put $\tau=s^{-1}=\lambda(\bar r_0)$.

For $g\in A^m$ let $U_m(g)$ be $\lambda$ of the straight loop at $w_m$ with labels $1$ on $x,z$ and
$g_i$ on the $y$ at offset $i$ ($1\le i\le m$); $U_m$ is a homomorphism, as straight loops compose
coordinatewise. A label on a context wire passes an elementary cell unchanged, and on the new $y$
the label is $1$; so $S\,l_m$ and $l_m\,S'$ are isomorphic for the straight loops $S$ of $g$ at
$w_m$ and $S'$ of $(1,g)$ at $w_{m+1}$, and similarly for $r_m$, which gives
\[
U_{m+1}(1,g)=U_m(g),\qquad U_m(g)\,s=s\,U_{m+1}(g,1).
\]
Let $c_k(a)=U_{k+1}(a,1,\dots,1)$, the label $a$ on the first $y$ of $w_{k+1}$. By the first
identity the label $a$ at offset $i$ of $w_m$, with $1$ elsewhere, gives $c_{m-i}(a)$, and by the
second $\tau c_k(a)\tau^{-1}=c_{k+1}(a)$. For $k\ge1$, $c_0(a)$ and $c_k(b)=\tau^kc_0(b)\tau^{-k}$
are the images under $U_{k+1}$ of the tuples with $a$ at offset $k+1$ and with $b$ at offset $1$,
so they commute; conjugating by $\tau^{-k}$ with $a,b$ exchanged gives the negative exponents. By
the first step there is a homomorphism $j_*\colon\Wrp{G_y}\to\Amb{xz}(\Pst,G)$ with $j_*(a_0)=c_0(a)$
and $j_*(t)=\tau$, hence $j_*(a_k)=c_k(a)$ for $k\ge0$: a lamp at site $k$ is a label on the first $y$
of $xy^{k+1}z$ read back through $k+1$ insertions at $x$, and the shift is the inverse of a
normalised insertion at $z$. By \cref{lem:identification}(a), $j_*$ is injective.

Now let $G_x$ and $G_z$ be trivial. By induction on readability, every diagram $D\colon w_m\to c$
readable in $\gpl$ has $c=w_j$ for some $j$ and $\lambda(D)\in j_*(\Wrp{G_y})$: a planar permutation
diagram at $w_m$ is a straight loop, with labels $1$ on $x$ and $z$, and
$\lambda(D)=U_m(g)=\prod_{i=1}^mc_{m-i}(g_i)$; an elementary diagram has $\lambda(D)\in\{1,\tau^{-1},
\tau\}$; and $\lambda$ is multiplicative on composites. For a readable loop $D$ at $xz$ this gives
$\cls D=\lambda(D)\in j_*(\Wrp{G_y})$. Conversely $c_0(a)=\cls{l_0S\bar l_0}$, with $S$ the straight loop
of $a$ at $w_1$, and $\tau=\cls{l_0\bar r_0}$ are classes of readable loops at $xz$. As $\Hpic[\gpl]{xz}(\Pst,G)$ is generated by the classes of
the readable loops at $xz$ (\cref{def:groups}) and $j_*(\Wrp{G_y})$ is generated by the $c_0(a)$ and
$\tau$, the two subgroups are equal, and $j_*$ is an isomorphism of $\Wrp{G_y}$ onto
$\Hpic[\gpl]{xz}(\Pst,G)$. Guba and Sapir identify the diagram product of $\Pst$ at $xz$ with the
groups $1,A,1$ with $A\wr\Z$; the proof of \cite[Example~10, p.~22]{GubaSapir} uses the two families
of insertion edges ($x\to xy$ and $z\to yz$) and the maximal tree formed by the first.

\emph{Step (finite quotients).} $\Wrp A$ is residually finite if and only if $A$ is residually
finite and abelian. If $\Wrp A$ is residually finite, so is $A$, along $a\mapsto a_0$; and for
$a,b\in A$ and a homomorphism $\pi$ to a finite group in which $\pi(t)$ has order $m>0$,
$\pi(b_0)=\pi(t^mb_0t^{-m})=\pi(b_m)$ commutes with $\pi(a_0)$, so $\pi((ab)_0)=\pi((ba)_0)$, and
residual finiteness forces $ab=ba$. Conversely let $A$ be abelian and residually finite,
$U\trianglelefteq A$ of finite index and $N>0$. As the base $(A/U)^{\Z/N}$ of the finite wreath
product $(A/U)\wr(\Z/N)$ is abelian, the first step gives a homomorphism to it sending $a_0$ to the
lamp $aU$ at $0$ and $t$ to the translation by $1$, hence $(f,q)$ to $h\mapsto\prod_{i\equiv
h}f(i)U$ with shift $q\bmod N$. It separates $(f,q)\ne1$ from $1$: for $q\ne0$ with $U=A$ and
$N=\abs q+1$, and otherwise with $f(i)\ne1$, $f(i)\notin U$ and $N=1+\sum_{j\in\supp f}\abs{j-i}$,
as then no other site of $\supp f$ is congruent to $i$.

\emph{Step (local models).} $\Wrp A$ is LEF if and only if $A$ is LEF; one direction restricts a
finite test along $a\mapsto a_0$. Conversely, for finite $E\subseteq\Wrp A$ let the integer $L\ge0$
bound $\abs q$ and $\abs i$ for $(f,q)\in E$ and $i\in\supp f$, let $\psi\colon A\to K$ map to a
finite group with $\psi(1)=1$, multiplicative and injective on the set $T$ of values of elements of
$E$, put $N=4L+2$, and map $(f,q)$ to $(h\mapsto\psi(f(\hat h)),\,q\bmod N)\in K\wr(\Z/N)$, with
$\hat h\in(-N/2,N/2]$ representing $h$. This map fixes $1$, is injective on $E$ as $2L<N$ and $\psi$ is
injective on $T$, and is multiplicative on $E$ as $\psi$ is multiplicative on $T$ and nothing wraps
around: for $(f,q),(g,r)\in E$ the arguments $\hat h-q$ and $\widehat{h-q}$ of $g$ both represent
$h-q$ and so agree whenever one lies in $[-L,L]$, as $[-2L,2L]\subseteq(-N/2,N/2]$, and $g$ is $1$
outside $[-L,L]$.

\emph{Step (linear images).} If a group $K$ has subgroups $B_i$ ($i\in\N$) such that elements of
$B_i$ and $B_{i'}$ commute for $i\ne i'$ and each $B_i$ contains elements $g_i,h_i$ that do not
commute, then for every field $k$ and $d\in\N$ no homomorphism $\rho\colon K\to\GL_d(k)$ is
injective. Suppose that some such $\rho$ is injective; then the spaces $C_j$ of $d\times d$ matrices over $k$ commuting with $\rho(B_i)$
for all $i<j$ form a chain with $\rho(g_j)\in C_j\setminus C_{j+1}$, so $\dim C_j+j\le d^2$ for
every $j$, which fails at $j=d^2+1$. If two elements of $A$ do not commute, the subgroups
$B_i=\{e_i:e\in A\}$ of $\Wrp A$ satisfy these hypotheses.

\emph{Step (part (a)).} For $G=G(A)$ the end groups are trivial, so the step on the two insertions
gives $D_A\cong\Wrp A$, and for the trivial group at every letter it gives
$\Hpic[\gpl,1]{xz}(\Pst)\cong\Wrp1\cong\Z$ by the first step. Residual finiteness, local
embeddability and injective maps to $\GL_d(k)$ pass along isomorphisms, so the steps on finite
quotients, local models and linear images give the rest of~(a).

\emph{Step (generators and derived series).} If a set of at most $m$ elements generates $A$, its
elements at site $0$ together with $t$ generate $\Wrp A$, by the first step. For $j\ge0$, every
element of $\Wrp A^{(j+1)}$ has shift $0$ and all its values in $A^{(j)}$: a commutator has shift
$0$, and commutators of elements of shift $0$ are computed sitewise. Since distinct sites
commute, $P(c,d)=c_1d_0$ is a homomorphism $A\times A\to\Wrp A$, and
$tc_0t^{-1}c_0^{-1}=c_1c_0^{-1}=P(c,c^{-1})$. Put $E_j=P^{-1}(\Wrp A^{(j+1)})\le A\times A$. The commutator calculation gives
$\mathrm{pr}_1(E_0)=A$. Since $[E_j,E_j]\le E_{j+1}$, induction gives $A^{(j)}\le\mathrm{pr}_1(E_j)$.
Evaluation at site $1$ now proves $\Wrp A^{(j+1)}\ne1$ whenever $A^{(j)}\ne1$, and $A^{(j)}=1$
implies $\Wrp A^{(j+1)}=1$ by the sitewise computation.

\emph{Step (part (b)).} By \cref{lem:identification}(c), $\Dit n\cong H_n$, and all the properties in (b) pass along
this isomorphism. Starting from the empty generating set of $H_0=1$, the step on generators and derived
series gives generating sets of at most $n$ elements of $H_n$ and $H_n^{(n)}=1$. The shift $t$ of
$H_1$ is not $1$, so $H_1^{(0)}\ne1$, and the same step gives $H_n^{(n-1)}\ne1$ for $n\ge1$. An
injective homomorphism $\Fth\to H_n$ would map $\Fth^{(n)}$ into $H_n^{(n)}=1$, whereas $\Fth$ is not
soluble. As $H_0$ is LEF, the step on local models makes every $H_n$ LEF. By the first
step and the step on finite quotients $H_1\cong\Z$ is residually finite and abelian, so $H_2$ is
residually finite. For $n\ge3$ the group $H_{n-1}=\Wrp{H_{n-2}}$ is not abelian: $H_{n-2}$ contains
some $e\ne1$, as $n-2\ge1$, and $te_0t^{-1}=e_1\ne e_0$. So $H_n$ is not residually finite, by the
step on finite quotients, and for every field $k$ and $d\in\N$ no homomorphism $H_n\to\GL_d(k)$ is
injective, by the step on linear images.
\end{proof}

\begin{corollary}\label{cor:sym3}
Let $A=\Sym(\nset3)$. Then $\Rall{xz}\RF$ holds for $\Pst$ and $G(A)$ in the geometry $\gpl$; the picture product
$\Hpic[\gpl,1]{xz}(\Pst)$ with trivial letter groups is isomorphic to $\Z$ and residually finite;
$D_A\cong\Wrp A$; $D_A$ is LEF and not residually finite; and for every field $k$ and every
$d\in\N$ no homomorphism $D_A\to\GL_d(k)$ is injective. The rule $l$ has $\len{\lhs l}=1$ and
$\len{\rhs l}=2$, and the following statement is false: for every presentation $P$ whose rules have
nonempty sides, every family $G$ and every word $a$, if $\Hpic[\gpl,1]a$ is residually finite and
$\Rall a\RF$ holds in the geometry $\gpl$, then $\Hpic[\gpl]a$ is residually finite.
\end{corollary}

\begin{proof}
The finite groups $\Unit$ and $A$ are residually finite and LEF, $\Z$ is residually finite, the
subgroups $N\Z$ with $N>0$ meeting in $0$, and the transpositions $(0\ 1)$ and $(1\ 2)$ of $\nset3$
do not commute, their composites sending $0$ to $1$ and to $2$. So \cref{prop:wreath}(a) gives the
first sentence, and the data $\Pst$, $G(A)$, $xz$ violate the statement of the second.
\end{proof}

Gruenberg gives $S_3\wr\Z$, for the regular action of an infinite cyclic group, as a soluble group
with the maximal condition on normal subgroups that is not residually finite
\cite[Theorem~3.1 and the example following it, p.~41]{Gruenberg}.

\begin{corollary}\label{cor:iterated}
$\Dit1\cong\Z$, $\Dit2\cong\Wrp\Z$ and $\Dit3\cong\Wrp{\Wrp\Z}=(\Z\wr\Z)\wr\Z$; $\Dit1$ and $\Dit2$
are residually finite; some set $E\subseteq\Dit3$ with $\card E\le3$ generates $\Dit3$;
$\Dit3^{(3)}=1\ne\Dit3^{(2)}$; $\Dit3$ is LEF; no homomorphism $\Fth\to\Dit3$ is injective; $\Dit3$ is
not residually finite; and for every field $k$ and every $d\in\N$ no homomorphism
$\Dit3\to\GL_d(k)$ is injective.
\end{corollary}

\begin{proof}
This is \cref{prop:wreath}(b) at $n=1,2,3$ together with $\Wrp1\cong\Z$ and the functoriality of
$\Wrp{-}$ in the first step of its proof.
\end{proof}

Gruenberg observes in \S3.2, using Theorem~3.1 for a property $\mathcal P$ inherited by subgroups,
that three nontrivial transitive abelian residually $\mathcal P$ permutation groups cannot give a
residually $\mathcal P$ left-associated wreath product unless the last group has $\mathcal P$
\cite[Theorem~3.1 and \S3.2, p.~41]{Gruenberg}, and Robinson that for infinite cyclic $X,Y,Z$ the
group $(X\wr Y)\wr Z$ has no faithful finite-dimensional representation over any field
\cite[15.1.5, p.~454]{Robinson}.

\section{Open questions}\label{sec:open}

Let $P$ be a presentation whose relations have nonempty sides, not all of them length preserving,
let $g$ be the annular or the symmetric geometry and let $a$ be a word. For which such $P$, $g$ and
$a$ is $\Hpic[g]a$ residually finite for every family $G$ of groups such that $G_x$ is residually
finite for every letter $x$ of every word $c$ with $a\reach g c$? For which is $\Hpic[g]a$ locally
embeddable into finite groups for every family $G$ such that every such $G_x$ is?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Squier vertex groups and the wreath product identifications}\label{app:squier}


Guba and Sapir identify the diagram group of a directed $2$-complex at a $1$-path with the
fundamental group of its Squier complex \cite[Theorem~3.4, p.~9]{GubaSapirDirected}, without labels,
and note that this is similar to a statement of Kilibarda \cite{Kilibarda}.
For labelled diagrams Genevois defines a Squier complex on positive words, for presentations without a
relation and its reverse \cite[\S10, p.~191]{GenevoisQuasi}, and identifies its fundamental groupoid
with the diagram groupoid \cite[Definition~10.6 and Theorem~10.8, p.~194, Corollary~10.9,
p.~195]{GenevoisQuasi}; in the survey $D(P,G,w)\cong\pi_1(S(P,G),w)$ for positive words $w$
\cite[Definition~4.39 and Proposition~4.40, p.~98]{GenevoisSurvey}, with upper labels multiplied by
lower ones as in \cref{def:relations} \cite[before Definition~4.38, p.~97]{GenevoisSurvey}.
\Cref{prop:squier} concerns the map to the readable subgroup $\Hpic[\gpl]w$ of $\Amb w$, at every word
and for every presentation with nonempty sides. The readable diagrams considered in this appendix are planar. We continue to
use arbitrary diagrams when defining maps on the ambient groups.

\paragraph{Juxtaposition and pieces.} Let all sides be nonempty. For $D\colon a\to b$ and
$E\colon c\to d$, the diagram $D\otimes E\colon ac\to bd$ puts $E$ to the right of $D$, enumerates
the cells of $E$ after those of $D$, and shifts its exterior offsets by $\len a$ and $\len b$ at the top and
bottom respectively. Comparing incidence
systems as in the proof of \cref{prop:structure} shows that $\otimes$ preserves reductions in each variable, is associative and unital up to isomorphism,
and satisfies $(D\otimes E)(D'\otimes E')\cong(DD')\otimes(EE')$. So $T\mapsto T\otimes1_c$ and
$T\mapsto1_c\otimes T$ induce homomorphisms of ambient groups, as does every map of loops that
preserves reductions and composites up to reduction. The inclusion $I$, retagging the cells of a
diagram over $Q$ by the inner names of the extension $Q^+$ below, has these properties and preserves
readability. If all letter groups are trivial, a readable diagram extended by identities on both
sides is equivalent to a readable one. A planar permutation diagram $a\to c$ has $c=a$ and is
isomorphic to a straight loop; an elementary diagram is isomorphic to the canonical one of its
contexts and signed rule, and those of $(r,+)$ and $(r,-)$ cancel in either order; a straight
diagram with labels $1$ on the block of a rule passes through its elementary diagram, unchanged on
the contexts. For an interpretation, evaluation of $D\otimes E$ concatenates the evaluations of the
two parts, an elementary diagram of $\rho$ applies $T_\rho$ on its block, and the inverse evaluation
of a straight loop with labels $l$ applies $\varphi_{a_i}(l_i)$ at each position $i$.

\begin{definition}\label{def:squier}
Let $P$ be a presentation and $G$ a family of groups. The \emph{Squier groupoid} $\Sq(P,G)$ is the
quotient of the free groupoid on the following quiver. Its vertices are all words. For every name $r$ and all words $a,b$ there is an arrow
$e(a,r,b)\colon a\lhs r b\to a\rhs r b$, and for every word $w$ and every
$g\in G(w)=\prod_{i<\len w}G_{w_i}$ there is an arrow $L_w(g)\colon w\to w$. Writing composites in
the order of traversal, we impose three families of relations, each quantified over its own
variables: the squares for all names $r,s$ and words $a,b,c$, the multiplication triangles for all
words $w$ and $g,h\in G(w)$, and the cylinders for all $r$, $a$, $b$, $p\in G(a)$ and $q\in G(b)$:
\[
\begin{aligned}
e(a,r,b\lhs s c)\,e(a\rhs r b,s,c)&=e(a\lhs r b,s,c)\,e(a,r,b\rhs s c),\\
L_w(g)\,L_w(h)&=L_w(gh),\\
e(a,r,b)\,L_{a\rhs r b}(p,1,q)&=L_{a\lhs r b}(p,1,q)\,e(a,r,b),
\end{aligned}
\]
where $(p,1,q)$ lists the entries of $p$, the identity at each position of the side of $r$, and the
entries of $q$. Put $S_w=\Sq(P,G)(w,w)$, a group with the product $fg$ ($f$, then $g$). For a path
$\gamma$ of arrows and formal reverses from $u$ to $w$ let $D(\gamma)\colon u\to w$ be the identity
diagram at $u$ followed, step by step, by the elementary diagram of $(r,+)$ in the contexts $a,b$ for
$e(a,r,b)$, of $(r,-)$ for its reverse, by the straight diagram with labels $g$ for $L_w(g)$ and
$g^{-1}$ for its reverse; $\langle\gamma\rangle\in\Sq(P,G)(u,w)$ is the class of $\gamma$. A \emph{comparison} at
$w$ is a homomorphism $c\colon S_w\to\Hpic[\gpl]w$ with $\iota_w c(\langle\gamma\rangle)=\cls{D(\gamma)}$
in $\Amb w$ for every path $\gamma$ from $w$ to $w$.
\end{definition}

\paragraph{Extensions.} For a presentation $Q$, letters $x,z$ and a word $v$, the presentation
$Q^+=Q^+(x,z;v)$ has the names of $Q$, called inner, with their sides, and two further names $l,r$
with $\lhs l=x$, $\rhs l=xv$, $\lhs r=z$, $\rhs r=vz$; thus $\Pst$ is $Q^+(x,z;y)$ for $Q$ without
names, and $\Tp{n+1}=\Tp n^+(x_{n+1},z_{n+1};v_n)$. A \emph{block} is a word $C$ with
$v\reach{\gpl}C$ in $Q$. For a list $B$ of blocks, $\card B$ is its length, $b(B)$ the concatenation
of its blocks and $w(B)=x\,b(B)\,z$. The data $(Q,x,z,v)$ satisfy the \emph{block conditions} if both
sides of every rule of $Q$ and $v$ are nonempty, $x\ne z$, neither $x$ nor $z$ occurs in $v$ or in a
side of $Q$, every factorisation $b(B)=a\,\inw(\rho)\,d$ at a signed rule $\rho$ of $Q$ has
$B=L\,C\,M$ with $C=a_0\,\inw(\rho)\,d_0$, $a=b(L)a_0$ and $d=d_0\,b(M)$, and if $b(B)$ begins (ends)
with $v$, the first (last) block of $B$ is $v$.

Let $Q$ have nonempty sides. Write $l\colon x\to xv$, $\bar l\colon xv\to x$, $r\colon z\to vz$ for
the elementary diagrams of $(l,+)$, $(l,-)$, $(r,+)$ without context, put
$s=\cls{(1_x\otimes r)(\bar l\otimes1_z)}$ and $\tau=s^{-1}$ in $\Amb{xz}(Q^+,G)$, and define
homomorphisms by
\[
U\cls T=\cls{l(T\otimes1_v)\bar l},\qquad R\cls D=\cls{l(1_x\otimes ID)\bar l},\qquad
Z\cls T=\cls{T\otimes1_z},\qquad c_k=ZU^kR
\]
for loops $T$ at $x$ over $Q^+$ and $D$ at $v$ over $Q$, well defined by juxtaposition and the base
change of \cref{prop:structure}(d) along $l$. There is a homomorphism
$J\colon\Wrp{\Hpic[\gpl]v(Q,G)}\to\Amb{xz}(Q^+,G)$ with $J(a_0)=c_0(\iota_va)$ and $J(t)=\tau$, and
$J(a_k)=c_k(\iota_va)$ for $k\ge0$, by the step (coordinates) in the proof of
\cref{lem:identification}. For an interpretation $M$ of
$Q$ and $G$ on $V$ and a bijection $e\colon V\to X^{\N}$, $X=V^{\nset{\len v}}$, write $h(u)=e(u)_0\in
X$ and $\mathrm{tl}(u)=e^{-1}((e(u)_{i+1})_{i\in\N})$. The \emph{extension} $M^+$ of $Q^+$ and $G$ on $V$ keeps
the letter actions and the tables of the inner names, and gives $l$ and $r$ the tables
$u\mapsto(\mathrm{tl}(u),h(u)_0,\dots,h(u)_{\len v-1})$ and $u\mapsto(h(u)_0,\dots,h(u)_{\len v-1},\mathrm{tl}(u))$.

\begin{lemma}\label{lem:identification}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every family $G$ of groups on $x,y,z$, the homomorphism $j_*\colon\Wrp{G_y}\to\Amb{xz}(\Pst,G)$
  of \cref{sec:wreath} is injective.
\item Let $Q$ be a presentation whose rules have nonempty sides, $x,z$ letters, $v$ a word, $G$ a
  family of groups, $V$ a set with a bijection $e\colon V\to(V^{\nset{\len v}})^{\N}$, $M$ an
  interpretation of $Q$ and $G$ on $V$ whose action $\Phi_v$ is injective on $\Hpic[\gpl]v(Q,G)$, and
  suppose that $V^{\nset{\len v}}$ has two different elements. Then $J$ is injective. If moreover
  $(Q,x,z,v)$ satisfies the block conditions and every $G_s$ is trivial, then $J$ corestricts to an
  isomorphism $\Wrp{\Hpic[\gpl]v(Q,G)}\cong\Hpic[\gpl]{xz}(Q^+,G)$, and the action $\Phi^+_{xz}$ of
  $M^+$ is injective on $\Hpic[\gpl]{xz}(Q^+,G)$.
\item For every $n\in\N$, the data $(\Tp n,x_{n+1},z_{n+1},v_n)$ satisfy the block conditions, there is
  an interpretation of $\Tp n$ with the trivial groups on $\{0,1\}^{\N}$ whose action is injective on
  $\Dit n$, and $\Dit n\cong H_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step (an action on sequences).} For a homomorphism $\rho\colon K\to\Sym(X)$, the multiplication
law of $\Wrp K$ shows that $((f,q)\cdot Y)(i)=\rho(f(i))\,Y(i-q)$ defines an action of $\Wrp K$ on
$X^{\Z}$. If $\rho$ is injective and $x_0\ne x_1$ in $X$, it is faithful: for $q\ne0$ a sequence with
$Y(0)=x_0$ and $Y(-q)=\rho(f(0))^{-1}x_1$ is moved, and for $q=0$ the constant sequences force $f=1$.

\emph{Step (faithfulness at $xz$).} By the proof of \cref{prop:wreath}, $j_*(a_0)=c_0(a)$ is the class
of $(l\otimes1_z)\Lambda(\bar l\otimes1_z)$, with $\Lambda$ the straight loop at $xyz$ with labels
$(1,a,1)$, and $j_*(t)=\tau$, with $s$ formed as above for $Q$ without names and $v=y$. Let $G_y$ act on
$V=(\{\bot\}\sqcup G_y)^{\N}$ faithfully by left multiplication in every entry, fixing $\bot$, and
let $G_x,G_z$ act trivially. A pairing of $\N\times\N$ with $\N$ gives
$e\colon V\to V^{\N}$, and the extension of the interpretation without names is an interpretation of
$\Pst$ on $V$. Identify the values $(u,u')$ at $x,z$ with $Y\in V^{\Z}$, $Y(i)=e(u)_i$ and
$Y(-i-1)=e(u')_i$ for $i\ge0$. By the rules for pieces, $\Phi(c_0(a))$ multiplies $Y(0)$ by $a$ and
fixes the other entries, and the evaluation of the representative of $s$ moves $h(u')$ to the front
of $e(u)$, so $\Phi(\tau)=\Phi(s)^{-1}$ sends $Y$ to $i\mapsto Y(i-1)$.
Thus $\Phi\circ j_*$ agrees on $a_0$ and $t$, hence everywhere, with the transported action of the
first step, and the constants $\bot\ne1$, distinct also for $G_y=1$, give~(a).

\emph{Step (coordinates).} Between the two outer cells, $ID$ and $T$ act on disjoint factors and
interchange, so $R(a)$ and $U(b)$ commute for all $a,b$. Also
$Z\cls T\,s=s\,ZU\cls T$: on the right cancel $\bar l\,l$, leaving $1_x\otimes r$, then $T$ with $vz$
idle, then $\bar l\otimes1_z$, and interchange $T$ with $r$. Hence $\tau c_k(a)\tau^{-1}=c_{k+1}(a)$,
and for $k>0$ the elements $c_0(a)=ZR(a)$ and $c_k(b)=ZU(U^{k-1}R(b))$ commute; conjugating gives the
hypothesis of the extension property of $\Wrp{}$ in the proof of \cref{prop:wreath}, which yields $J$.

\emph{Step (blocks).} Assume the block conditions. By induction no block contains $x$ or $z$, and none
is empty, as output sides are nonempty. Every word reachable from $xz$ in $Q^+$ is some $w(B)$, and
from any $w(B)$ a signed rewrite changes one block into a block by a signed rule of $Q$, inserts $v$ as
first or last block, or removes a first or last block $v$: an inner occurrence avoids $x,z$ and lies
in one block by the factorisation condition; the inputs $x$ and $z$ of $l,r$ occur only at the ends;
the input $xv$ of the reverse of $l$ forces $b(B)$ to begin with $v$, so the first block is $v$, and
similarly at $z$. Finally $w(B)=xz$ forces $B=[]$.

\emph{Step (block normal forms).} Assume the block conditions, and write $\simeq$ for the equivalence
of diagrams generated by reductions. For every block $C$ fix $p_C\colon v\to C$ with an inverse $\bar p_C$, $p_v=1_v$,
and put $d_C=l(1_x\otimes Ip_C)\colon x\to xC$,
\[
P_{[]}=1_x,\qquad P_{CM}=P_M(d_C\otimes1_{b(M)}),\qquad \beta_M=P_M\otimes1_z\colon xz\to w(M),
\]
with the reversed composites of the inverses as inverses $\bar\beta_M$. By induction
$P_{LM}\simeq P_M(P_L\otimes1_{b(M)})$, and interchanging $T$ with $Ip_C$, cancelling $\bar l\,l$ and
$\bar p_{C'}p_{C'}$ and inducting on $M$ give, for loops $T$ at $x$ and $\delta\colon C\to C'$ over $Q$,
\[
d_C(T\otimes1_C)\simeq U(T)\,d_C,\qquad P_M(T\otimes1_{b(M)})\simeq U^{\card M}(T)\,P_M,\qquad
d_C(1_x\otimes I\delta)\simeq R(p_C\delta\bar p_{C'})\,d_{C'};
\]
hence $\beta_{LCM}(1_{x\,b(L)}\otimes I\delta\otimes1_{b(M)z})\simeq c_{\card M}(p_C\delta\bar
p_{C'})\,\beta_{LC'M}$. As for the two insertions in the proof of \cref{prop:wreath}, inserting $v$ as
a first or a last block normalises to $1$ or to $s$, by $d_v\simeq l$, $P_{Bv}\simeq l(P_B\otimes1_v)$
and interchange, and removing it to the inverse.

\emph{Step (the image of $J$).} Assume moreover that every $G_s$ is trivial, with readable $p_C$ and
$\bar p_C$ as in the proof of \cref{prop:structure}(d). By the two preceding steps,
$\Delta\mapsto\cls{\beta_B\Delta\bar\beta_{B'}}$ is multiplicative and sends elementary diagrams into
the image of $J$, which is generated by $s$ and the $c_k(\iota_va)$, and planar permutation pieces to
$1$; by induction on readability, as $\beta_{[]}$ is an identity, every readable loop at $xz$ has its
class in the image of $J$. Conversely $s$, a product of two elementary moves, and $c_0(\iota_va)$, an expansion, a readable loop
at $v$ in identity contexts and a contraction, are classes of readable loops, so the
image of $J$ is $\Hpic[\gpl]{xz}(Q^+,G)$.

\emph{Step (extending a faithful interpretation).} In~(b) the identification of the second step, now
with values in $X=V^{\nset{\len v}}$, again turns the reading of $s$ into $Y\mapsto(i\mapsto Y(i-1))$.
For a loop $D$ at $v$ over $Q$, the representative of $c_0\cls D$ exposes the first entry of the left
stream, evaluates it by $M$ along $D$ and returns it; so $\Phi^+_{xz}(c_0\cls D)$ applies
$\Phi_v\cls D$ at $0$ alone, and by multiplicativity so does $\Phi^+_{xz}(c_0(\eta))$ for
$\eta\in\Amb v$. Thus $\Phi^+_{xz}\circ J$ is the transported action of the first step for the
injective $\rho=\Phi_v\iota_v$, so $J$ is injective, and under the further hypotheses $J$ is onto
$\Hpic[\gpl]{xz}(Q^+,G)$ by the previous step, on which $\Phi^+_{xz}$ is therefore injective.

\emph{Step (the iteration).} Give $y$ level $0$ and $x_i,z_i$ level $i$; the sides of $\Tp n$ and
$v_n$ are nonempty of levels at most $n$, so $x_{n+1},z_{n+1}$ occur in none of them. For $n=0$ the
only block is $y$ and there are no names. For the step put $p=x_{n+1}$, $q=z_{n+1}$; by the block step
at level $n$ every block of $\Tp{n+1}$ is $p\,c\,q$ with $p,q\notin c$, and every signed input of
$\Tp{n+1}$ omits $q$ or ends with its only $q$, so an occurrence cannot cross into the next block. In a prefix equal to $v_{n+1}=pq$ the first $q$
ends the first block, and in a suffix the last $p$ starts the last block. By the pieces, readable
diagrams over $\Tp0$ with trivial labels are equivalent to identities, so $\Dit0=1$ and the trivial
interpretation on $\{0,1\}^{\N}$ is injective on it. For the step, a pairing of indices and the
stream bijection of the proof of \cref{lem:evaluation}(b) give $e$, the constant blocks $0,1$ differ,
and (b) gives an injective action on $\Dit{n+1}\cong\Wrp{\Dit n}$; the first step of the proof of
\cref{prop:wreath} and induction give $\Dit n\cong H_n$.
\end{proof}

\begin{proposition}\label{prop:squier}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $P$ be a presentation whose rules have nonempty sides, $G$ a family of groups and $w$ a
  word. There is a comparison $c$ at $w$; it is surjective, and every comparison $c'$
  at $w$ equals $c$.
\item For every group $A$, every comparison at $xz$ for $\Pst$ and $G(A)$ is bijective.
\item For every group $A$, the group $S_{xz}$ of $\Pst$ and $G(A)$ is isomorphic to $\Wrp A$.
\item For every $n\ge1$, every comparison at $v_n$ for $\Tp n$ and the trivial groups is bijective.
\item For every $n\ge1$, the group $S_{v_n}$ of $\Tp n$ and the trivial groups is isomorphic to $H_n$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step (the comparison).} Let $\mathcal C$ have the words as objects and the diagrams $u\to w$
modulo the equivalence generated by reductions as morphisms, composed by composites; it is a category
by the incidence and reduction arguments of the proof of \cref{prop:structure}. By the pieces,
sending $e(a,r,b)$ to the elementary diagram of $(r,+)$ in the contexts $a,b$ and $L_w(g)$ to the
straight loop with labels $g$ defines a functor from the free groupoid, and it respects the
relations: both sides of a square are equivalent to the two bare cells juxtaposed with identities,
straight loops compose entrywise, and the cylinder is the passage of labels $1$ on the block. Taking
the class in $\Amb w$ of a representative, well defined for nonempty sides and multiplicative by
\cref{def:groups}, and inducting on paths gives a comparison $c$, as every $D(\gamma)$ is readable;
since every element of $S_w$ is some $\langle\gamma\rangle$ and $\iota_w$ is injective, every
comparison equals $c$. By induction on readability every readable diagram is the image of a tuple
loop, an arrow or its inverse, or a composite, so $c$ is surjective, which is~(a).

\emph{Step (contexts).} Prepending or appending a word, with entries $1$ added to tuples, and
retagging names as inner names of $Q^+$ preserve the relations and define functors
$f\mapsto1_a\otimes f$, $f\mapsto f\otimes1_b$ and $I$ of Squier groupoids. For $f\colon a\to a'$ and
$g\colon b\to b'$ we have $(f\otimes1_b)(1_{a'}\otimes g)=(1_a\otimes g)(f\otimes1_{b'})$: for two
arrows this is a square, a cylinder or the second relation; interchange for inverses follows by
multiplying the interchange square on its two sides by the appropriate inverse arrows, and induction
on paths then gives interchange for arbitrary morphisms. The comparison functor carries these operations to juxtaposition with identities and to $I$, as
contextual elementary diagrams and padded straight diagrams are juxtapositions with identities.

\emph{Step (generation).} Assume the block conditions and that $G_x$ and $G_z$ are trivial. Define $U,R,Z,c_k,s$ in $\Sq(Q^+,G)$ by the formulas before
\cref{lem:identification}, with the arrows $e([],l,[])$, $e([],r,[])$, their inverses and the functors
of the previous step. Interchange and cancellation give the identities of the step (coordinates), so
there is a homomorphism $J_S\colon\Wrp{S_v(Q,G)}\to S_{xz}(Q^+,G)$ with $J_S(a_0)=c_0(a)$ and
$J_S(t)=s^{-1}$. The step (block normal forms) of the proof of
\cref{lem:identification} uses only juxtaposition with identities, $I$, interchange and cancellation
against chosen inverses, so it holds in $\Sq(Q^+,G)$ with $=$ for $\simeq$ and the functors of the
previous step; with $p_C\colon v\to C$ chosen along a derivation of $v\reach{\gpl}C$ it normalises the arrows of $l,r$ and their reverses to $1$ or $s^{\pm1}$, and
$1_{x\,b(L)}\otimes I\delta\otimes1_{b(M)z}$ to $c_{\card M}(p_C\delta p_{C'}^{-1})$. As $G_x,G_z$ are
trivial, the second relation splits a tuple loop $L_{w(B)}(g)$ block by block: if $g$ is $1$ on a
prefix $L$ of $B=LCM$ and $g_C$ is $g$ on $C$ and $1$ elsewhere, then
$L_{w(B)}(g)=L_{w(B)}(g_C)\,L_{w(B)}(g_C^{-1}g)$, a contextual inner loop followed by a tuple loop
that is $1$ through $C$; and $L(g)^{-1}=L(g^{-1})$. By the block step every arrow or reverse out of $w(B)$ ends at some $w(B')$, so
induction along a closed path at $xz$ puts its class in the image of $J_S$, which is therefore surjective.

\emph{Step (passing bijectivity).} Without names every morphism $u\to w$ of the Squier groupoid has
$u=w$ and is one tuple loop, by induction ($L_w(1)$, $L_w(g^{-1})$, products). The comparison sends
$L_a(g)$ to $\str_a(g)$, injective by \cref{lem:evaluation}(b), and is surjective by~(a). So for the
presentation without names, every family $G$ and every word $a$, the groups $S_a$ and
$\Hpic[\gpl]a$ are isomorphic to $\prod_{i<\len a}G_{a_i}$, the latter by the bijective $\str_a$.
Now assume the block conditions, $G_x,G_z$ trivial, $c_v$ bijective for $Q$, with
$e_v\colon S_v(Q,G)\to\Hpic[\gpl]v(Q,G)$ the isomorphism it defines, and $J$ injective. As the comparison
functor sends the new arrows to their elementary diagrams, commutes with $I$ and both contexts, and
its restriction at $xz$ induces $c_{xz}$,
$\iota_{xz}c_{xz}J_S=J\,\Wrp{e_v}$: on $a_0$ both sides expose the block by $l$, apply the included
comparison of $a$ and close by $\bar l$, with $z$ idle, and on $t$ both give $s^{-1}$. The right side
is injective and $J_S$ is surjective, so $c_{xz}$ is injective, and surjective by~(a).

\emph{Step (the two families).} For $\Pst$ take $Q$ without names and $v=y$: the only block is $y$, so
the block conditions hold, and $c_y$ is bijective by the previous step. Every element of $\Hpic[\gpl]y(Q,G(A))$ is straight
with one entry, so the one-letter action of the step (faithfulness at $xz$), with trivial actions at
$x,z$, gives an interpretation without names on $V=(\{\bot\}\sqcup A)^{\N}$ injective on it. With
the bijection $e$ of that step and the constant blocks $\bot\ne1$, also for $A=1$,
\cref{lem:identification}(b) makes $J$ injective, so $c_{xz}$ is bijective; by~(a) every comparison
equals it, which is~(b), and \cref{prop:wreath}(a) gives~(c). For $\Tp n$ start at $\Tp0$, which has
no names, and pass from $n$ to $n+1$ with \cref{lem:identification}(c) and~(b), using the bijection $e$ and the constant blocks $0\ne1$ of the proof of~(c); with~(a) this
gives~(d), and $\Dit n\cong H_n$ gives~(e).
\end{proof}

Let $P$ have nonempty sides, $G$ be a family of groups and $w$ a word. Then $g\mapsto L_w(g)$ is an
injective homomorphism $G(w)\to S_w$, and for every comparison $c$ at $w$ the composite $g\mapsto
c(L_w(g))$ equals $\str_w$ and is injective, by the second relation, the path of the single arrow
$L_w(g)$ and \cref{lem:evaluation}(b).

For every group $A$ the group $S_{xz}$ of $\Pst$ and $G(A)$ is residually finite if and only if $A$
is residually finite and abelian, it is LEF if and only if $A$ is LEF, and if $ab\ne ba$ for some
$a,b\in A$, then for every field $k$ and $d\in\N$ no homomorphism $S_{xz}\to\GL_d(k)$ is injective.
For every $n\ge1$ the group $S_{v_n}$ of $\Tp n$ and the trivial groups is residually finite if and
only if $n\le2$, it is LEF, no homomorphism $\Fth\to S_{v_n}$ is injective, and if $n\ge3$, then for
every field $k$ and $d\in\N$ no homomorphism $S_{v_n}\to\GL_d(k)$ is injective. This follows by
composing the isomorphisms of \cref{prop:squier}(c), (e) with \cref{prop:wreath}.

If $P$ has nonempty sides, then for every family $G$ the groups $S_{[]}$ and $\Hpic[\gpl]{[]}$ are
trivial and every comparison at the empty word is bijective: by induction every morphism out of $[]$
is the identity, as no arrow $e(a,r,b)$ starts or ends at $[]$ and $L_{[]}()$ is the identity, and
\cref{prop:squier}(a) applies.

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. They are declarations of two revisions of \cite{clarelab2026math}, of two Lake
projects of \cite{li2026math} and, in the rows of \cref{def:approximation}, of Mathlib, as the paths
in the row show. \Cref{thm:A,thm:B,thm:C,thm:D} are proved in batch \texttt{B0190} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}} as parts of its
results \texttt{R0507} and \texttt{R0508} and are restated in the Lake project
\texttt{papers/P0070/lean}, which requires Mathlib and batch \texttt{B0190}; \cref{prop:cosets,cor:degree} are
declarations of that Lake project, and \cref{rem:inheritance} combines declarations of batch
\texttt{B0190} and of that Lake project. \Cref{prop:wreath} consists of the results \texttt{R0536}
and \texttt{R0537}, and \cref{prop:squier} is the result \texttt{R0538}, of batch \texttt{B0196} at commit
\href{https://github.com/clareLab/math/tree/\revW}{\texttt{\StrLeft{\revW}{8}}}, restated in the Lake
project \texttt{papers/P0070/lean-wreath}, which requires Mathlib and batch \texttt{B0196} only;
\cref{cor:sym3,cor:iterated} are declarations of that Lake project, and
\cref{def:squier,lem:identification} are declarations of batch \texttt{B0196}. All other numbered
statements are declarations of batch \texttt{B0190}.

A path such as \texttt{B0190/Statements/Main.lean} denotes the file
\path{batches/B0190/B0190/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0190}, and the names in it are relative to the namespace \texttt{B0190}; thus a declaration
of the namespace \texttt{B0190.Statements} is written \texttt{Statements.}\dots. Batch
\texttt{B0190} contains, in its directories \texttt{batches/B0190/B0062} and
\texttt{batches/B0190/B0187}, unchanged copies of the files of batches \texttt{B0062} and
\texttt{B0187} on which its proofs depend. A path such as \texttt{B0062/Statements/Main.lean}
denotes the file \path{batches/B0190/B0062/Statements/Main.lean}, and a path such as
\texttt{B0187/Groups/Diagonal.lean} the file \path{batches/B0190/B0187/Groups/Diagonal.lean}, of
\cite{clarelab2026math} at the same commit, and the names in them are relative to the namespaces
\texttt{B0062} and \texttt{B0187} respectively. A path such as \texttt{B0196/Squier/Results.lean}
denotes the file \path{batches/B0196/B0196/Squier/Results.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revW}{\texttt{\StrLeft{\revW}{8}}}, the commit of the tag
\texttt{B0196}, with names relative to the namespace \texttt{B0196}. Batch \texttt{B0196} contains,
in \texttt{batches/B0196/B0062}, \texttt{B0187}, \texttt{B0190} and \texttt{B0191}, unchanged copies
of those files of the four batches that its own files import; its declarations refer to these
copies, whose names and statements are those of the originals, and a path such as
\texttt{B0191/Thompson/Cylinder.lean} denotes the file
\path{batches/B0196/B0191/Thompson/Cylinder.lean} at commit \texttt{\StrLeft{\revW}{8}}, with names
relative to \texttt{B0191}. A path such as \texttt{P0070/Theorems.lean} denotes the file
\path{papers/P0070/lean/P0070/Theorems.lean}, and a path such as \texttt{P0070Wreath/Theorems.lean}
the file \path{papers/P0070/lean-wreath/P0070Wreath/Theorems.lean}, of \cite{li2026math}, with names
relative to the namespaces \texttt{P0070} and \texttt{P0070Wreath}. A path such as
\path{Mathlib/GroupTheory/ResiduallyFinite.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in the files \path{batches/B0190/lake-manifest.json} and
\path{batches/B0196/lake-manifest.json} of \cite{clarelab2026math}, and the names in it are given in
full. A declaration marked
\enquote{private} is a private declaration of the file named with it.

\input{leanmap}

\end{document}